\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,fancyhdr,titlesec,tikz}
\usepackage[width=169mm,height=251mm,headheight=15pt,headsep=15pt,footskip=25pt,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,bookmarksnumbered=true,pdftitle={Local recovery in good quantum LDPC codes: How the measured generators set the recovery time},pdfauthor={Michael Gofman}]{hyperref}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{13pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{4pt}
\newtheorem{thm}{Theorem}[section]\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newtheorem{extra}{Proposition}

\newcommand{\F}{\mathbb F_2}
\newcommand{\status}[1]{\textnormal{\footnotesize(#1)}}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\row}{\operatorname{row}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\renewcommand{\normalsize}{\fontsize{10.5pt}{12.45pt}\selectfont
\abovedisplayskip 8pt plus 2pt minus 4pt\belowdisplayskip 8pt plus 2pt minus 4pt
\abovedisplayshortskip 2pt plus 2pt\belowdisplayshortskip 5pt plus 2pt minus 2pt}
\begin{document}
\normalsize
\thispagestyle{plain}
\begin{center}
{\large\bfseries LOCAL RECOVERY IN GOOD QUANTUM LDPC CODES:\\[3pt]
HOW THE MEASURED GENERATORS SET THE RECOVERY TIME\par}
\vspace{11pt}
{\normalsize Michael Gofman\par}
\vspace{2pt}
{\small The Hebrew University of Jerusalem\par}
\end{center}
\begingroup
\renewcommand\thefootnote{}
\footnotetext{\textit{Email.} \href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}.}
\footnotetext{\textit{Acknowledgment.} Michael Gofman orchestrated the research. ChatGPT Astra 6.3 Pro produced the proofs, code and writing with help from Gemini Carbon and Gemini Neon. Claude Fable 5.2 and Claude Opus 5.5 were also used.}
\endgroup
\vspace{2pt}
\begin{abstract}\noindent
How much can the choice of measured stabilizer generators change the time needed
for logical recovery? On the same coordinate-indecomposable family of good CSS
codes, we construct two lists of scalar checks for which deterministic recovery
of every error of weight at most $t$ takes $\Theta(\log(t+1))$ and $\Theta(t)$
synchronous hops, respectively. Only the generators change. The separation
holds under perfect measurements for every incident output assignment and
$1\le t\le c\log n$. At level zero of a square tower, three check hops
give a recovery radius of at least $328\,389\,233$ for one list and exactly
two for the other. The lower bounds allow nonlinear rules, unrestricted local
computation and unbounded messages.

A second family attains the universal bounds of $2t-1$ check hops and $4t-1$
Tanner hops up to the centralized logical radius. Linear delay with linear
distance slack forces a macroscopic fixed state that can be separated by gates
on boundedly many sites. With a bounded-hop inverse, patch parity expansion
suffices for constant onset of logical gain. A heavy-cap cycle shows that the
condition is unnecessary.

At fixed degree the constructions use bounded online work and message width
per processor at first gain and bounded local work per sweep. At side degree
$117974$, an existence proof for the local matrices gives constant onset for
quantum Tanner, DHLV and lifted-product families. For the DHLV face channel,
two check hops give the first gain for every owner. From tower level zero,
each four-phase sweep reduces mismatch weight by a factor of at most $63/64$
within the stated input caps. As the admissible degree grows, five Tanner
hops are necessary and sufficient for cubic-order radius with the selected
square bases.
\end{abstract}

\section{How much can the measured generators change recovery time?}
Fix the qubits, their stabilizers and the target weight. Even if one
can compute any function of nearby measurements, the chosen generators
determine when enough information arrives. On the square codes of
Theorem~\ref{thm:bare-gap}, the same growing target $t\asymp\log n$
takes order $\log\log n$ or $\log n$ rounds. Each changed check
has diameter at most five in the original graph.

Let $P_\infty$ and $L_\infty$ denote the centralized physical and
logical radii. Write $p=P_\infty$ and $l=L_\infty$. A check owner
writes each assigned bit in model $C$. A qubit writes its own bit
in the bipartite model $T$. The sharp universal bounds are
\begin{equation}\label{eq:front}
 L_r^C\ge\min\{l,\lfloor(r+1)/2\rfloor\},\qquad
 L_r^T\ge\min\{l,\lfloor(r+1)/4\rfloor\}.
\end{equation}
Here a good family has both encoded dimension and quantum distance
linear in length. LDPC means bounded check weights and bounded
qubit degrees as length grows. We count synchronous link traversals
and output a Pauli frame. Lower bounds allow unrestricted local
computation, nonlinear rules and unbounded messages, whereas our
constructive first-gain and sweep decoders use bounded online local
work and bounded messages per round at fixed degree.
The first strict gain is the first round with $L_r>p$.
Here and below a physical answer identifies the actual error.
A logical answer need only agree with it up to a stabilizer.

\paragraph{An example with no additional qubits.}
At side degree $117974$ the starting level already separates the
lists for target weights three and four. The native checks need at
most three check hops for either target. The changed checks require
five and seven, respectively, no matter which incident processor
writes each bit. Only the generators change. Every new support lies
within five site hops in the original graph.

The range of the exact slow profile grows with
the level. A different question is whether the slower list can
meet both bounds in~\eqref{eq:front} all the way to the central
radius. We answer it by constructing a second family. This time
the choice of code matters as well as the choice of checks.

\begingroup
\titlespacing*{\paragraph}{0pt}{8pt}{1em}
\setlength{\intextsep}{7pt}
\subsection{Roadmap and intuition}
\paragraph{1. How far can a disagreement reach?}
Compare the lightest local and global explanations with common ties.
Their difference occupies at most $2t$ sites at weight budget $t$.
A connected piece inside the view could be exchanged, contradicting
minimality or the tie rule. Proposition~\ref{prop:component-gluing}
gives~\eqref{eq:front}. Theorem~\ref{thm:cone-rank} bounds even
nonlinear outputs by the rank of the visible equations.

\paragraph{2. Where does the time go?}
Successive differences reveal the far end of a prefix. Its near
end must change parity before any processor there sees a defect.
Theorem~\ref{thm:bare-gap} uses only existing qubits. To extend
the exact delay through linear saturation we couple fixed states
to the core (Theorem~\ref{thm:every-p}). A tapered strip even
resists all bounded-weight support-minimal lists
(Theorem~\ref{main}). Conversely, with linear distance slack a
linear delay forces a detachable state carrying the delay
(Theorem~\ref{strong}).

\paragraph{Where the converse holds.}
A local inverse makes every parity on a patch available in
$2b-1$ Tanner hops. Let $\widetilde\sigma_R$ count the least
weight forced near an occupied center of a silent word when the
patch contains no nonzero stabilizer support. Disjoint patches
charge a disagreement repeatedly. Theorem~\ref{thm:patch} gives
first gain by $3b+2$ check or $6b+3$ Tanner hops for
$\widetilde\sigma_R\ge p+1$, when feasible. Any constant fraction
still gives bounded onset at fixed $b$. Even expansion of the
site graph with an $s\mapsto s+4$ inverse allows $\Theta(p)$ versus
one hop on the same code. Conversely, thin patches can obstruct
physical recovery while permitting fast logical recovery
(Theorem~\ref{thm:heavycap}).

\paragraph{3. What makes a few hops enough?}
Escaping along separate branches of a product of trees costs
distinct sites. At small weight, a three-fit identity lets neighbors
agree on a common correction modulo stabilizers.
Section~\ref{sec:bench} treats grouped checks and Section~\ref{sec:edge}
gives scalar bounds for all three architectures. At $\Delta=117974$
the $63/64$ contraction of Lemma~\ref{lem:short-sweep} holds from $h=0$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  heading/.style={font=\bfseries},
  bit/.style={rounded corners=1.2pt,draw=black!75,fill=white,
              minimum size=6mm,inner sep=0pt,line width=.65pt},
  one/.style={bit,draw=black,fill=black!82,text=white},
  port/.style={circle,minimum size=7mm,inner sep=0pt,line width=.8pt},
  owner/.style={port,draw=black,fill=black!85,text=white},
  relay/.style={port,draw=black,fill=white,text=black}]
\draw[black!22] (0,-.12)--(0,5.35);
\begin{scope}[shift={(-3.98,0)}]
  \node[heading] at (0,5.1) {Delay without added qubits};
  \node at (0,4.47) {$g_i=h_i+h_{i+1}$ for $i<6$, \quad $g_6=h_6$};
  \foreach \i in {1,...,6}{
    \pgfmathsetmacro{\xx}{1.17*(\i-3.5)}
    \node at (\xx,3.8) {$h_{\i}$};
    \node at (\xx,1.18) {$g_{\i}$};
    \draw[black!55,line width=.7pt] (\xx,3.23)--(\xx,1.76);
    \ifnum\i>1
      \draw[black!55,line width=.7pt] (\xx,3.23)--({\xx-1.17},1.76);
    \fi}
  \foreach \i in {1,...,6}{
    \pgfmathsetmacro{\xx}{1.17*(\i-3.5)}
    \ifnum\i<5 \node[one] at (\xx,3.23) {$1$};
    \else      \node[bit] at (\xx,3.23) {$0$};\fi
    \ifnum\i=4 \node[one] at (\xx,1.76) {$1$};
    \else      \node[bit] at (\xx,1.76) {$0$};\fi}
  \draw[black,densely dashed,line width=.75pt,rounded corners=2pt]
    (-3.315,2.84) rectangle (-2.535,3.62)
    (.195,1.37) rectangle (.975,2.15);
  \node at (0,.33) {$3$ check hops from $g_1$, \quad $7$ Tanner hops from $v_1$};
\end{scope}
\begin{scope}[shift={(3.98,0)}]
  \node[heading] at (0,5.1) {Gluing in a product chart};
  \node at (0,4.47) {Horizontal $\tau$, vertical $\sigma$, both of degree $q+1$};
  \fill[black!5] (-2.55,1.15) rectangle (0,3.79);
  \fill[black!10] (0,1.15) rectangle (2.55,3.79);
  \foreach \y in {1.15,2.47,3.79}
    \draw[black!70,line width=.75pt] (-2.55,\y)--(2.55,\y);
  \foreach \x in {-2.55,0,2.55}
    \draw[black!75,line width=.75pt] (\x,1.15)--(\x,3.79);
  \foreach \x in {-2.55,2.55}{
    \foreach \y in {1.15,3.79}
      {\fill[black!75] (\x,\y) circle (1.8pt);
       \draw[black!55,densely dashed] (\x,2.47)--(0,\y);}}
  \node[owner] at (-2.55,2.47) {$x$};
  \node[owner] at (2.55,2.47) {$x'$};
  \node[relay] at (0,3.79) {$y_1$};
  \node[relay] at (0,1.15) {$y_2$};
  \node[one,minimum size=7mm] at (0,2.47) {$K$};
  \node at (0,.33) {$E_K(U,V)+E_K(V,W)=E_K(U,W)$};
\end{scope}
\end{tikzpicture}
\caption{Left, a prefix changes the old parity $h_1$ but only $g_4$ reports
a difference. Lines denote row sums. The first selected qubit is $v_1$.
Right, owners $x,x'$ share relays $y_1,y_2$ at stabilizer corner $K$.
The three-fit identity gives a common correction on the grid.}
\label{fig:delay-chart}
\end{figure}

\paragraph{Why the two directions stay distinct.}
Even when no left generator is conjugate to a right one, two Ramanujan sides can send
$q+1$ squares at a vertex to the same opposite corner
(Section~\ref{sec:arithmetic}). We use two Morgenstern graphs~\cite{Mor94}
in the four-part construction of Leverrier and Z\'emor~\cite[\S2.4]{lzdec},
using the arithmetic model and labels of Larsen and Vdovina~\cite[\S12.6]{LV26}.
A collision at any root forces equal traces up to sign for two
even words. Each nonempty reduced word has a pole in its normalized
trace at the place of its own direction. A degree bound preserves
this distinction after reduction. This gives the charts for first
gain. The spectral bound controls the later sweeps.

\endgroup

\subsection{Reading the bounds}
\noindent
For the individual binary rows of Theorem~\ref{thm:families}
we separate the first time $L>p$ from times certifying the
larger radius in the last column. Time pairs use $(C,T)$ in
that order. Intervals contain only odd times for $T$.
\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Rows & $p$ & First gain & Budget & Radius at budget\\
\midrule
Tanner, intersecting & $\Theta(\Delta^2)$ & $[1,3],[3,5]$ & $(4,7)$ & $\Omega(\Delta^3)$\\
Tanner, selected & $\Theta(\Delta^2)$ & $[1,3],[3,5]$ & $(3,5)$ & $\Omega(\Delta^3)$\\
Selected Tanner, $o_*$ & $\Theta(\Delta^2)$ & $2,[3,5]$ & $(2,5)$ & $\Theta(\Delta^3)$\\
DHLV, faces ($X$) & $\Theta(\Delta)$ & $2,[3,5]$ & $(2,5)$ & $\Omega(\Delta^2)$\\
DHLV, vertices ($Z$) & $\Theta(\Delta)$ & $[1,5],[1,9]$ & $(5,9)$ & $\Omega(\Delta^2)$\\
PK, both & $\Theta(\Delta)$ & $[1,4],[1,9]$ & $(4,9)$ & $\Omega(\Delta^2)$\\
\bottomrule
\end{tabular*}
\end{center}
Except for the $o_*$ row, every assignment is covered. For selected square checks
the designated assignment $o_*$ already gains at exactly two check
hops with cubic order. Five Tanner hops are optimal for cubic
order since $L_3^T=L_4^T=O(\Delta^2)$. For DHLV faces two
check hops give exactly quadratic order.

\paragraph{Two meanings of sharpness.}
A bound on first gain concerns the single target $p+1$. The order
of a radius compares degrees along the admissible sequence. For
example, at $\Delta=117974$ the upper bound $27\,835\,965\,299$
at three Tanner hops exceeds the five-hop lower bound
$328\,389\,233$. The order separation does not by itself resolve
that particular weight at three hops.

\paragraph{Three labels for the proofs.}
\status{Unconditional} marks a general result or a construction
where every existence assumption is discharged. It does not
assert the same performance for every choice of generators.
\status{Chart-based} marks an implication requiring the displayed
local geometry and factor hypotheses. \status{Contraction-based}
marks bounds that use a progress estimate or give the test needed
to establish one. Sections~\ref{sec:parallel-audit}
and~\ref{sec:native-audit} give the costs of these schedules.
Section~\ref{sec:taxonomy} compares them with the direct local proofs.

\paragraph{Order of limits.}
The degree is fixed before increasing length. The first-gain
bounds in the table are independent of that choice of degree.
The coefficients in the exponential guarantees, the length
cutoffs and the local work budgets need not be uniform in it.
Both sides have degree $\Delta=q+1$. At $q=117973$ the first
polynomial in Section~\ref{sec:arithmetic} for this field has degree
$m=16$ and $P_0(\pm1)=1$. The two Morgenstern conjugations give
Ramanujan bounds already at $h=0$, and $2(6+1)<16$ gives the
depth-six chart including incidences at every root.
The local selection below works from degree $115000$, and the
parallel estimate sets the final threshold. Its new ingredient is
a choice of how to share a line between two adjacent grids. The
overlap remaining after this choice is controlled by the covering
radius of a single factor.
Section~\ref{sec:toys} reports separate small-instance calculations.

\paragraph{Notation.}
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l >{\raggedright\arraybackslash}p{.69\linewidth}@{}}
\toprule
Symbol & Meaning\\\midrule
$n,k,d_{\rm Q}$ & Physical qubits, encoded qubits and quantum distance\\
$H,\ S,\ B$ & Measured matrix, same-type stabilizer space and a generating matrix with image $S$\\
$\mu,d_{\rm log}$ & Least nonzero silent weight and least nontrivial logical weight in one channel\\
$P,L,\tau$ & Physical radius, logical radius and first time $L>P_\infty$\\
$C,T,o$ & Check graph, bipartite Tanner graph and fixed owner map\\
$I,c_0,k_{\rm col},H_{\rm sw},J$ & Initialization, hops per color, ordered colors, sweep length and output delivery\\
$\Delta,\kappa$ & Side degree in a square complex and normalized product expansion\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{Which notion of locality does a decoder satisfy?}
The communication rule comes from the \textsc{Local} model of distributed
computation~\cite{Linial92,NS95}. After $r$ rounds a processor can use every
input within $r$ links. We allow the entire labelled presentation and the
output assignment to be known in advance. Only the syndrome varies. Converses allow arbitrary local computation
and message length, whereas our constructive guarantees also satisfy
the fixed-degree online work and message bounds summarized below.
Where we cite an arXiv version, its numbering applies throughout.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.235\linewidth}>{\raggedright\arraybackslash}p{.345\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}@{}}
\toprule
Setting & Established guarantee & Relation to a hop budget\\
\midrule
Classical expander codes~\cite[Thm.~11]{SS96}
& Parallel bit flips shrink the error by a constant factor below a weight threshold.
& Contraction gives a logarithmic iteration bound. On a quantum code, equivalent errors can have different weights.\\
\addlinespace
Quantum expander codes~\cite[Alg.~3, Thm.~30]{FGL18}
& Parallel small-set flip has logarithmic depth and controls residual noise conditional on success. Lemmas 32 and 34 also treat small supports.
& A bound on the failure probability permits exceptional inputs. Here every error in the specified ball must succeed.\\
\addlinespace
Quantum Tanner codes~\cite{qt,lzdec,gu}
& Parallel mismatch correction gives logarithmic decoding time and a residual bound after a prescribed number of iterations.
& One iteration visits four vertex classes. We count the messages needed to realize each visit, including transfers between measured rows.\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Circuit depth and syndrome rank.}
Bri\"et, Buhrman, Castro-Silva and Neumann~\cite[Thm.~2.1]{BBCN24}
prove that for any binary encoding, a classical constant-depth
$\mathrm{NC}^{0}[\oplus]$ circuit recovers a uniform message with probability
tending to zero as the message length grows, under independent bit flips
of fixed rate in $(0,1/2]$. A parity gate can read arbitrarily distant inputs.
Theorem~\ref{thm:cone-rank} allows arbitrary computation on the visible
checks. Restricting errors to the support of a silent logical word bounds
each correction polynomial's degree by the rank of those checks on that
support. A single logical parity then witnesses a finite upper bound on
the worst-case correctable weight, even for one encoded qubit.

\paragraph{Adaptive windows and simultaneous outputs.}
Midha, Gopalakrishnan and Abanin~\cite[Alg.~2, Thms.~2 and~6, Cor.~8]{MGA26}
grow a window around an active check, certify a move and update the
syndrome before choosing the next window. Linear confinement gives
expected linear time at low local stochastic noise. Noisy bounded local
descent gives worst-case linear time and an adversarial guarantee.
With the required distance and robustness on both primal and dual pairs, sparse maps reduce
both sectors of quantum Tanner codes and non-Abelian lifted products,
and the vertex checks of square complexes, to the face checks of a
square complex~\cite[Table~1, Prop.~38]{MGA26}.
Even a bounded window can depend on earlier updates. To bound the
first round with $L_r>P_\infty$, one must control such dependencies
on the measured graph. Theorems~\ref{thm:delay} and~\ref{thm:bare} show how a change of
generators can delay this gain while preserving the central radii.

\paragraph{The overlap with minimum-weight decoding.}
Zhao, Yuan and Liu~\cite[App.~A.2, Lem.~B.2(ii)]{ZYL}
analyze iterative deepening local search (IDLS). Their expected
running times concern a noise distribution. A deterministic
comparison inside that algorithm already leads to our positive
bound. In one binary channel take scale $2t+1$ and a preferred
global minimum fit of weight at most $\nu_{2t+1}=t$ as reference. Its
restrictions meet the local sparsity bound. A preferred replacement
with the same syndrome contribution would improve the global fit.
These observations give local optimality and consistency with
one common order on coordinates.

Here is the hop translation. The compared assignments differ on
every site of a connected set. At size $2t+1$ one side already
exceeds the budget. The last syndrome query therefore touches a
set of size at most $2t$, within $4t-1$ Tanner links. For a check
owner put its row first in the query order for this output. This
leaves the order on candidate errors unchanged. The first extension
then uses that row, unless the comparison terminates there.
Each subsequent extension costs at most one check hop, and the
last query costs at most $2t-1$ from the owner. Flood a component
of fewer than $2t+1$ sites directly. Start with two sites of
the owner, or read a singleton owner immediately. This specialization
is our deduction. Proposition~\ref{prop:component-gluing} gives a
short direct proof. The sharpness question is whether \emph{any}
local policy can do better on every good code.

The real-polynomial parallel lower bound of
\cite[Lem.~C.2]{ZYL} concerns deterministic syndrome-consistent
decoding on valid inputs. Our binary polynomial need only vanish
on a promised ball. We test one parity against a discrepancy
invisible at the outputs in that parity. The discrepancy can fire
elsewhere. This distinction permits the local cubic threshold
of Theorem~\ref{thm:sharp-scalar}.

\paragraph{Local generation and local decisions.}
Bravyi, Hastings and Michalakis~\cite[Lem.~2.1 and \S2.4]{BHM}
relate local generation on buffered squares to topological order
and replace plaquette terms by adjacent products with an anchor.
De Roeck et al.~\cite[\S2.2]{DR} control generation near small
connected sets of checks. Yin and Lucas~\cite[App.~B, especially
B.4, Eq.~(B19) and Lem.~23]{YL} study check counts and derive
geometric reach bounds for minimal representations. The issue
here is which parities a specified output can reconstruct from
the measured channel within a budget uniform in the degree.
Sections~\ref{sec:local-gain}--\ref{sec:all-radii}
measure this last cost and isolate the additional parity hypothesis.
Bomb\'in et al.~\cite[Thm.~1]{Bombin} prove soundness of buffered
modular commitments under local soundness and buffering conditions.
Our outputs act simultaneously on views fixed before the syndrome
is known. For sweep decoders~\cite{lzdec,gu} we charge successive
updates explicitly, as one must also do for adaptive windows~\cite{MGA26}.

\paragraph{Finite codes.}
Radebold, Bartlett and Doherty~\cite[Table~I, Fig.~1]{RBD25} simulate
decoding on dihedral examples. Leverrier, Rozendaal and Z\'emor~\cite[Thm.~1,
Table~1]{LRZ25} derive a dimension formula for right degree two under
repetition and transitivity assumptions and search small groups.
For a degree-$14$ left--right Cayley complex over $\mathrm{PSL}_2(\mathbb F_{17})$,
the exact minimum distance of the resulting $[[479\,808,58\,838,48]]$ quantum
Tanner code is established in~\cite{ExactDistance}.
Section~\ref{sec:toys} asks
whether \emph{any} deterministic policy on the specified views succeeds,
by solving simultaneous constraints on its output bits.

\subsection*{Unrestricted converses versus bounded local computation}
The baseline \textsc{Local} model grants unrestricted computation and packet
size so that Theorem~\ref{thm:cone-rank}, the slow-profile converses of
Section~\ref{sec:delay}, and the scalar obstructions of
Section~\ref{sec:edge} rule out \emph{every} deterministic local policy,
including nonlinear rules. By contrast, our constructive algorithms achieve
bounded online local computation and bounded message width once the degree is
fixed:

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.47\linewidth}>{\raggedright\arraybackslash}p{.19\linewidth}@{}}
\toprule
Constructive regime & Online local work and message bound (fixed degree) & Location\\
\midrule
Universal least-fit for bounded target $t=p+1$
& Static greedy $V_{2R}$-precoloring avoids growing IDs; at most $(u+1)V_{2R}$ bits/port/hop and $2^{V_R}$ local trials of $uV_R^2$ incidences, independent of $n$.
& Section~\ref{sec:cone-rank}\\
\addlinespace
Syndrome-expansion commits ($j$ rounds, site degree $d$)
& At most $R=b_H\sum_{a=0}^j d^a$ visible bits per output; $R$ online binary tests from a precomputed $2^R$-bit local table.
& Section~\ref{sec:glue}\\
\addlinespace
Parallel mismatch and native scalar transfers
& Padded simultaneous messages and $O_\Delta(1)$ local work per substep across Quantum Tanner, DHLV and PK schedules.
& Sections~\ref{sec:parallel-audit}--\ref{sec:native-audit}\\
\addlinespace
Four-phase $63/64$ sweep and exponential radius growth
& From $h=0$ at $\Delta=117974$, $k$ sweeps cost $O_\Delta(k)$ per processor and guarantee radius at least $\min\{T_*,\lceil(64/63)^k/M\rceil-1\}$ with the cap and $M$ for each channel.
& Sections~\ref{sec:ram-growth}, \ref{sec:taxonomy}\\
\bottomrule
\end{tabular*}
\end{center}

\noindent
These online bounds are uniform in blocklength $n$ at fixed degree, and every
bounded-onset entry of Theorem~\ref{thm:families} admits constant online work
per processor at first strict gain. The least-fit bound gives a sufficient
budget for $p+1$. At an earlier feasible onset one may precompute the local
truth tables of Section~\ref{sec:cone-rank} for the bounded views.
The constants
depend rapidly on the degree $\Delta$ (exponentially in local ball volume for
direct enumeration or precomputed tables), and total per-processor work in
multi-sweep schedules grows linearly with the sweep count $k=O(\log(t+1))$.

\section{What counts as a round?}\label{sec:models}

Fix a binary CSS presentation on a set $E$ of $n$ qubits, with
$H_XH_Z^\top=0$. For the $X$ error channel write
$H=H_Z$ and $S=\operatorname{row} H_X$. Exchange the letters for the
$Z$ channel. A perfect measurement gives $s=He$ for the unknown
$e\in\F^E$, and $S\subseteq\ker H$. A physical answer $f$ must equal
$e$. A logical answer must satisfy $f+e\in S$.
The measured rows, including any redundancies, are part of the
presentation. We use one processor per row unless a fixed grouping
into blocks is specified. A block has the union of its rows' supports.
The same grouping is used on both graphs below. Assume every qubit
meets a measured check in each channel. Figure~\ref{fig:placements} illustrates two placements. If a site has no measured incidence in a channel, its unit error is silent. At distance greater than one this unit is a stabilizer, so one can set that logical output bit to zero without communication. A physical decoder cannot identify even this singleton. For such a site the incident ownership convention is used only on the remaining outputs.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  xcheck/.style={circle,draw=black,fill=black!85,text=white,inner sep=0pt,minimum size=6mm},
  zcheck/.style={circle,draw=black,fill=white,text=black,line width=.85pt,
                 inner sep=0pt,minimum size=6mm},
  qubit/.style={rectangle,rounded corners=1pt,draw=black,fill=black!16,text=black,
                inner sep=0pt,minimum size=5.5mm},
  line/.style={draw=black!75,line width=.75pt},
  map/.style={->,black!85,line width=.65pt}]
\draw[black!20] (0,-1.30)--(0,4.25);
\begin{scope}[shift={(-3.85,0)}]
  \node[font=\bfseries] at (0,4.05) {Square-qubit Tanner code};
  \path[fill=black!5,draw=black!75,line width=.75pt]
    (-1.38,.37) rectangle (1.38,3.13);
  \draw[dashed,black!65] (-1.38,3.13)--(1.38,.37);
  \draw[dashed,black!65] (-1.38,.37)--(1.38,3.13);
  \node[xcheck] at (-1.38,3.13) {$X$};
  \node[xcheck] at (1.38,.37) {$X$};
  \node[zcheck] at (1.38,3.13) {$Z$};
  \node[zcheck] at (-1.38,.37) {$Z$};
  \node[qubit] at (0,1.75) {$q$};
  \node at (-2.18,3.13) {$00$};
  \node at (2.18,3.13) {$10$};
  \node at (-2.18,.37) {$01$};
  \node at (2.18,.37) {$11$};
  \node at (-2.45,-.92) {corners};
  \node at (0,-.92) {squares};
  \node at (2.45,-.92) {corners};
\end{scope}
\begin{scope}[shift={(3.85,0)}]
  \node[font=\bfseries] at (0,4.05) {Edge-qubit complex};
  \draw[line] (-1.38,.37) rectangle (1.38,3.13);
  \foreach \x in {-1.38,1.38}{
    \foreach \y in {.37,3.13}{\node[xcheck] at (\x,\y) {$X$};}}
  \foreach \x/\y in {-1.38/1.75,1.38/1.75,0/.37,0/3.13}{
    \node[qubit] at (\x,\y) {$q$};}
  \node[zcheck] at (0,1.75) {$Z$};
  \node at (-2.45,-.92) {vertices};
  \node at (0,-.92) {edges};
  \node at (2.45,-.92) {faces};
\end{scope}
\foreach \x in {-3.85,3.85}{
  \begin{scope}[shift={(\x,0)}]
    \draw[map] (-1.68,-.92)--node[above,font=\small] {$H_X^\top$} (-.73,-.92);
    \draw[map] (.73,-.92)--node[above,font=\small] {$H_Z$} (1.68,-.92);
  \end{scope}}
\end{tikzpicture}
\caption{Where measurements and outputs live. Each $q$ marks a distinct
qubit. On the left each check type occupies one diagonal of a square,
and a corner can hold a block of checks. On the right the vertex and
face checks have different incidence rules. The arrows give the three
spaces for the $X$ error channel, with $H_ZH_X^\top=0$ in each case.}
\label{fig:placements}
\end{figure}
\paragraph{Two graphs.}
Let $I(q)$ denote the measured checks incident to $q$.
In the bipartite Tanner graph $T$ a qubit processor writes its own bit.
A check processor starts with its syndrome, and a qubit starts with
no input. In the check graph $C$, two distinct measured processors
are adjacent when they share a qubit. A map $o(q)\in I(q)$,
fixed before measurement, assigns the output bit to that processor.
Writing the answer incurs no subsequent delivery round. Our canonical
map takes the first incident processor in a declared ordering.
The order can be given by port types at the qubit, preserved by label-preserving translations. This gives equivariant ownership whenever the port order is invariant. A group element that fixes a qubit and permutes its incident processors without a fixed point precludes a fully equivariant choice. We allow a public symmetry-breaking order in that case. Ordering a designated owning tag first implements whole-tag ownership
when that tag partitions the qubits. An adversary may instead select
any incident map, revealed before decoder design.

In either graph the labelled presentation and the assignment are
public. Every synchronous round sends unrestricted messages one edge.
The decoders are deterministic and may depend on the instance and
output index. Converses hold in this unrestricted model, whereas
Sections~\ref{sec:cone-rank}, \ref{sec:glue} and
\ref{sec:parallel-audit}--\ref{sec:edge} bound the message width and
online local work of the constructive schedules at fixed degree.
Only measured data within the stated radius can influence
an output, by induction on rounds. Flooding with labels attains this
entire view. Both channels run separately. Denote the largest guaranteed
weight in $\{0,\dots,n\}$ by $P$ or $L$ according to the success
criterion, with superscript $T$ or $C$ and subscript the round count.
For paired errors the weight is the union size, so the answer is the
minimum of the two channel radii. Indeed the component weights are
bounded by the union size, and pure errors give the reverse inequality.
In particular the notation here gives no free relay through checks of
the other channel.

\begin{prop}[Central and physical radii]\label{prop:physical}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
In a single channel put
\[
 \mu=\min_{0\ne e\in\ker H}|e|,\qquad
 d_{\rm log}=\min_{e\in\ker H\setminus S}|e|.
\]
With $\min\varnothing=\infty$ and
$b(u)=\min\{n,\lfloor(u-1)/2\rfloor\}$, where $b(\infty)=n$,
the central radii are $P_\infty=b(\mu)$ and $L_\infty=b(d_{\rm log})$.
For arbitrary local views $V_q$ of measured processors the physical
radius is
\[
 b\left(\min_{q\in E}\ \min\{|e|:e_q=1,\ (He)|_{V_q}=0\}\right).
\]
\end{prop}
\begin{proof}
Split the support of a minimizing vector as evenly as possible.
The two inputs agree on the required data but require incompatible
answers. Conversely, two errors of weight at most $t$ with the same
data have a difference of weight at most $2t$. Below the indicated
threshold this forces equality, agreement modulo $S$, or equality
on the requested bit, respectively. Choosing a representative of
each attained view suffices for the physical bit test. For the
central logical test choose a single representative per syndrome.
\end{proof}

Thus $\mu$ compares \emph{all} nonzero stabilizers and nontrivial
logical words. A short displayed stabilizer only upper bounds $\mu$.
Changing a generating list can change local views even if both central
answers stay fixed.

\begin{thm}[Exact views and conversion]\label{thm:conversion}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Let $B_j(c)$ be a closed ball of $C$. Write $Q$ for either $P$ or
$L$. For $j\ge0$,
\[
 V^C_j(q)=B_j(o(q)),\qquad
 V^T_{2j+1}(q)=V^T_{2j+2}(q)=\bigcup_{c\in I(q)}B_j(c),
 \qquad V^T_0(q)=\varnothing .
\]
In particular, even with the best and worst incident assignments,
\begin{equation}\label{eq:conversion}
 \max_o Q^C_j(o)\ \le\ Q^T_{2j+1}=Q^T_{2j+2}\
       \le\ \min_o Q^C_{j+1}(o).
\end{equation}
For a specified target weight let $\tau_T,\tau_C(o)$ denote the
first successful round, with value $\infty$ if unreachable.
For a finite positive $\tau_C(o)$,
\[
 2\tau_C(o)-1\le \tau_T\le 2\tau_C(o)+1 .
\]
Two assignments have finite first times differing by at most one,
or all are unreachable. These conclusions also hold for the first
strict gain $L>P_\infty$, taking target $P_\infty+1$.
\end{thm}
\begin{proof}
Figure~\ref{fig:rounds} illustrates the inclusions on a path. A Tanner path from a qubit to a measured processor starts at some
incident check, then spends two edges per check transition. Conversely
each check transition lifts through a shared qubit. The incident
checks form a clique, so the union in the formula contains the owner's
$j$-ball and lies in its $(j+1)$-ball. A larger view can simulate
the smaller output function independently at every qubit. This
proves~\eqref{eq:conversion}, also after taking channel minima.
A $C$ policy at time $h$ gives a $T$ policy at $2h+1$.
If $h\ge2$, success at $2h-2$ would imply $C$ success at $h-1$.
For $h=1$ success at $T$ time zero would already give $C$ success at
zero. The assignment claim follows by simulating between the two
extremes in~\eqref{eq:conversion}.
\end{proof}

For a single bit per measured processor and positive encoded
dimension, $L^C_0=0$ for every assignment. In fact every output bit is
affine in its one observed bit. Subtract the zero-input correction,
which belongs to $S$. Success on singleton errors would then imply
$(1+AH)\F^E\subseteq S$ for a linear map $A$, forcing $\ker H=S$.
This argument need not apply to processors initially holding a block.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  cnode/.style={circle,draw=black,fill=white,minimum size=7mm,inner sep=0pt},
  qnode/.style={rectangle,draw=black,fill=white,minimum size=3.1mm,inner sep=0pt}]
\node[anchor=east,font=\bfseries] at (-.92,.2) {Tanner path};
\draw[black!75,thick] (-.68,.2)--(11.18,.2);
\foreach \j in {0,1,...,5}{
  \pgfmathtruncatemacro{\i}{\j-2}
  \draw[black!16] (2.1*\j,-.3)--(2.1*\j,-3.95);
  \node[cnode] at (2.1*\j,.2) {$c_{\i}$};}
\foreach \j in {0,1,...,4}{\node[qnode] at (2.1*\j+1.05,.2) {};}
\node[cnode,fill=black!85,text=white] at (4.2,.2) {$c_0$};
\node[qnode,minimum size=5mm,fill=black!18,text=black] at (5.25,.2) {$q$};
\node[above,font=\small] at (4.2,.6) {owner};
\node[above,font=\small] at (5.25,.6) {output};
\foreach \y/\leftindex/\rightindex/\shd/\txt in {
 -.80/2/2/12/{Check 0},
 -1.53/2/3/6/{Tanner 1--2},
 -2.26/1/3/12/{Check 1},
 -2.99/1/4/6/{Tanner 3--4},
 -3.72/0/4/12/{Check 2}}{
  \node[anchor=east] at (-.92,\y) {\txt};
  \path[fill=black!\shd,draw=black!35,rounded corners=4pt]
    (2.1*\leftindex-.31,\y-.21) rectangle (2.1*\rightindex+.31,\y+.21);
  \foreach \i in {0,...,5}{
    \ifnum\i<\leftindex\relax\else
      \ifnum\i>\rightindex\relax\else
        \fill[black] (2.1*\i,\y) circle (2.15pt);
      \fi
    \fi}}
\end{tikzpicture}
\caption{Five successive views of the same output on a path. Dots
mark available syndrome bits. The qubit $q$ lies between $c_0$ and
$c_1$, with $c_0$ assigned to write its bit in the check model.
From $q$ the first hop reaches both incident checks. Each further
check layer takes two Tanner hops. The nesting holds on every graph,
even when some successive views coincide.}
\label{fig:rounds}
\end{figure}

\subsection{The first strict gain can depend on the owner}\label{sec:owners}
Consider the square grid modulo the translation lattice
\[
 \Lambda=\{(u,v)\in(2\mathbb Z)^2:u+2v=0\bmod 5\}.
\]
Put qubits on edges, $X$ checks on vertex stars and $Z$ checks on
face boundaries. The quotient has $20$ vertices, $40$ edges and
$20$ faces. Both the primal and dual graphs are connected, bipartite
and $4$-regular. Each incidence matrix has rank $19$ since its only
row dependency is the sum of all rows. The code encodes two qubits.
In each list put a redundant all-ones row \emph{first}. It is the sum
over either color class. Keep all individual checks.

\begin{prop}[A sharp ownership gap]\label{prop:owners}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For these fixed lists $P_\infty=1$ and $L_\infty=2$.
Canonical ownership first gives $L^C>P_\infty$ at round one.
Assigning every edge in the $Z$ error channel to its even primal
endpoint delays this to round two, keeping the other assignment
unchanged. The Tanner onset is three.
\end{prop}
\begin{proof}
In either graph a silent selection has even degrees and hence
decomposes into cycles. The shortest nonzero lattice translation has
$\ell_1$ length six. Indeed none of the even vectors of length two
or four satisfies the congruence, and $(4,-2)$ does.
Every shorter cycle lifts to a closed planar walk and thus bounds a
binary sum of unit squares, which projects to a stabilizer. A shortest
path to $(4,-2)$ projects to a nontrivial cycle. Its winding vector
is nonzero modulo $2\Lambda$, since otherwise the half-vector would
be a shorter translation. Here winding modulo $2\Lambda$ adds on
binary cycles and vanishes on each square boundary, as is seen by
lifting each vertex once and summing the edge translation offsets
modulo $2\Lambda$. Both graphs have girth four. The central claims
follow from Proposition~\ref{prop:physical}.

The all-ones row sees the entire syndrome in one check round, and
every other check sees it in two. The zero-round obstruction above
applies. For the delay, normalize each correction by subtracting the
answer on zero syndrome. Consider a length-two path between even
vertices $a,b$. Its only fired checks are $a,b$. In one check round
an even owner sees no other even vertex, and the redundant bit is
zero. Only $a,b$ can write nonzero outputs. At $a$ the selected
incident edges give a vector $p_a$ on odd neighbors, extended by zero
to the whole odd class. This vector depends only on $a$ and must
have odd weight to match its syndrome. The zero syndrome at every
odd vertex forces $p_a=p_b$. The distance-two graph on the even
class is connected, so all $p_a$ are equal. No odd vertex touches
all ten even vertices. Hence their common support is empty, a
contradiction. For the Tanner graph the same impossibility at times
one and two follows from~\eqref{eq:conversion}, and time three
suffices by canonical ownership.
\end{proof}

The two offsets in the time conversion are therefore both needed,
even for one presentation and the same target. The redundant rows
serve only to exhibit the gap. The finite experiment below also
tests the original lists without them.

\section{Bounds from local syndrome views}\label{sec:cone-rank}

Fix one component, with syndrome matrix $H$ and stabilizer space
$S\subseteq\ker H$. Let $V_i$ be the set of rows of $H$ visible
at output $i$. Other syndrome inputs are fixed at zero on errors in
this component alone. All static information, including identifiers,
the presentation and arbitrary advice independent of the error, may
be built into the local functions.

\begin{thm}[Rank bound for nonlinear outputs]\label{thm:cone-rank}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Let $x\in S^\perp$, $z\in\F^E$, $x\cdot z=1$ and $J=\operatorname{supp}z$.
Suppose $(Hz)|_{V_i}=0$ for every $i\in\operatorname{supp}x$.
Then the guaranteed logical radius $L$ satisfies
\[
 L\le \max\left\{1,\max_{i\in\operatorname{supp}x}
       \operatorname{rank}H_{V_i,J}\right\}-1 .
\]
For a joint guarantee one may minimize over both components and all such pairs.
\end{thm}
\begin{proof}
Restrict errors $e$ to the coordinate space $\F^J$, extending by
zero. The correction bit $f_i$ is a Boolean function of the visible
syndrome. Its restriction factors through a basis of the row space
of $H_{V_i,J}$. Every Boolean function of $k$ bits has a multilinear
polynomial over $\F$ of degree at most $k$. Substitution of the
basis linear forms and reduction by $e_j^2=e_j$ preserve this upper
bound. Consequently
\[
 g(e)=x\cdot e+\sum_{i\in\operatorname{supp}x} f_i(e)
\]
has degree at most the maximum in the statement. Logical success
forces $g$ to vanish. A multilinear polynomial of degree at most
$k$ vanishing on the ball of radius $k$ vanishes everywhere, since
the coefficient on $A$ is $\sum_{B\subseteq A}g(1_B)$. But
$f_i(0)=f_i(z)$ for each term in the sum by local silence, so
$g(0)+g(z)=1$. This uses no constraint on the other observations.
In particular, $x$ may itself be a sum of measured rows when
$z$ has nonzero syndrome elsewhere.
\end{proof}

For positive encoded dimension let $a,b\ge1$ bound check weight
and the number of incident checks per qubit, respectively. Use one
row per processor for the following counts. Put $\gamma=(a-1)(b-1)$ and
$U_s=\sum_{j=0}^{s-1}\gamma^j$ with $U_0=0$. Then
\begin{equation}\label{eq:cone-count}
 L_r^C(o)\le a(b-1)U_r,\qquad
 L_r^T\le\max\{0,bU_{\lceil r/2\rceil}-1\}.
\end{equation}
Indeed a nontrivial logical $z$ admits $x$ as above by linear
separation. Bound ranks by row counts. A Tanner ball starting at a
qubit has at most $b$ first checks. A check ball starting at its owner
has one initial check and at most $a(b-1)$ first neighbors. Each
further check layer costs a factor at most $\gamma$, since on a
shortest path one cannot reuse the entering qubit. The counts also
apply with both check types in the graph if $b$ includes both.
In particular, with fixed degree bounds, reaching any fixed positive
fraction of a linear distance requires $\Omega(\log n)$ rounds.
For $\gamma=1$ these upper bounds grow only linearly. For grouped
checks take $a$ to bound the size of the union of supports and $b$
to count incident processors. If each block has rank at most $u$,
replace the visible row counts $1+a(b-1)U_r$ and
$bU_{\lceil r/2\rceil}$ by $u$ times those counts before applying
Theorem~\ref{thm:cone-rank}.

\begin{prop}[Agreement by connected components]\label{prop:component-gluing}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For $1\le t\le n$ and $2t<d_{\rm Q}$, where $d_{\rm Q}$ is the
minimum of the two channel distances $d_{\rm log}$,
\[
 L_{2t-1}^C(o)\ge t,\qquad L_{4t-1}^T\ge t .
\]
In fact each component returns its globally least syndrome fit in
weight order with a fixed lexicographic tie rule.
\end{prop}
\begin{proof}
At $i$, output bit $i$ of the least fit $u$ to the visible syndrome,
using the same coordinate order everywhere. A least fit is zero
off the qubits touched by the visible checks. Let $v$ be the global
least fit. Both weights are at most $t$. If they differ at $i$, take
the connected component $A$ through $i$ in the graph induced by
$\operatorname{supp}(u+v)$, joining qubits sharing a row of $H$.
In the Tanner graph every check meeting $A$ is at distance at most
$2|A|-1\le4t-1$ from $i$. In the check graph the owner's own row
through $i$ has zero inner product with $u+v$, so it contains at
least two members of $A$. Start with these two. While $A$ is not
exhausted, one more check meeting the current set can bring in
another member by connectivity. After at most $|A|-2$ steps all of
$A$ has been covered, and one final step reaches every incident
check. Thus check distance $|A|-1\le2t-1$ suffices. With grouped
rows choose a row through $i$ in the owner's block. In both models
every row meeting $A$ is visible and sees no other component
of the difference. Thus $H1_A=0$. Interchanging the two assignments
on $A$ preserves feasibility in both problems. The better of those
assignments, ordered by weight on $A$ and then by the induced
coordinate order, strictly improves one fit. This contradiction
gives agreement. The global fit differs from the error by a silent
vector of weight below $d_{\rm Q}$, hence by a stabilizer. For a
single channel the same proof uses $d_{\rm log}$ throughout.
\end{proof}

\paragraph{Uniform online work for a bounded target.}
For fixed $t$ the least-fit construction needs no identifiers of growing length. Let $D$ bound the degree of the measured incidence graph, including grouped nodes, and put $R=4t+4$, $V_s=1+\sum_{j=1}^{s}D^j$. Precolor its $2R$th graph power greedily using at most $V_{2R}$ colors. They distinguish every pair in a radius-$R$ neighborhood. Use the induced order on qubits in the fit, refined arbitrarily globally among repeated colors. Only the order within the visible fit is used. The measured rows, ports and colors of the relevant patch may be preloaded as bounded local data. A check within range sends its syndrome and its color by flooding, or by passing a padded vector indexed by colors with presence bits. Identical colors are never identified within range. Check hops correspond to two incidence steps, so even including all sites on visible rows the relevant patch lies within radius $R$. For at most $u$ bits per block this uses at most $(u+1)V_{2R}$ bits per port per hop. Direct enumeration tries at most $2^{V_R}$ assignments, each with at most $uV_R^2$ binary incidences to process. All these quantities are independent of length. Precoloring is static advice, not an online coloring algorithm. Setting $t=p+1$ with uniformly bounded $p$ proves the constant-work assertion. It gives no comparable cost at $t$ proportional to $n$.

\paragraph{An exact test for minimality.}
For prescribed views, take $M$ with kernel $S$. Give each bit $i$ a variable $y_{i,v}$ for every attained local view $v$. At target $t$ impose
\begin{equation}\label{eq:policy}
 \sum_i M_{:,i}y_{i,(Hx)|_{V_i}}=Mx\qquad (|x|\le t).
\end{equation}
The unknowns are truth-table entries, so the system tests even nonlinear decoders. It is infeasible precisely when row multipliers $a_x$ exist such that
\[
 \sum_{x:(Hx)|_{V_i}=v}a_x^\top M_{:,i}=0\quad\text{for all }i,v,
 \qquad \sum_x a_x^\top Mx=1 .
\]
This is the binary dual alternative. Feasibility at $r$ together with such a witness at $r-1$ characterizes the first positive onset at target $p+1$. A more local sufficient test is that every disagreement of weight at most $2t$ touching the output and silent on its view contains a nonzero stabilizer supported inside the disagreement. Toggling that stabilizer would improve one of the two complementary restrictions in the least-fit proof. This applies when $2t<d_{\rm log}$ and is sufficient even if the stabilizer misses the disputed bit.

\section{Changing the generators and the recovery time}\label{sec:delay}

On a single indecomposable square family, no change of qubits
is needed to separate logarithmic from linear time in the target
weight. At three check hops the two radii are at least
$328\,389\,233$ and exactly $2$, respectively. We first prove
the underlying delay mechanism, then combine it with the native
decoder in Theorem~\ref{thm:bare-gap}. The rest of the section
asks what full-range delay requires of the code.

The order of the quantifiers matters. The outer family below can be taken from the existence theorem of \cite[Thm.~2]{pk} over the binary field. In a fixed good LDPC family,
a nonzero measured row of bounded weight bounds $P_\infty$ by
splitting that stabilizer. Proposition~\ref{prop:component-gluing}
therefore gives a constant number of rounds sufficient for strict
logical gain eventually. The constant can depend on the family.

\begin{thm}[Sharp worst-case profiles]\label{thm:delay}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For each integer $q\ge1$ put $h=2^{q+1}$, $M=2^{2q+1}$.
From any asymptotically good CSS LDPC family one obtains another
such family with $P_\infty=h/2-1$ and, simultaneously for every
round $r\ge0$ and every incident ownership $o$,
\begin{equation}\label{eq:slow-profile}
 L_r^C(o)=\min\{L_\infty,\lfloor(r+1)/2\rfloor\},\qquad
 L_r^T=\min\{L_\infty,\lfloor(r+1)/4\rfloor\}.
\end{equation}
Here $L_\infty=b(d_{\rm Q})$. One may require connected graphs.
The same formulas hold in each channel with its own central
radius, even allowing the other type of check as a relay. Outputs must still belong to incident measured checks of their own channel.
Degree bounds may depend on $q$.
\end{thm}

In particular, for all sufficiently large lengths the first strict
gain occurs at $2P_\infty+1$ check rounds and $4P_\infty+3$ Tanner
rounds. Both times are worst possible by
Proposition~\ref{prop:component-gluing}. Given any prescribed $r$,
take $t=\lceil(r+2)/2\rceil$ and $q=\lceil\log_2(t+1)\rceil$.
Then $L_r^C(o)=L_{2r+2}^T=t-1<P_\infty$ eventually. Even a
single fixed $q$ rules out a universal exponential lower bound
up to logarithmically many rounds.

\begin{proof}
\emph{Building blocks.}
Evaluate the square-free monomials of degree at most $q$ on
$\F^{2q+1}$, taking the origin first, and let $D$ be their span.
The monomials are independent by uniqueness of multilinear
representation. This is the Reed--Muller code of order $q$.
Their number is $M/2$ by binomial symmetry.
The product of any two misses a variable, so has even evaluation
weight. Thus $D=D^\perp$. Its minimum weight is $h$. Indeed a nonzero
multilinear polynomial of degree at most $s$ in $m$ variables has
weight at least $2^{m-s}$ for $0\le s\le m$. In the decomposition
$f=f_0+x_m f_1$, the two slices together have weight at least
$|f_1|$ if $f_1\ne0$, and otherwise have twice the weight of $f_0$.
This gives the bound by induction, with $s=m$ trivial. A monomial
of degree $q$ attains it.

Use $D$ for both stabilizer spaces of a state on $M$ qubits.
For a one-qubit inner code use both spaces equal to the shortening
$D_0$ at the origin, generated by the punctured nonconstant monomials.
It has dimension $M/2-1$ and minimum weight $h$. Its dual is the
puncturing of $D$ by inclusion and dimension. The other coset
of $D_0$ in this dual has minimum weight $h-1$, attained by the
punctured evaluation $p$ of $\prod_{j=1}^q(1+x_j)$. Since $p$ has
odd weight it represents both members of a logical pair.

\emph{Protecting the physical radius.}
Encode each qubit of the outer family in this inner code, retaining
the inner rows and lifting every outer check by replacing its ones
by $p$. Commutation follows from $p\perp D_0$ and $p\cdot p=1$.
Every silent component has block form $s_j+c_jp$ with $s_j\in D_0$
and $c$ silent in the outer code. It is a stabilizer precisely when
$c$ is. Hence dimension is unchanged and distance is multiplied by
$h-1$, with equality by lifting a minimum outer logical. The minimum
nonzero silent weight is between $h-1$ and $h$. All row and column
weights remain bounded for fixed $q$. More precisely, outer bounds
$a,b$ on row and column weights per type give core bounds
$\max\{M/2,(h-1)a\}$ and $M/2-1+b$.

\emph{Delaying one parity.}
For outer length $N$ append $B$ state blocks, taking
$B=(h-1)N$ for the full profile. In one measured type retain every
nonconstant monomial row in each block. Replace the constant rows
$w_j$ (all ones on block $j$) by
\[
 w_1+w_2,\ w_2+w_3,\ \ldots,\ w_{B-1}+w_B,\ w_B .
\]
Keep the other type unchanged. This invertible basis change preserves
the state. Append a second such chain with the types exchanged.
The two chains add $2BM$ qubits and no logical degrees of freedom.
The total length is $(M-1)N+2BM$.
Their nonzero silent words have weight at least $h$.
Thus the family retains linear dimension and distance, and its
minimum nonzero silent weight is $h-1$ or $h$. Both yield the claimed
$P_\infty$ by the central splitting bound and syndrome injectivity
below half the minimum. Every chain row has weight at most $2M$,
and each qubit meets at most $M/2+1$ rows per type.

\emph{Indistinguishable views.}
For $0\le j\le B-3$, select the origin of each of the first
$k=j+2$ blocks in the component measured by the modified rows.
Split the selection between two errors as evenly as possible.
Their syndrome difference is a single bit at $w_k+w_{k+1}$,
since every nonconstant monomial vanishes at the origin.
Any owner incident to the first block is at check distance at least
$k-1=j+1$ from this bit. Indeed the largest block index touched by
a check increases by at most one per check edge and starts at most
at two. A first-block qubit has Tanner distance at least $2j+3$.
Consequently the two corrections agree throughout the first block
at check time $j$ or Tanner time $2j+2$. Yet the two errors have
opposite first-block parities, and every stabilizer has even parity
there. At least one error fails. The exchanged chain gives the same
obstruction in the other component. Thus
\[
 \max\{L_j^C(o),L_{2j+2}^T\}
 \le \lceil(j+2)/2\rceil-1=\lfloor(j+1)/2\rfloor .
\]
In either channel the distance is at most $(h-1)N=B$ for positive
encoded dimension. For $j\ge B-2$ the central bound is already at
most $\lfloor(j+1)/2\rfloor$. Proposition~\ref{prop:component-gluing}
gives all the matching lower bounds. Tanner times $2j+1,2j+2$
have identical views, and time zero has no input. This proves
\eqref{eq:slow-profile}.

\emph{Optional connected presentation.}
Discard any empty core rows. In each chain add the adjacent sums
$w_i+w_{i+1}$ as redundant checks of the unmodified type, so the
chain is connected in each graph. For each type separately, order
the connected components of the core between the two chains.
Choose one row in every component, using $w_B$ in each chain.
For every consecutive pair add the sum of its chosen rows.
All new checks are redundant. Row weights grow by at most a factor
two, and each chosen row is used in at most two links. The new
links touch a chain only at its last block. For the prefix test
in that chain they carry zero syndrome difference, and no shortcut
can enter from elsewhere before reaching the last block.
Thus the same distance argument holds with both types of relays.
\end{proof}

\paragraph{Finite instances.}
Use the $[[7,1,3]]$ outer code given by the same shortening at
$q=1$. Figure~\ref{fig:growth} depicts the connected case. For the table use the shorter $B=r+3$ chains without the
optional links and choose the inner $q$ by the prescribed-$r$ rule.
For either check type the rank is
$7(M/2-1)+3+BM=(n-1)/2$ and $n=7(M-1)+2BM$.
The minimum silent weight is exactly $h$ here, since the outer
minimum silent weight is three. The script
\texttt{anc/verify\_structure.py} constructs both matrices, checks
commutation, ranks and degrees, computes the distances by constituent
weight enumeration, and tests the two pairs of local views against
every incident owner. The two weights below refer to one pair.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$r$ & $M$ & $n$ & rank per type & $d_{\rm Q}$ & $P_\infty$
& weights & $L_r^C(o)=L_{2r+2}^T$\\
\midrule
0 & 8 & 97 & 48 & 9 & 1 & $1,1$ & 0\\
1 & 32 & 473 & 236 & 21 & 3 & $1,2$ & 1\\
2 & 32 & 537 & 268 & 21 & 3 & $2,2$ & 1\\
3 & 32 & 601 & 300 & 21 & 3 & $2,3$ & 2\\
4 & 32 & 665 & 332 & 21 & 3 & $3,3$ & 2\\
\bottomrule
\end{tabular}
\end{center}
A further check uses the connected construction at $q=1$ with $B=21$
and the same outer code. It has $n=385$, rank $192$ in each type,
$d_{\rm Q}=9$, maximum row weight $16$ and maximum column weight
six per type. All nineteen prefix tests per channel give check
distances $1$ through $19$ and Tanner distances $3,5,\ldots,39$,
also when the other type can relay. Thus its logical radius first
exceeds one at times three and seven, and first reaches four at
times seven and fifteen, respectively.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.37cm,y=.73cm]
\node[anchor=west,font=\small\bfseries] at (-.4,4.87) {Exact profile for $n=385$};
\foreach \i in {1,2,3,4}{
 \draw[black!14] (0,\i)--(16.5,\i);
 \node[left] at (0,\i){$\i$};}
\draw[->] (0,0)--(17,0) node[below] {$r$};
\draw[->] (0,0)--(0,4.48);
\foreach \i in {0,3,7,11,15}{\node[below] at (\i,0) {$\i$};}
\draw[black,thick] (0,0)-|(1,1)-|(3,2)-|(5,3)-|(7,4)--(16.3,4);
\draw[black,densely dashed,thick] (0,0)-|(3,1)-|(7,2)-|(11,3)-|(15,4)--(16.3,4);
\draw[black!60,dotted,thick] (0,1)--(16.3,1);
\node at (9.3,3.6) {Check};
\node at (13,2.65) {Tanner};
\node[black!75] at (13.2,.64) {Physical ceiling};
\end{scope}
\begin{scope}[shift={(8.2,0)},x=.37cm,y=.73cm]
\node[anchor=west,font=\small\bfseries] at (-.5,4.87) {Required or sufficient rounds};
\draw[->] (0,0)--(16.9,0) node[below] {$t$};
\draw[->] (0,0)--(0,4.48);
\draw[black,very thick] (0,0)--(15.7,4);
\draw[black,densely dashed,very thick] (0,0) .. controls (1.3,.98) and (4,1.43) .. (15.7,1.85);
\node[anchor=west] at (1.1,3.36) {Delayed family};
\node[anchor=west] at (4.1,.91) {Schedule upper bound};
\end{scope}
\end{tikzpicture}
\caption{Left, guaranteed radius on the connected finite example. First gain occurs at three or seven hops depending on who writes the bit. Right, schematic growth before saturation. The delayed family requires linear time in the target weight. A geometric decrease of a suitable potential gives logarithmic time, with schedule-dependent constants.}\label{fig:growth}
\end{figure}

\subsection{The same delay without adding qubits}\label{sec:bare}

Call a CSS code \emph{indecomposable} if no partition of its qubits
into two nonempty sets splits both stabilizer row spaces as direct
sums on the two parts. Equivalently, no such coordinate projection
preserves both spaces. This tests the code itself. Connectivity of a
particular list of generators would be weaker.
Equivalently the codespace has no tensor splitting on these
coordinates. The normalized projector is the sum of the stabilizers
divided by $2^n$. If it factors, the Pauli expansions of its reductions
contain only operators supported on the respective sides. Comparing
coefficients gives the two projections. Conversely the two splittings
factor the sum. A circuit across the cut can change this property.

\begin{thm}[Delay by a change of generators alone]\label{thm:bare}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Start with any indecomposable good CSS LDPC family with scalar rows.
For some $c>0$ and all sufficiently large $n$, one can change the
two measured lists by invertible row operations so that
\eqref{eq:slow-profile} holds for all incident owners through
$R\ge c\log n$ check rounds and $2R+2$ Tanner rounds.
The conclusion holds in each channel with its own central radius,
including when either type may relay. Owners still measure their
own type. The same formulas hold for $P$ with cap $P_\infty$.
There is no change in the qubits, either row space, either central
radius, $k$, the distances or indecomposability. The number of
rows stays fixed, and both row and column weight bounds per type
increase by at most a factor two. Independent lists stay independent.
\end{thm}

\begin{proof}
Join qubits lying in a common old row of \emph{either} type to form
the graph $G$. Choose $m=R+2$ sites $v_1,\ldots,v_m$ with the same
pair of column weights $(b_X',b_Z')$ and
\[
 d_G(v_i,v_j)\ge |i-j|+2\quad (i\ne j).
\]
Both weights are positive. Indeed a zero column at distance greater
than one gives a one-site stabilizer, which splits off that site.
If $b_X,b_Z$ bound the column weights and $D\ge1$ bounds the degree
of $G$, some pair occurs at least $n/(b_Xb_Z)$ times. Greedily
select from this class, deleting a closed radius-$m$ ball at each
step. Each deletion costs at most $(D+1)^m$ sites by counting walks
with pauses. Thus $m=\lfloor\frac12\log_{D+1}n\rfloor$ works
eventually, even with all mutual distances at least $m+1$.
No expansion assumption is needed.

For each type separately, list all rows through $v_i$ as
$h_{i,a}$, $1\le a\le b'_{\rm type}$, in arbitrary order.
These lists are disjoint. In place of each listed row measure
\[
 g_{i,a}=h_{i,a}+h_{i+1,a}\quad(i<m),\qquad g_{m,a}=h_{m,a}.
\]
Leave all other rows untouched. Back substitution recovers the old
lists, including any dependencies. Each old row contributes to at
most two new rows and each new row uses at most two old ones.
This proves the algebraic and degree assertions. For the greedy
choice, the two supports in a sum are at old distance at least
$m-1$. These measurements are not geometrically local in the
original graph. Their weight is bounded but their diameter grows.

To rule out shortcuts put $A_i=N_G[v_i]$, the closed neighborhood.
The sets have pairwise distances at least $|i-j|$. The height
\[
 \lambda(u)=\min\bigl\{m,\ \min_{1\le i\le m}
                  (i+d_G(u,A_i))\bigr\}
\]
equals $i$ on $A_i$ and changes by at most one across an old edge.
Hence the heights in any untouched row differ by at most one.
The same holds for each new row, since it lies in $A_i\cup A_{i+1}$
or in $A_m$. This argument covers the two types together.

Fix a channel and $2\le s\le m$. Split the first $s$ selected sites
as evenly as possible between two pure errors in this channel. Their
syndromes differ exactly on the rows $g_{s,a}$, including the
terminal case $s=m$. The opposite syndrome is zero on both inputs.
Every stabilizer correction preserves the required parity on the
support of the \emph{old} row $h_{1,1}$, since it is orthogonal to
the stabilizer space of this channel. The two errors have different
parities there, as only $v_1$ of the selection lies on that row.

All outputs on this support have height one. Any incident owner
therefore starts on a row of minimum height one. Intersecting rows
have minima differing by at most one, whereas every changed syndrome
row has minimum height $s$. Thus all these owners have check
distance at least $s-1$ from the difference. A Tanner path starts
at one of the outputs, takes one edge to an incident row and then
two edges per check step, giving distance at least $2s-1$.
The corrections must agree throughout the parity support up to
times $s-2$ and $2s-2$, respectively. They cannot both be right.
With $j=s-2$ this gives
\[
 \max\{L_j^C(o),L_{2j+2}^T\}
 \le \lceil s/2\rceil-1=\lfloor(j+1)/2\rfloor .
\]
This covers $0\le j\le R$. The extra two sites supply the prefix
test at the last requested round. At Tanner time zero no input is
visible. Monotonicity, the central caps and
Proposition~\ref{prop:component-gluing} give equality throughout.
For physical recovery the same least fit is the error itself when
$2t<\mu$, giving the matching lower bound there too.
\end{proof}

\begin{prop}[A bounded diameter variant]\label{prop:bare-near}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
All the conclusions of Theorem~\ref{thm:bare} hold with every new
support of diameter at most five in the old graph $G$. One can take
$R=\lfloor\operatorname{diam}(G)/3\rfloor-1$.
\end{prop}
\begin{proof}
The graph $G$ is connected since otherwise its components would
split both spaces. Write $\delta=\operatorname{diam}(G)$, so
$n\le(D+1)^\delta$. On a shortest path of length $\delta$ select
the sites at positions $0,3,6,\ldots,3\lfloor\delta/3\rfloor$.
Every subpath is shortest, so their distances are $3|i-j|$ and the
same height construction applies with $m=1+\lfloor\delta/3\rfloor$.
We can now dispense with matching column weights.

In each type concatenate the nonempty lists of all rows at successive
sites, obtaining $u_1,\ldots,u_b$. No row occurs at two sites.
Replace these by $u_a+u_{a+1}$ for $1\le a<b$ and $u_b$ at the
end. All other rows stay fixed. The transformation is triangular
with diagonal one. Row weights at most double, and each old
incidence contributes to at most two new ones, including for the
last row. Hence column weights at most double too. Each sum uses
one site or two consecutive sites, so its support has old diameter
at most $1+3+1=5$ and height variation at most one, even with
cancellations within a list. An empty row is isolated. Give its support diameter zero and omit it from height minima.

In the prefix test of length $s$ the old syndrome difference on
the concatenated list is a string of ones through the last index
of site $s$, then zeros. Off the list it vanishes. Exactly one
new bit changes, at that last index, including $u_b$ when $s=m$.
Its row has minimum height $s$. The old parity on $u_1$ still
requires opposite answers. The same distance and splitting
argument now proves the bounds through $R=m-2$. The locality
assertion concerns only the forward measurements in $G$. It
assumes no Euclidean embedding and gives no bounded local inverse.
\end{proof}

\paragraph{How late can the first gain be?}
For any fixed starting family, eventually the two onset times are
exactly $2p+1$ and $4p+3$, where $p=P_\infty$ at that length.
Indeed $p$ is uniformly bounded by the weight bound on nonzero
stabilizer rows and $L_\infty$ grows linearly. Consequently one
cannot postpone the gain past an arbitrary prescribed constant
while holding the starting family fixed. The construction does
exclude any uniform exponential lower bound through logarithmically
many rounds even for that fixed family.

To obtain onset later than a given $r_0$, one may choose the starting
family first, allowing its degree bounds to depend on $r_0$.
Indecomposable good families exist. Split any good CSS LDPC family
member into indecomposable factors and take one with rate at least
the original rate, possible by additivity of dimension. Its distance
is at least the original distance, by extending logical words by
zero, so its length is linear in the original length. Restricting
the rows to that factor preserves the degree bounds.

Apply just the one-qubit inner encoding of Theorem~\ref{thm:delay}
to such a family, with $2^{q+1}-1>r_0$. This gives a good starting
family with $p=2^q-1$. To check indecomposability, any stabilizer
supported in one inner block belongs to $D_0$ there. Otherwise its
outer projection would be a one-site stabilizer. Every pair of
distinct nonzero points of $\F^{2q+1}$ lies in an affine
$(q+1)$-flat avoiding zero. Take a linear functional equal to one
on both points and choose the flat inside its level-one hyperplane.
The indicator of that flat is a product of $q$ affine linear forms
and shortens to a word of $D_0$ of weight $h$. A splitting that
separated the two points would project this word to a nonzero
one-block stabilizer of weight below $h$. Thus the blocks stay
whole. Any split into whole blocks projects, via the two inner
coset labels, to a split of the outer code. This too is impossible.
The change of generators now adds no qubits and gives both desired
delays. One can take row bases before applying it if desired.

\paragraph{An independent-list test.}
On the $32$ by $10$ square torus put qubits on edges and take
vertex stars and face boundaries. Delete the star at $(28,5)$
and the face with that lower left corner. Use the horizontal edges starting at
$(3i,0)$, $0\le i<8$, in that order. Their distances obey the
required separation since horizontal midpoint coordinates change
by at most one modulo $32$ per old edge of $G$. Match incident
rows by increasing $(y,x)$ in each list.

The resulting code has parameters $[[640,2,10]]$. In each type
there are $319$ independent rows, $305$ of weight four and $14$
of weight eight. The column counts at weights one through four
are $(4,587,42,7)$. Both channels have $\mu=4$, $P_\infty=1$
and $L_\infty=4$. The finite check in \texttt{anc/verify\_chain.py} compares
reduced bases before and after the change. Each reduced basis row
has inclusion-minimal support in its space by its pivot columns.
The supports together connect all qubits, ruling out a direct sum.
The script excludes silent words of weights one to three by column
tests and exhibits weight four. For distance it checks two
independent winding parities on silent words modulo stabilizers.
Each is represented by a family of disjoint parallel cuts, of
family sizes $32$ and $10$ in some order, equivalent modulo measured rows.
A nonzero parity requires a hit on every cut of its family, and a
logical word of weight ten attains the bound.

For $s=2,\ldots,8$ the script checks the two changed syndrome
bits per prefix and all incident owners on the union of
the first two old row supports at $v_1$. This covers all $128$
assignments there in each channel. The minimum distances are
$1,\ldots,7$ in $C$ and $3,5,\ldots,15$ in $T$, with or without
the other relays. The first gain occurs at three and seven hops
respectively. The universal bounds attain the central cap at seven
and fifteen hops, so the exact profile here extends to all rounds.

\subsection{When does locality force a first gain?}\label{sec:local-gain}

For a fixed LDPC family the first gain already takes bounded time.
Here we ask whether the bound survives as the check and qubit
degrees vary across families. Write $t=p+1$. For one channel this is
$\lceil\mu/2\rceil$. For a joint result use the smaller of the two
thresholds and prove both guarantees at that same $t$. We require
$2t<d_{\rm log}$ in each channel considered. This is precisely the
central feasibility condition.

\paragraph{Why a fraction of the physical radius suffices.}
A short view need only rule out small disagreements.
If a difference between two fits reaches far, it must pay this
minimum weight repeatedly in disjoint neighborhoods. If it stops
nearby, the fits can exchange the entire connected piece.
This argument needs neither a decomposition of stabilizers nor
a restriction on relations among generators.

We use scalar measurements in this subsection and the next.
Use the measured site graph $F$, joining qubits sharing an $H$-row.
Write $B^F_j(i)$ for a closed ball and $V_b(i)$ for the rows
meeting $B^F_{b-1}(i)$, where $b\ge1$ is integral.
These are exactly the data available at Tanner time $2b-1$.
Define
\[
 D_b=\min_i\min\{ |x| : x_i=1,\ (Hx)|_{V_b(i)}=0\}.
\]
This minimum gives the physical threshold by
Proposition~\ref{prop:physical}. A witness at $i$ may be truncated
to $B^F_b(i)$ without changing the constraints.
Call a restriction \emph{stabilizer-free} if its occupied sites
contain no support of a nonzero $s\in S$. Define $\widetilde D_b$
by the same minimum with $x$ supported in $B^F_b(i)$ and
stabilizer-free, taking the empty minimum as infinity.

\begin{lem}[From physical to logical recovery]\label{lem:pack}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Let $1\le t\le n$, $2t<d_{\rm log}$ and let $1\le m\le\widetilde D_b$ be
integral. With
\begin{equation}\label{eq:packed}
 u=\left\lfloor\frac{2t+1}{m+1}\right\rfloor,\qquad
 J=b+(2b+2)u ,
\end{equation}
one has $L^C_J(o),L^T_{2J-1}\ge t$ for every incident owner.
The assembled answer is the globally least fit with the
public tie rule. When $m\ge t$, $J\le 3b+2$.
\end{lem}
\begin{proof}
At $i$ minimize weight, then lexicographic order, on the constraints
in $V_J(i)$. These data fit in the stated views by
Theorem~\ref{thm:conversion}. Let $w$ be the sum of this fit and
the global minimum with identical ties. For the promised inputs
$|w|\le2t$. Suppose $w_i=1$. In the component of $i$ on its support
in $F$, consider distances from $i$ in the \emph{ambient} graph $F$.

If the component reaches distance $(2b+2)u$, choose occupied centers
at distances $(2b+2)j$ for $0\le j\le u$ along a path to that layer.
No nonzero $s\in S$ can be supported in $w$. On that support
the fits are complementary, so toggling $s$ strictly improves one
of them in weight, or in the tie case improves one at the first
changed bit. Both toggles preserve all constraints of the respective
fits. At each center $v$ we have $V_b(v)\subseteq V_J(i)$, so
the restriction of $w$ to its $b$-ball is admissible in
$\widetilde D_b$ and costs at least $m$.
These balls are disjoint.
For each successive pair there is also an occupied site at the
intervening distance $(2b+2)j+b+1$, $0\le j<u$, outside all the balls.
Thus
\[
 2t\ge |w|\ge(u+1)m+u>2t ,
\]
a contradiction, including when $u=0$. Otherwise the entire component
lies within $B^F_{J-1}(i)$. Every row touching it is visible and
touches no other component. Its indicator is therefore silent.
Exchanging the two restrictions to this component improves one fit
in the common order, again impossible. Thus every bit agrees with
the global fit, which is logically correct since $2t<d_{\rm log}$.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[black!22] (7.5,-.3)--(7.5,3.55);
\node[font=\bfseries] at (3.5,3.25) {A disagreement that leaves the view};
\foreach \x in {1.05,3.45,5.85}{
  \filldraw[draw=black!75,fill=black!7] (\x,1.69) ellipse (.89cm and .83cm);
  \node at (\x,2.10) {$\ge m$};
  \foreach \dx/\dy in {-.44/-.29,-.25/-.49,.26/-.35,.50/-.16}{
    \fill[black!60] (\x+\dx,1.69+\dy) circle (1.5pt);
  }
}
\draw[black,thick,->] (.12,1.69)--(7.10,1.69);
\foreach \x in {1.05,3.45,5.85} \fill[black] (\x,1.69) circle (2.3pt);
\foreach \x in {2.25,4.65} \filldraw[fill=white,draw=black,line width=.8pt] (\x,1.69) circle (2.5pt);
\node at (3.45,.23) {Three balls cost at least $3m+2$ sites};
\node[font=\bfseries] at (11.3,3.25) {A path with two visible ends};
\begin{scope}[shift={(8.3,.97)}]
\foreach \x in {0,...,12} \draw[black!32] (.49*\x,0)--(.49*\x,1.47);
\foreach \y in {0,...,3} \draw[black!32] (0,.49*\y)--(5.88,.49*\y);
\fill[black,opacity=.11] (-.22,-.22) rectangle (1.19,1.18);
\fill[black,opacity=.11] (4.69,-.22) rectangle (6.10,1.18);
\draw[black,very thick] (0,0)--(5.88,0);
\foreach \x in {0,5.88} \fill[black] (\x,0) circle (3.2pt);
\end{scope}
\node at (11.24,.23) {Each end alone has odd boundary};
\end{tikzpicture}
\caption{Left, occupied centers at successive distances $2b+2$ apart.
Each intervening layer contributes a further site. Right, the bottom
of the square grid in Theorem~\ref{thm:grid-delay}. A correction
difference confined to disjoint end regions cannot have the required
boundary.}\label{fig:packing}
\end{figure}

\paragraph{The geometry and the measurements.}
Fix a public graph $G$ on the qubits, and put $U_i=B^G_R(i)$.
It can be specified before choosing any measured list. The following
two requirements refer to the same channel.
\begin{enumerate}
\item Every measured row has $G$-diameter at most $a$.
\item For each $i$, every vector of $\operatorname{row}H$ supported
in $U_i$ is in the span of the rows in $V_b(i)$.
\end{enumerate}
The second requirement measures the inverse in actual communication
hops. It allows cancellations outside $U_i$. It follows, for instance,
if every such vector is generated inside $B^G_{R+c}(i)$ and each
edge of $G$ costs at most $s$ steps in $F$. Then $b=1+s(R+c)$ works.
Merely bounding the diameter of the new rows gives no such inverse.

\paragraph{Expansion inside a patch.}
For $K=\ker H$ write
\[
 \sigma_R=\min_i\min_{z\in K,\ z_i=1}
             |\operatorname{supp}z\cap B^G_R(i)|.
\]
For $\widetilde\sigma_R$ minimize over just those $z$ for which
$z|_{U_i}$ is stabilizer-free. This tests the restriction, even when
$z$ itself is a stabilizer. Both tests use only the code and geometry.
If $|U_i|$ is less than the opposite logical distance, it is enough
to test $z\in S$. Indeed the annihilators of the projections of
$K$ and $S$ onto $U_i$ are the shortenings of $\operatorname{row}H$
and $S^\perp$ to $U_i$. They agree by that distance bound.

\begin{thm}[Two-way locality and expansion]\label{thm:patch}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Every CSS presentation with the two locality properties satisfies
\begin{equation}\label{eq:sandwich}
 \sigma_R\le D_b\le\sigma_{ab},\qquad
 \widetilde\sigma_R\le\widetilde D_b\le\widetilde\sigma_{ab}.
\end{equation}
Let $t=P_\infty+1$ with $2t<d_{\rm log}$.
If $\widetilde\sigma_R\ge\alpha t$ for $\alpha>0$, the first gain
occurs by $J$ check hops for every owner and $2J-1$ Tanner hops,
with $m=\lceil\alpha t\rceil$ in~\eqref{eq:packed}. In particular
for $0<\alpha\le1$,
\[
 J\le b+(2b+2)\lfloor 2/\alpha\rfloor .
\]
For $\alpha=1$ the bounds are $3b+2$ and $6b+3$, respectively. Apply the theorem in
both channels for the joint statement. The constants are uniform
in length, rate, distance, degree and $p$ at fixed $b,\alpha$.
\end{thm}
\begin{proof}
Truncate a local witness to $B_b^F(i)$, extending by zero.
It still annihilates $V_b(i)$, hence all checks shortened to $U_i$
by the inverse. Their common kernel on $U_i$ is the projection
of $K$ by duality, so this restriction extends to a silent word
through $i$. It remains stabilizer-free if required, even when
$U_i$ extends outside the measured ball. Conversely,
$B_b^F(i)\subseteq B^G_{ab}(i)$ by forward locality. Truncating
a silent word to the former preserves silence on $V_b(i)$ and
any stabilizer-free condition on the latter.
Lemma~\ref{lem:pack} now applies. The displayed estimate follows
from $(2t+1)/(\alpha t+1)\le 2/\alpha$.
\end{proof}

The refinement can be strict. For a full patch and full view
the ordinary minima equal $\mu$ while both refined minima equal
$d_{\rm log}$, since a least logical word cannot contain a stabilizer.
But at first gain $\mu\ge 2t-1$, and every discarded restriction
costs at least $\mu$. Thus the two tests at threshold $\alpha t$
are \emph{equivalent} for $0<\alpha\le1$. The distinction can
improve~\eqref{eq:packed} at larger thresholds or other targets.

Only the inverse is needed for sufficiency. If it holds uniformly
at each fixed radius and $a$ is uniform, $\sigma_R=\Omega(t)$ for
some fixed $R$ is equivalent to $D_b=\Omega(t)$ for some fixed $b$,
and likewise for the refined quantities. Neither condition is
necessary for logical onset (Theorem~\ref{thm:heavycap}).
For the delayed presentation of Theorem~\ref{thm:bare}, a prefix of
$s$ sites annihilates all measurements within Tanner distance $2s-2$
of the first site, but has odd parity on the first old check.
Reconstructing even that one old outcome there needs at least
$2s-1$ Tanner hops. The bounded-diameter variant has the same defect.

\paragraph{A converse about changes of generators.}
Take two scalar lists $A,H$ for the same CSS channel, spanning
the same measured space with the same stabilizer space $S$.
Suppose each $A$-row has $G$-diameter at most $a$ and $H$ has
the inverse property at radius $a$ with cost $b$. For either
physical or logical recovery, denoted by $Q$, and all integers $s\ge1$,
\begin{equation}\label{eq:simulate}
 Q^T_{2bs-1}(H)\ \ge\ Q^T_{2s-1}(A).
\end{equation}
Indeed an $A$-row through $i$ is a sum of $H$-rows in $V_b(i)$.
Each of its other sites occurs in at least one summand, so one
$A$-site step costs at most $b$ steps in $F$. From $i$, reconstruct
each desired row through sites at $A$-distance at most $s-1$.
The required $H$-rows meet the ball of radius $b(s-1)+b-1$.
This proves the simulation, including for nonlinear policies.

In particular, when each list has a uniform inverse covering the
other's diameter in one geometry, bounded onset is invariant. If an
$A$-owner succeeds in $j$ check hops, every $H$-owner succeeds
in at most $b(j+1)$, and conversely with the other inverse cost.
Thus an unbounded speed ratio on the same code forces a failure
of uniform local simulation in at least one direction. No expansion
assumption is needed for this comparison.

\subsection{How much expansion is needed?}\label{sec:shells}
We give tests using check incidences and ordinary syndrome weights.
Let $A$ be any list of intrinsic checks from $\operatorname{row}H$,
each of diameter at most $a_0\ge1$ in $G$. They need not be measured.
Assume positive integers $t\le\lceil\mu/2\rceil$, $r\ge1$ and
$\beta>0$. For first gain take $t=p+1$ with $2t<d_{\rm log}$.
Suppose for $|x|<t$ that
\begin{equation}\label{eq:short-exp}
 |Ax|\ge\beta |x| .
\end{equation}
Reduced syndrome expansion with respect to $S$ implies this estimate
because $2|x|<\mu$ makes $x$ minimum modulo $S$.

\begin{prop}[Expansion across successive shells]\label{prop:shells}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For each $0\le j<r$ let $c_j\ge1$ bound, uniformly over $i$, the
number of $A$-rows through any one site outside $B^G_{ja_0}(i)$ that
also meet that ball. Then
\begin{equation}\label{eq:growth-test}
 \sigma_{ra_0}\ge
 \min\left\{t,\ \prod_{j=0}^{r-1}(1+\beta/c_j)\right\}.
\end{equation}
Thus a product of order at least $t$ in a fixed number of layers,
together with the inverse at that radius, gives degree-independent
onset. For example $c_j\le C\beta\,t^{-1/r}$ suffices for fixed $C,r$.
\end{prop}
\begin{proof}
Restrict $z\in K$, $z_i=1$, to the $j$th ball, obtaining $x$.
If $|x|<t$, at least $\beta |x|$ rows are odd there. Each is even on
$z$, hence meets an occupied site outside in the next shell. Each
such site pays for at most $c_j$ odd rows. This multiplies the
occupied count by at least $1+\beta/c_j$ until it reaches $t$.
\end{proof}

\paragraph{A logarithmic bound without assuming a local inverse.}
Take $A=H$ and $G=F$. Let $B$ bound the column weight of $H$ and
$r=\max\{1,\lceil\log_{1+\beta/B}t\rceil\}$. The same shell argument
works directly on a witness for $D_r$, since every row meeting
$B^F_{r-1}(i)$ is visible. Thus $D_r\ge t$, and
\[
 \tau_C\le 3r+2,\qquad \tau_T\le6r+3 .
\]
This uses expansion only below $t$. It drops both the short lifts
and the coefficient expansion of Theorem~\ref{thm:glue} for this
target. It does not give exponential growth to linear weight.
A fixed lower bound on $\beta/B$ in this argument gives a logarithmic
bound in $p+1$. A fixed number of shells with product
$\Omega(t)$ in~\eqref{eq:growth-test} is a stronger hypothesis.

\newtheorem{normcase}{Proposition}
\renewcommand{\thenormcase}{\thethm a}
\begin{normcase}[Sharpness without an inverse]\label{prop:normalized}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
There are good CSS LDPC families indexed by $h=2^{q+1}\to\infty$
with $t=p+1=h/2$. In both channels $|Hx|\ge\epsilon B|x|$ for
$|x|<t$, with absolute $\epsilon>0$ and $B$ the maximum column
weight, yet first gain requires $\Omega(\log t)$ hops for every owner.
Degree bounds may depend on $h$.
\end{normcase}
\begin{proof}
Use the core and the two chains of Theorem~\ref{thm:delay}, starting
from one fixed good family. On each chain replace the differences in
the delayed type by an invertible parity matrix $A$ on its $m$ blocks.
We need row and column weights at most seven, $|Ay|\ge3|y|$ for
$|y|\le t$, and a bipartite tree neighborhood of radius $2r+2$
at the first column with all interior degrees at least six, where
$r=\lfloor\log_8 t\rfloor$.

Take seven independent uniform matchings between $m$ columns and
$m$ rows. For fixed $h$ as $m\to\infty$, the indicated exploration
has collision probability $O_h(1/m)$ by exposing one partner at a
time. With probability tending to one every set of $k$ columns,
$1\le k\le t$, has at least $5k$ neighbors in the first six
matchings. Indeed the union bound for each $k$ is at most
$\binom mk\binom m{5k-1}((5k-1)/m)^{6k}=O_h(1/m)$.
At least $4k$ neighbors are hit once. Sum these matchings over
$\F$ and add a subset of the seventh to make $A$ invertible.
The determinant in the seventh-edge indicators is multilinear
with top coefficient one, so some binary choice works.
At most $k$ odd positions are lost.

We detail the normalization since boosting only the block parities
would miss errors away from the origins. In $D$ measure all affine
$(q+1)$-flat indicators, and in $D_0$ all those avoiding zero
(shorten when appropriate). They span by partitioning the supports
of the corresponding monomials into flats. In the delayed type use
$D_0$ on each full state block and for every row of $A$ measure
the sum over its selected blocks of the same linear flat, once
for each of the $W$ linear $(q+1)$-flats. Modulo the inner rows
these implement $A$ on the missing constant rows. Retain the outer
core lifts. Thus $B\le8W+O(1)$.

Of the $W$ affine flats through a point, a fraction at least $1/7$
miss any specified $a\le h/2$ other points for large $h$.
Indeed translate the point to zero. The inclusion probability for
$j$ independent vectors is
$P_j=\prod_{i=0}^{j-1}(h-2^i)/(h^2/2-2^i)$ by symmetry.
At most $\binom a2/3$ triples are dependent, since each pair
determines the third. Three terms of inclusion--exclusion give,
with $u=2a/h$,
\[
 1-aP_1+\tfrac23\binom a2 P_2-\binom a3 P_3
 =1-u+u^2/3-u^3/6+O(1/h)\ge 1/6-O(1/h)
\]
as a lower bound, since the cubic decreases on $[0,1]$.
Count flats meeting each error alone, including
zero among the forbidden points when required. This gives at least
$W/7$ odd rows per error in ordinary blocks and per non-origin error
in delayed blocks. On a delayed chain with $k$ origin and $s$
other errors, the lifted rows give at least $W(3k-7s)$ more
when positive. Splitting at $k=3s$ yields at least $W(k+s)/28$
odd rows in total. Summing proves the asserted expansion.

Select the root origin. At every child check of a selected column
choose one fresh child column and select its origin, through column
depth $2r$. This uses at most $1+7+\cdots+7^r\le8^r\le t$ sites.
Only checks at tree distance at least $2r+1$ can fire. Project each
lifted check to its row of $A$ and every inner check to its column.
An owner on the first block starts within distance one and a check
hop advances at most two. Through $r-1$ hops the whole first block
therefore answers as on zero, contradicting its odd error parity,
which no stabilizer can change. This also hides the original
constant check on that block, a diameter-one support in $F$
since every other point shares a linear flat with zero and every
two nonzero points share a flat avoiding zero. Thus the inverse
already fails uniformly at radius one. Exchange chains for the
other channel and apply~\eqref{eq:conversion}.
\end{proof}

\paragraph{Two ways to verify the scale.}
If each site $i$ occurs in $d_i>0$ intrinsic rows and any other site
shares at most $c_i>0$ of those rows with it, a silent word through
$i$ occupies at least $1+d_i/c_i$ sites within distance $a_0$.
Every one of the $d_i$ rows needs another site.

Alternatively, suppose that the intrinsic constraints live on two
partitions of the qubits, with opposite parts intersecting in at most
one qubit. Suppose every nonzero restriction of a silent word to
a part has weight at least $d$, and every part has diameter at most
$a_0$. A nonzero site forces $d$ occupied sites in its first part.
They lie in distinct opposite parts, each costing $d$. Hence
$\sigma_{2a_0}\ge d^2$. For the square-qubit family of
Theorem~\ref{thm:families}, the two measured tags give these partitions.
The charts of Lemma~\ref{lem:ffcharts} ensure the intersection bound,
and the local line sum has distance $d$ by Proposition~\ref{prop:bench}.
For the choices of Lemma~\ref{lem:choose} at even $\Delta\ge115000$,
both factor distances
exceed $.106\Delta$ and are at most $.13\Delta$.
Take $G$ to join faces in a common part. One need only recover the
checks on the initial part and all its opposite neighbors for this
count. A Tanner hop to a row in the initial block, two hops inside
it, two across the shared site and two inside the next block suffice
for pairwise-intersecting bases. Thus $D_4\ge d^2$ directly.
Since $2t\le a_0'b_0'+1$ for the two factor distances $a_0',b_0'$
and $\max(a_0',b_0')<\lceil3d/2\rceil$, we have $d^2\ge t$ for
$d\ge4$. The general lemma yields $(14,27)$ here without any
three-fit identity. Theorem~\ref{thm:scalar} gives onset by $(3,5)$
and cubic order as a lower bound by $(4,7)$.
With the all-ones rows of Lemma~\ref{lem:choose},
Theorems~\ref{thm:sharp-scalar} and~\ref{thm:conversion} give
two check hops for $o_*$ and $(3,5)$ for every owner.

\paragraph{Why normalizations matter.}
A substantially stronger assumption gives a constant for a different
reason. Suppose both channels satisfy
$|Hx|\ge\epsilon B\min_{s\in S}|x+s|$ for all $|x|\le\gamma n$,
using their own maximum column weights $B$ and uniform
$\epsilon,\gamma>0$. In one channel $\dim S\le n/2$.
There exists a word at distance at least $\lfloor n/10\rfloor$
from $S$, since $2^{n/2}\sum_{j\le n/10}\binom nj<2^n$ by the
binary entropy bound. Take a minimum representative and restrict
it to $k=\min\{\lfloor n/10\rfloor,\lfloor\gamma n\rfloor\}$
occupied sites. The restriction remains minimum. At least
$\epsilon Bk$ rows are odd, whereas the total number of incidences
is at most $nB$. Some nonzero row has weight at most
$n/(\epsilon k)$ for $k>0$. It is silent in the opposite channel.
Hence the joint $p$ itself is uniformly bounded. This argument
requires both a uniform normalized constant and a uniform linear
cutoff. Equation~\eqref{eq:growth-test} can instead be used when
$p$ is unbounded.

\subsection{An expanding geometry with a delayed first gain}
\label{sec:grid-delay}

Fix an integer $R\ge5$ and a public graph $\Gamma$ on the qubits.
In each type require the measured supports to have $\Gamma$-diameter
at most $R$. Conversely, for every patch of diameter at most $R$,
require every stabilizer of that type supported in the patch to be
generated by measurements in the patch. The next example measures
each such nonzero stabilizer directly. The scale $R$ can be chosen
arbitrarily before constructing the family.

\begin{thm}[Expansion of the site graphs is insufficient]\label{thm:grid-delay}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For every sufficiently large power of two $h$, there is an
indecomposable good CSS LDPC family satisfying both requirements.
In either type the graph $G_H$ joining qubits in a common measured
row satisfies
\[
   \Gamma\subseteq G_H\subseteq\Gamma^R .
\]
The rate and relative distance have positive lower bounds independent
of $h$ and $R$. The three graphs $\Gamma,G_{H_X},G_{H_Z}$ have
vertex expansion and conductance bounded away from zero
independently of $h$ at fixed $R$. The LDPC degree bounds may depend
on $h$ and $R$. For the paired physical ceiling and first strict
logical gain, eventually
\[
   P_\infty=h/2-1,\qquad
   \tau_C(o)\ge \frac{h}{2R}-3-\frac{6}{R},\qquad
   \tau_T\ge 2\tau_C(o)-1
\]
for every incident owner. The check lower bound already holds in
the $X$ error channel.
\end{thm}

\begin{proof}
\emph{Inner blocks.}
Put $h=2^{q+1}$ and $M=2^{2q+1}=h^2/2$. Let $D$ be the binary
Reed--Muller space of order $q$ on $\F^{2q+1}$. By the argument of Theorem~\ref{thm:delay} it is self-dual
of minimum weight $h$.

Write $D_0$ for the subspace vanishing at the origin. A light block
has $M$ sites and stabilizer spaces $(S_X,S_Z)=(D,D_0)$.
Represent the single logical pair by the unit vector at the origin
and the all-ones vector, respectively. The two nontrivial cosets
have minima $1$ and $h$. A heavy block deletes the origin and
uses the shortened $D_0$ in both types. Its dual is the punctured
$D$, by inclusion and dimension. Both logical minima are $h-1$,
attained by puncturing the indicator of a codimension-$q$ linear
subspace. All four inner stabilizer spaces have minimum at least $h$.

Both blocks are indecomposable. A coordinate splitting must preserve
each stabilizer space under projection to either part. Any pair of
points lies on a $(q+1)$-dimensional affine flat whose indicator
is a weight-$h$ word of $D$. In the heavy block the flat can avoid
zero, since a linear functional taking value one on both distinct
nonzero points exists. Projecting the indicator across a split
separating the pair would give a nonzero inner $X$ stabilizer of
weight below $h$.

For the core we also need an indecomposable CSS inner code of
length $l\in[M/32,M]$ and dimension $k_0\ge l/2$, with both
nonzero silent minima at least $M/32$. Choose a uniform binary
subspace of dimension $M/4$ and then a uniform subspace of the
same dimension in its orthogonal complement. Each marginal is
uniform by counting the orthogonal partners of any fixed subspace.
The chance that a fixed nonzero word is orthogonal to one given
type is at most $2^{-M/4}$. A union bound works since the binary
entropy satisfies $H_2(1/32)<1/4$. Split the resulting code into
indecomposable factors and take one of rate at least $1/2$. Silent
words extend by zero, so the minima persist. Positive dimension
then gives $l\ge M/32$.

\emph{The two pieces.}
Start with an indecomposable good CSS LDPC family on $N$ sites,
of rate at least $r$ and relative distance at least $\delta$.
One can take a factor of at least the original rate in any good
family. Its distance is at least the original distance, so its
length tends to infinity. Restricting the rows preserves the
degree bounds. Encode $k_0$ parallel copies of this family at
each site in the length-$l$ block, using dual logical bases of
the inner CSS code. Retain inner checks and lift each outer row
in each copy by the corresponding logical representatives.
The core has dimension at least $rNk_0$ and distance at least
$\delta NM/32$. Indeed a silent word gives logical labels in
each block. A word nontrivial modulo stabilizers projects to
an outer logical in some copy, and each occupied block costs at
least $M/32$. Every nonzero silent word costs at least $M/32$
even without a logical label.

Set $m=h$. On the edges of the ordinary square grid with vertices
$\{0,\ldots,m\}^2$ use $Z$ stars and $X$ unit-square boundaries.
This is a state. The stars span the cuts, of rank $(m+1)^2-1$.
The squares span the cycles, since the $m^2$ square boundaries
are independent by peeling the top row repeatedly, and the two
ranks add to the number of edges. It is indecomposable because a
square is a minimal cycle and adjacent squares share edges.
Encode the $m$ bottom edges by light blocks and all other edges
by heavy blocks. Every nonzero cycle uses a heavy edge and at
least one further edge. Every nonzero cut uses at least two edges
since each edge lies on a square. Thus both nonzero silent
minima of the encoded state are at least $h$. Let $e$ be the
$X$ error at the light origins along the bottom side. Its weight
is $m$, and its star syndrome consists of the two bottom corners.

Both encoded pieces are indecomposable. Neither unencoded piece
has a one-site stabilizer. For the core this holds separately in
each copy by indecomposability, and for the grid it follows from
the stars and squares. Hence a stabilizer supported in one block
is inner, by projection to the outer labels. A splitting must
therefore preserve all inner spaces, keeping every block whole.
Projecting the two types to outer labels would split the grid or
each copy of the outer family, respectively.

\emph{Geometry and coupling.}
Use one coarse vertex per block. In the core join sites in a common
outer row of either type and add the edges of a bounded-degree
expander. For completeness, the undirected edges of 32 independent
uniform permutations suffice for existence. For $u\le N/2$ the
probability that some set of size $u$ together with its images
fits in $\lfloor3u/2\rfloor$ vertices is bounded by
\[
 \left[(\exp(1) N/u)^{5/2}(3u/(2N))^{32}\right]^u .
\]
This counts the set and its containing set and bounds the chance
that every image lies there. The bracket is largest at $u=N/2$,
where it is below $1/2$, so the sum is less than one.

Join grid edges whose midpoints have maximum coordinate difference
at most one. This includes every pair in a common star or square.
Match every grid edge
block to a different core vertex by a single new edge. Choose
the matched core vertices pairwise farther than $4m+10$ in the
core graph, with minimum separation tending to infinity with $N$.
This is possible by greedy packing for all sufficiently
large $N$ at each fixed $h$. A shortest path between grid blocks
of this coarse graph never leaves the grid, since a route inside
has length at most $2m+2$. Call the combined coarse graph $G$.
It has bounded degree $\Delta$ independent of $h$ and uniform edge
expansion. In fact take $N$ at least twice the number of grid
blocks. In any set of at most half the vertices, if at least a
quarter are core vertices, their number is at most $3N/4$ and
the core edges suffice by expansion on the smaller side there.
Otherwise more than half the set has matching edges leaving it.

Apply one controlled-NOT from a core qubit $a$ to a grid qubit
$b$ in a matched pair. In the $X$ space it sends
$(x,y)$ to $(x,y+x_a{\bf e}_b)$, and in the $Z$ space it sends
$(z,w)$ to $(z+w_b{\bf e}_a,w)$. A coordinate projection
preserving the two new spaces must restrict to projections
preserving both old spaces in each piece. For $X$ take the core
projection of the image of $(x,0)$ and use the unchanged vectors
$(0,y)$ for the grid. For $Z$ reverse the roles. Thus a split
would have to separate the two pieces. An $X$ stabilizer with
$x_a=1$ exists since the core has no silent $Z$ singleton.
Projecting its image onto the grid would give a grid $X$ singleton
stabilizer, impossible.

The gate changes any weight by at most one and leaves $e$ fixed.
For $M/32\ge h$ both nonzero silent minima are at least $h$.
Indeed a word on a single piece cannot shrink and one meeting
both pieces starts at weight at least $2h$. A weight-$h$ light
$X$ stabilizer remains. This gives the
claimed bounds on $P_\infty$. Eventually $n\le2Nl$, so the rate
is at least $r/4$ and the distance is at least $\delta NM/32-1$.
The grid contributes only a fixed number of qubits at each $h$.

\emph{Measurements and expansion.}
Blow up $G$ to $\Gamma$ by turning each block into a clique and
each coarse edge into a complete bipartite graph. In each type
measure once every nonzero stabilizer of $\Gamma$-diameter at
most $R$. All original generators after the gate occur, since
their coarse diameter is at most two. Every vertex is in a row
of each original transformed list by the silent minima.
For adjacent sites of $\Gamma$ take such a row through each in
one fixed type. If neither contains both sites, their sum contains
both and has diameter at most five. This proves
$\Gamma\subseteq G_H\subseteq\Gamma^R$ in either type. In
particular any nonzero stabilizer of the specified patch size
can be read in one Tanner hop at any site of its support and
within $2R+1$ hops at any site of the patch. The number of
possible rows through a site is at most $2^{M(\Delta+1)^R}$,
and each row uses at most $M(\Delta+1)^R$ sites.

To verify expansion, let $U$ have size at most $n/2$ and let
$u_i$ of the $n_i$ qubits of block $i$ belong to $U$. Put
$A=\{i:u_i\ge n_i/2\}$ and $E=\sum_i\min(u_i,n_i-u_i)$.
Edges of the block cliques contribute at least $ME/64$ crossing
edges. If $E<|U|/2$, then
$M\min(|A|,|A^c|)\ge |U|/2$. Each coarse edge across this
partition contributes at least $(M/64)^2$ crossing edges.
Thus in all cases at least $cM|U|$ edges leave $U$, for a
constant $c>0$ depending only on the coarse expansion.
All three graphs have maximum degree at most $M(\Delta+1)^R$,
giving both vertex expansion and conductance by dividing the
edge bound by this degree bound.

\emph{A pair of separated defects.}
Let $p_0,p_m$ be the two bottom corners and $d_0,d_m$ their
respective bottom edge blocks. Their distance in $G$ is $m-1$,
since grid edge midpoint abscissas change by at most one per
step. Suppose a measured $Z$ row changes value on $e$. Undo the
gate, which leaves its grid restriction unchanged. Its grid
logical labels form a cut, say the coboundary of a function
$f$ on the grid vertices. Its pairing with $e$ is
$f(p_0)+f(p_m)=1$. All edges of this cut occur among the grid
blocks in the measured support.

Take the smallest axis-parallel rectangle containing their
endpoints. Each side has length at most $R+1$, by the analogous
midpoint bound in the two coordinates and the absence of coarse
shortcuts. If $R+1<m$, the grid vertices outside this rectangle
are connected. Indeed one whole row and one whole column miss
the rectangle, and every exterior vertex can reach their union
along an exterior row or column. The function $f$ is constant
there. Thus the rectangle contains one of $p_0,p_m$. From a cut
edge one reaches the corresponding bottom edge in at most
$2R+4$ coarse steps, using the grid path through an endpoint.
Every block of this measured row therefore lies within $3R+4$
of $d_0$ or $d_m$.

Split $e$ into two disjoint errors of weight $h/2$ each.
Compare their outputs at check time $j$. The changed input rows
are exactly those odd on $e$. A chain of
$j$ intersecting-row transitions extends this bound by at most
$jR$. Undoing the gate on the correction difference adds at most
one coarse step. Consequently its grid restriction occupies only
the two balls of radius $s=(j+3)R+5$ about $d_0,d_m$. If both
answers succeed, the difference after undoing the gate equals
$e$ modulo the original stabilizers. Pair its restriction on
each grid block with the fixed inner logical $Z$ representative.
The resulting edge set differs from the bottom path by a cycle,
so its odd vertices are exactly $p_0,p_m$.

When $m>2s+2$ the two balls have no common or adjacent grid
edges across them. No grid vertex is incident to edges from both,
and each corner is incident only to edges of its own ball among
the two. This would give exactly one odd vertex in each part,
contrary to evenness of the total boundary of any edge set.
Thus success through weight $m/2$ requires $m\le2(j+3)R+12$.
For $m\le R+1$ this last inequality is automatic. Since
$m/2=P_\infty+1$, the first check time satisfies the stated
bound. Tanner conversion gives the remaining assertion.
\end{proof}

\paragraph{Which expansion fails?}
Lift the perimeter cycle to an $X$ stabilizer, using just the origin
on each bottom block. The gate leaves this word unchanged. In a
fixed radius-$s$ ball about a middle bottom origin it has at most
$2s+1$ occupied sites for $h>2s+4$, since the other three sides
are farther away. Thus $\sigma_s/(p+1)$ tends to zero despite
the uniform expansion of all three graphs.

\begin{prop}[One hop on the same code]\label{prop:one-hop}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
The indecomposable codes of Theorem~\ref{thm:grid-delay} also admit
scalar LDPC presentations with $\tau_C(o)=\tau_T=1$ for every owner.
The two lists in each type can have equal lengths and distinct nonzero
entries within each list. Thus an invertible change of measured rows
can change first gain from one to $\Theta(p)$ hops with qubits,
stabilizer spaces and code parameters fixed.
\end{prop}
\begin{proof}
Combine the encoded grid and the core block meeting the CNOT into
one region. Each other core block forms its own region. Take the
inner checks of each core block and, in the special region, all
checks of the encoded grid state. Transform both sets by the CNOT
before taking their spans. Call these spans the
regional spaces. In each type every coordinate occurs in its regional
space by the pre-gate silent minima. At the coupled sites the images
of rows from their own pieces still contain them.

For each site $i$ choose a regional row $a$ through $i$. For each
regional basis vector $v$ include $v$ if it hits $i$, and $v+a$
otherwise. Also include $a$. Do this for both types, dropping
duplicates. The rows through $i$ span its regional space.
At Tanner time one each site now knows the entire regional syndrome
of its channel. Choose a common fit of weight at most $t=p+1=h/2$
in each region. The true regional error plus the fit has weight at
most $h$. Undoing the CNOT increases weight by at most one. On the
core block this silent difference vanishes since $M/32>h+1$ for
large $h$. On the grid it belongs to the state stabilizers.
Restoring the CNOT proves success. Theorem~\ref{thm:conversion}
gives check time one for all owners. Its subsequent affine argument
excludes time zero.

Retain also the lifted outer generating lists after the CNOT.
Together these rows span the full spaces and use at most
$N\,\mathrm{poly}(h)$ distinct rows with polynomial independent of
$N,h$. The slow list contains all nonzero inner rows on the $N-1$
untouched core blocks. Each inner stabilizer space has dimension at
least $M/32-1$, by column dependence and the inner silent minima.
Thus for large $h$ we can fill any deficit with distinct rows from
the slow list. LDPC holds at fixed $h,R$. Equal-length lists spanning
the same space reduce to the same reduced echelon form including zero
rows, hence differ by invertible row operations.
\end{proof}

The fast list uses checks across the grid and need not obey the old
diameter bound. The CNOT prevents a coordinate split. It does not
remove the state sector under general Clifford changes of variables.
The example establishes indecomposability in the coordinate sense of
Section~\ref{sec:bare}.

\subsection{One inverse for every fixed radius}\label{sec:all-radii}

There is a quantifier issue in using a single patch size. The preceding
example measures all stabilizers up to a diameter chosen in advance.
Could a requirement at \emph{every} fixed radius rule out the delay?
The following strengthening keeps a single measured list and uses
a property of the square complexes established in Section~\ref{sec:edge}.

\begin{lem}[Square core]\label{lem:square-core}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For any fixed odd prime power $q$ with $\Delta=q+1\ge117962$,
the square lifts of Theorem~\ref{thm:families} at even $m\ge16$
can be chosen coordinate-indecomposable, with the same factors
at all levels. They are good CSS LDPC codes with silent minima
at least $.106\Delta$ in both channels. The selected scalar bases
give the two-hop bound of Theorem~\ref{thm:sharp-scalar} at $o_*$
and $O(\log(t+1))$ hops through a positive linear cutoff for every
incident owner.

The graph joining faces sharing a corner has bounded degree and
uniform edge expansion at fixed $\Delta$. At every fixed radius,
eventually any silent word in a ball is generated by stabilizers
supported inside that ball, uniformly over the center.
\end{lem}
We prove the lemma in Section~\ref{sec:edge}, immediately after
Theorem~\ref{thm:families}. Here we apply it at $q=117973$ on the
tower of Section~\ref{sec:arithmetic}.

\begin{prop}[A fixed enlargement of every ball]\label{prop:all-radii}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
In Theorem~\ref{thm:grid-delay} and Proposition~\ref{prop:one-hop} the
slow presentation may be chosen so that for every fixed integer
$s\ge0$, eventually every stabilizer of either type supported in
$B^\Gamma_s(i)$ is a sum of measured rows of that type supported in
$B^\Gamma_{s+4}(i)$, simultaneously for all $i$. The enlargement is
independent of $h,s,N$. In particular $b=s+5$ suffices for the
inverse in Theorem~\ref{thm:patch}. Here $s$ is fixed before taking
the length limit. No extra rows are added as $s$ increases.
\end{prop}

\begin{proof}
Use the core of Lemma~\ref{lem:square-core} with the grid size
and $R$ of Theorem~\ref{thm:grid-delay} fixed. For the core
expander use exactly the graph of faces sharing a corner, with
no additional links.

\emph{The grid.}
In the coarse grid graph the distance between edge midpoints is
the ceiling of the maximum coordinate difference. Parallel edges
allow simultaneous integral steps in the two coordinates.
For perpendicular edges reserve a last half-step on both axes
towards the destination. All intermediate midpoints stay in the
grid. A cycle in a radius-$u$ ball is a sum of square boundaries
inside the bounding rectangle of its vertices, by the cycle-space
calculation on that rectangle. These boundaries stay in the
radius-$(u+1)$ ball. For a cut, both endpoints of each cut edge
are within maximum coordinate distance $u+1/2$ of the center.
The grid vertices outside this axis-parallel square form a connected
set if nonempty. Indeed they lie in exterior strips. Perpendicular
strips meet, and two opposite strips with no transverse strip
would require the same side length to be both less than and at
least the grid width. Choose the defining binary vertex function
to vanish outside the square, complementing it if needed. Its
stars are supported within radius $u+1$.

\emph{Combining the pieces.}
Use the matching of
Theorem~\ref{thm:grid-delay}. A radius-$s$ ball projects inside
the corresponding radius-$s$ coarse ball. Undo the CNOT, enlarging
this bound to $s+1$. Eventually the matched core vertices are
pairwise farther than $4(s+2)$ in the core alone. Thus the
radius-$(s+1)$ coarse ball meets the grid in at most one grid
ball and meets the core in separated core balls. Indeed from a
core center at most one matching edge can be reached first.
After entering the grid any excursions into the core cannot
shorten a grid path. A return via that same first edge adds
nothing to the original core ball. Each other exit contributes
a ball about its own matched vertex with the remaining budget.
Their mutual distances and their distances from the initial
core ball exceed one. Starting in the grid simply omits the
initial core ball.

Project the pre-gate stabilizer to the outer labels. In each core
copy the restrictions to these separate balls are individually
silent since every opposite check has diameter one. Apply Lemma~\ref{lem:square-core}
on each ball and the grid calculation on the
other piece. Lift the resulting corner tensors, stars and squares
to their respective blocks. Each individual lifted tensor is
itself allowed since all its nonzero blocks meet one corner.
The remaining differences are inner stabilizers. Before the
gate all these rows lie within coarse radius $s+2$. Transform
them back, reaching at most $s+3$. Their diameters are at most
two, so they are measured. Passing to full cliques costs at most
one further step. This proves the asserted fixed enlargement.
\end{proof}

\subsection{Two recovery times on the same code}\label{sec:two-rates}
Use $\tau_C(t,o)$ and $\tau_T(t)$ for the first times at target
$t$ as in Theorem~\ref{thm:conversion}. Without the weight argument
we continue to mean first strict gain.

\begin{thm}[Growing targets without added qubits]\label{thm:bare-gap}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Take the indecomposable square core of Lemma~\ref{lem:square-core}
at $\Delta=117974$, $q=117973$, $m=m_h=16\cdot5^h$.
On the same qubits and stabilizer spaces there are two scalar
lists with the following bounds in both channels, for every
incident owner, starting at $h=0$.

The native list has $L_3^C(o),L_5^T\ge328\,389\,233$ and takes
$\Theta(\log(t+1))$ hops in either model for $1\le t\le cn$
with some $c>0$. The changed list at most doubles row and column
bounds and has forward support diameter at most five in the old
joint site graph $G$. With $R=\lfloor\operatorname{diam}(G)/3\rfloor-1
=\Theta(\log n)$ it has
\[
 L_r^C(o)=\lfloor(r+1)/2\rfloor\quad(0\le r\le R),\qquad
 L_r^T=\lfloor(r+1)/4\rfloor\quad(0\le r\le2R+2).
\]
Thus at round three the check radii differ by a factor exceeding
$10^8$. For $3\le t\le\min\{\lfloor(R+1)/2\rfloor,328\,389\,233\}$
the check budgets are at most three versus exactly $2t-1$.
\end{thm}
\begin{proof}
Theorem~\ref{thm:sharp-scalar} gives
$\lfloor\Delta^3/5\,000\,000\rfloor=328\,389\,233$ at two check
hops for $o_*$. Theorem~\ref{thm:conversion} gives the stated
arbitrary-owner bounds. Equation~\eqref{eq:cone-count} supplies
the logarithmic lower bound. Apply Theorem~\ref{thm:bare} in the
geodesic form of Proposition~\ref{prop:bare-near}. The all-ones
tensor at every corner makes $G$ exactly the face graph.
Writing $N_0=q^m(q^{2m}-1)/2$, $n=\Delta^2N_0$, we have
\[
 \lceil\log_{4\Delta^2-3} n\rceil
 \le\operatorname{diam}(G)\le4m+1 .
\]
The degree bound and counting walks with pauses give the left
inequality. For the right, choose the same diagonal tag on any
two faces. The normalized walk on this diagonal has mean-zero
norm between tags at most $4q/\Delta^2$. After $4m$ steps each
entry on the starting tag differs from $1/N_0$ by at most
$(4q/\Delta^2)^{4m}<1/N_0$, since $4^4<q$. Consecutive faces on
such a walk meet, giving the upper bound. In particular $R\ge7$
already at $m=16$, and the square cap
$\lfloor\Delta N_0/(7200\cdot10^9)\rfloor$ of
Section~\ref{sec:ram-growth} exceeds $R$ throughout.

\emph{The asymptotic crossover.}
At fixed degree and $t\asymp\log n$ within this horizon the
times are $\Theta(\log\log n)$ versus $\Theta(\log n)$.
For an explicit comparison use only the padded scalar schedule
of Section~\ref{sec:lz-audit} with the direct sweep of
Section~\ref{sec:ram-growth}. With $I+J=5$, $H_{\rm sw}=12$,
$M=2$ and $\rho=63/64$, Theorem~\ref{thm:integer-sweep} gives
\[
 a_0=0,\quad a_{j+1}=\left\lfloor\frac{64(a_j+1)-1}{63}\right\rfloor,
 \qquad r_{\rm sw}(t)=5+12\min\{j:a_j\ge2t\}.
\]
Iteration gives $a_{291}=3477$, $a_{292}=3533$. The increments
$a_{j+1}-a_j=1+\lfloor a_j/63\rfloor$ are nondecreasing, so
$a_j-12j-5$ is bounded above on $0\le j\le291$ by its endpoint
maximum, which is negative. Thus the first $t$ with
$2t-1>r_{\rm sw}(t)$ is $1756$, with $3509<3511$ at $k=292$.
The diameter bounds give respective
lower bounds $7,37,188,943,4719$ on $R$ at levels $0$ through $4$,
and $R\le2666$ through level $3$. Hence this geodesic horizon
first reaches $3511$ at $h=4$, $m_4=10\,000$,
$n\approx2.0953\cdot10^{152163}$.
This crossing concerns only the iterated guarantee at asymptotic
lengths. The much shorter native schedule already covers this
target at level zero.
\end{proof}

\begin{thm}[Full-range saturation for every physical radius]\label{thm:every-p}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For every fixed integer $p\ge1$ there is a coordinate-indecomposable
good CSS LDPC family with $P_\infty=p$ in each channel. It admits
two scalar lists related by invertible row operations. Going from
fast to slow at most doubles row and column bounds, with changed
supports of diameter at most three in the corresponding fast site
graph. For every owner, in either channel, the slow list takes
\[
 \tau_C(t,o)=2t-1,\qquad \tau_T(t)=4t-1\qquad(1\le t\le L_\infty)
\]
even with opposite-type relays. The fast list takes
$\Theta_p(\log(t+1))$ hops in either model for $1\le t\le c_p n$
with $c_p>0$.
\end{thm}
\begin{proof}
\emph{Nodes.} Set $h=2p+2$ and let $d=2^{q+1}$ be the least
power of two at least $h$. As in Theorem~\ref{thm:delay},
$D=\mathrm{RM}(q,2q+1)$ is self-dual of length $M=d^2/2$ and
distance $d$. Delete $d-h$ nonzero points of a linear
$(q+1)$-flat $C$ through zero. Write $P,Q$ for puncture and
shortening, respectively, of length $n_0=M-d+h$. Then
$P^\perp=Q$, $d(Q)\ge d$ and $d(P)=h$ by the indicator of $C$.
Fewer than $d$ deletions preserve the monomial basis of $P$,
in which only the constant $w$ hits zero.

Every retained $x\ne0$ lies with zero on a $(q+1)$-flat avoiding
the deletions. For $x\in C$ add a complement of $C$ to its line.
Otherwise choose a complement containing $x$ and add the line
of a retained nonzero point of $C$. These indicators are products
of $q$ affine linear forms, giving weight-$d$ words of $Q$.
A projection separating $x$ from zero cannot preserve $Q$.
Thus both $(S_X,S_Z)=(Q,P)$ and $(P,Q)$ are indecomposable
states.

Take a square core on $N$ sites from Lemma~\ref{lem:square-core}
at fixed admissible degree with $.106\Delta\ge h$, possible by
taking a sufficiently large odd prime power for $\Delta-1$.
Place $B=N+2$ nodes of the first state to its left and $B$ of the
second to its right. Treat the core as one node. On each link
from left to right choose a pair $a$ in the source and $b$ in
the target, avoiding state origins, with all pairs disjoint.
Use their indicator columns. The four CNOTs from $a$ to $b$
on every link induce on $X$ and $Z$, respectively,
\[
 T=I+\sum_{\rm links}ba^\top,\qquad T^{-\top}=T^\top .
\]
Disjointness gives $T^2=I$. Both maps fix every $w_j$.
For the fast list transport the core rows, the monomial bases
and arbitrary bases of $Q$. Each old row survives on its own
node and can extend only to one neighbor. LDPC bounds persist
at fixed $p$.

\emph{Parameters and indecomposability.}
The first occupied node of an old $X$-silent word is unchanged
under $T$, as is the last for $Z$ under $T^\top$. At the far
right for $X$ and far left for $Z$ a punctured minimum word
survives unchanged. Hence $\mu_X=\mu_Z=h$. The inverse image
of a nontrivial logical restricts to a nontrivial core logical
since every other node is a state. Its core weight changes by
at most two. Conversely a lifted core logical gains at most two
sites. Each logical distance is therefore within two of its
core value and at most $B$. The dimension is unchanged from
the core and $n=N+2Bn_0$, proving goodness.

If a coordinate projection $\Pi$ preserves the new spaces,
$T\Pi T$ and $T^\top\Pi T^\top$ preserve the old $X$ and $Z$
spaces. Their diagonal node blocks equal $\Pi_i$ by triangularity.
Testing words supported on node $i$ shows that $\Pi_i$ preserves
both local spaces, hence is zero or identity. Unequal adjacent
choices would send some source $X$ stabilizer to a word with
target restriction $b$ under $T\Pi T$. Indeed some source row hits
$a$ oddly, as the pair is too light to be $Z$-silent. But $b$
is too light to be an $X$ stabilizer. Thus every node agrees.

\emph{Slow list.}
Number each chain from its outer end. In its $P$ type replace
$w_j$ by $w_j+w_{j+1}$ for $j<B$, retaining $w_B$. This is
triangular and at most doubles both bounds. In the measured
type of this chain only these rows hit its origins. A pure
prefix of $s=2t\le B$ origin errors flips just row $s$.
Give block $j$ height $j$, the core and opposite chain height
$B$. Every row of either type spans at most one height step.
The changed bit has minimum height $s$, so all first-block owners
are at least $s-1$ check hops away and all first-block sites at
least $2s-1$ Tanner hops away. Splitting the prefix in half gives
two errors requiring different first-block parities, since $w_1$
is still in the measured span. This proves the lower times even
with both relays. Proposition~\ref{prop:component-gluing} matches
them through each central radius.

\emph{Fast list and routing.}
For $X$ errors the new syndrome is the old one on
$\widetilde e=Te$, $|\widetilde e|\le3t$. Decode a state by
gathering its syndrome and taking any common fit. Its old site
graph is connected in each measured type since disconnection
would split the space and its dual. Use the square schedule
on the core, choosing $c_p$ so $3c_p n$ fits its cutoff.
Old incidences survive, so the old computation runs on the
transported rows. If it returns $f$, output $Tf$, since
$T(S_X^{\rm old})=S_X^{\rm new}$.

Each target now needs the two control bits in the fast $Z$ site
graph. The old target columns are nonzero and distinct by the
silent minimum. A row separating them acquires both controls.
The other target either has such a row too or shares a row with
the first. Thus each transfer costs at most two site hops.
For $Z$ interchange types and directions and use $T^\top$.
This proves also that every link is crossed in each fast type.
The two $w$ supports of any changed row are cliques joined by
such a crossing, giving diameter at most three.

For check outputs compute each old bit at a transported old
owner. A site step uses a row through both sites, costing at
most two check hops between their owners. Even if a link site
is assigned to a transported check of a neighboring node, its
assigned owner and its old processor share the site, at check
distance at most one. Theorem~\ref{thm:conversion} gives the
same order in Tanner hops. Equation~\eqref{eq:cone-count}
gives the matching lower order.
\end{proof}

The two lists in Theorem~\ref{thm:every-p} use identical qubits.
Here a bounded-depth inverse Clifford separates an extensive
state sector from the core. Theorem~\ref{thm:bare-gap} acts
directly on the original square family.

\subsection{Constant logical onset with thin silent patches}
\label{sec:heavycap}

\begin{thm}[A cycle with heavy caps]\label{thm:heavycap}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For every sufficiently large power of two $h$ there is an
indecomposable good CSS LDPC family with
$\mu_X=\mu_Z=h$, $p=h/2-1$ and first gain by three check or
five Tanner hops for all owners in both channels. In one common
geometry the two lists have bounded diameter and an inverse with
fixed additive enlargement at every fixed radius. Yet in the $X$
channel, for $0\le R<4h$,
\[
 \widetilde\sigma_R\le2R+1,\qquad
 \widetilde D_R\le2R+1\quad(R\ge1).
\]
Thus the refined patch ratio tends to zero at any fixed radius,
and even physical recovery through $p$ takes unbounded time.
\end{thm}
\begin{proof}
Use the inner-encoded core of Theorem~\ref{thm:grid-delay} with
$M=h^2/2$, $M/32>h+2$, and outer square family from
Proposition~\ref{prop:all-radii}. On a cycle of length $10h$
place a light block $L_e=(D,D_0)$ on each edge and a heavy block
$H_v=(D_0,D_0)$ shortened at zero at each vertex. Use logical
representatives $(o_e,w_e)$ on $L_e$, with $o_e$ the origin unit
and $w_e$ a linear flat indicator of weight $h$ (the all-ones
representative has weight $M$). On $H_v$ use the punctured flat
$p_v$ of weight $h-1$ for both. Measure the inner bases, outer
core lifts and
\[
 g_v^Z=w_{e_-(v)}+w_{e_+(v)}+p_v,\qquad
 g_e^X=o_e+p_u+p_v\quad(e=uv).
\]
The two incidence contributions cancel at each flag. The edge
labels in $X$ and cap labels in $Z$ are identity matrices, so
these checks fix a state. The outer state is indecomposable:
each displayed outer row is support-minimal in its type by its
private label, and their overlapping supports connect all blocks.
There are no singleton outer stabilizers. As in
Theorem~\ref{thm:grid-delay}, this keeps each inner block whole
under a splitting and proves indecomposability after encoding.

A nonempty selection of $X$ edges either has a boundary cap or
is the full cycle, costing at least $1+(h-1)$ or $10h$.
A nonempty $Z$ cap selection costs at least $h$ from a boundary
edge, or uses all caps. Nonzero inner stabilizers cost at least
$h$, attained in both types on light blocks. Apply a single CNOT
from a core qubit to a non-origin site of $H_0$, transporting all
rows. As in Theorem~\ref{thm:grid-delay}, this joins the pieces
indecomposably, leaves single-piece weights undiminished and can
save only one on mixed words. Thus both silent minima are $h$.
Rate and relative distance stay uniformly positive eventually,
since the state has fixed size at each $h$.

\emph{Local measurements.}
On blocks use the core face graph, cliques on the three blocks
of each cycle check, and the single gate link. Blow up to cliques
with complete links to form $\Gamma$. Give $H_i,L_{(i,i+1)}$
index $i$ modulo $10h$, and the core index zero. Each edge changes
index by at most one. Choose inner bases through one common site
per type and block (add a pivot row to the other rows missing
its pivot site), giving check diameter one there.
In either type supplement the list so $\Gamma\subseteq F$.
For an adjacent pair choose transformed inner rows through its
sites and use one containing both or their sum. The only missing
inner incidence is a light origin in type $Z$. Use a transformed
$g_v^Z$ there whose triple contains the other block, adding
an inner row through the other site if needed. Two adjacent
origins already share such a check. All measured supports have
$\Gamma$-diameter at most three and cycle index diameter at most
one. The lists are LDPC at fixed $h$.

For a stabilizer in a radius-$s$ ball, undoing the gate reaches
coarse radius $s+1$. The intersection with the core, when nonempty,
is a ball because there is one link. At each fixed $s$ the core
calculation of Proposition~\ref{prop:all-radii} eventually generates
the outer labels there by corner tensors. Lifting a tensor may use
the whole corner star, costing at most one extra step. On the
cycle the private labels specify exactly which $g$'s to use, also
within radius $s+2$. The residual is inner. Restoring the gate
and allowing a step for cliques puts all generating measurements
in $B^\Gamma_{s+4}$, giving $b=s+5$ uniformly.

Now $z=\sum_e o_e=\sum_e g_e^X$ is unchanged by the gate.
Any radius-$R$ ball in $\Gamma$ or $F$ meets at most $2R+1$
of its sites. No nonempty proper subset of these cycle origins
is silent, by the two incident-edge parities at each vertex.
Restricting $z$ proves both patch bounds. In particular
$P^T_{2R-1}\le R$ by Proposition~\ref{prop:physical}.

\emph{Decoding.}
The transported syndrome is the old syndrome of the error pulled
back through the gate, of weight at most $h/2+1$. Fit each inner
syndrome separately by a common least fit. On each core block
this is exact since $M/32>h+2$. On the cycle subtract the fits
from the outer syndromes. In $X$, write the residual error labels
as $(\alpha_e,\beta_v)$. The residual bit at $g_v^Z$ is
$\sigma_v=\alpha_{e_-(v)}+\alpha_{e_+(v)}+\beta_v$.
Add $\sigma_v p_v$ on each cap. The remaining error equals
$\sum_e\alpha_e g_e^X$ modulo inner stabilizers. In $Z$ with labels
$(\lambda_e,\delta_v)$ the residual bit at $g_e^X$ is
$\tau_e=\lambda_e+\delta_u+\delta_v$. Adding $\tau_e w_e$
leaves $\sum_v\delta_v g_v^Z$ modulo inner stabilizers.
Transport the answer through the gate. Each output uses the old
answer at its own site and possibly the gate partner, each needing
only its block and one incident triple. The required transported
rows still meet their original blocks, hence meet $B^\Gamma_2$
of the output. Thus $V_3$ suffices, proving the times by
Theorem~\ref{thm:conversion}.
\end{proof}

\subsection{Diameter, cut entropy and full-range saturation}\label{sec:saturation}
For the structural results write $d=d_{\rm log}$ in one channel
and $d_Q=d_{\rm Q}$ across channels. A coordinate factor is exposed
by a partition alone. A detachable region may need gates across its
boundary to expose a fixed pure state.

For a set $U$ let $S_X[U]$ and $S_Z[U]$ be the two stabilizer subspaces supported there. Write
\[
 E(U)=|U|-\dim S_X[U]-\dim S_Z[U].
\]
This is the entropy in bits of the reduction of the normalized code projector, by tracing the stabilizer expansion. For $|U|<d_Q$ the reduction is common to all code states, since each supported Pauli either anticommutes with a check or acts as a scalar. In this range
\begin{equation}\label{cut}
 E(U)=\rank H_U+\rank H_{U^c}-\rank H .
\end{equation}
Indeed the opposite stabilizers supported in $U$ correspond to $\ker H_U$, and the measured ones have dimension $\rank H-\rank H_{U^c}$. In particular the number of crossing rows upper bounds $E(U)$.

\begin{prop}[Diameter and small cuts]\label{pr:diameter}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Let $D_C$ be the largest diameter of a component of the scalar check
graph. For every $1\le t\le L_\infty$,
\[
 \tau_C(t,o)\le D_C,\qquad \tau_T(t)\le2D_C+1 .
\]
If $E(U)\ge\alpha|U|$ whenever $|U|\le\eta n<d_Q$, with
$\alpha,\eta>0$ fixed, then $D_C=O(\log n)$ in every bounded-degree
spanning presentation. Thus on an indecomposable good family with
this entropy bound the logarithmic delay horizon in
Theorem~\ref{thm:bare} is optimal up to constants.
\end{prop}
\begin{proof}
Flood each component and choose its least syndrome fit. The union
is a global minimum since different components use disjoint sites.
Its distance from the error is at most $2t<d$. The last Tanner hop
delivers the output. For the second assertion, a measured site ball
$U$ of size at most $\eta n$ meets at least $\alpha|U|$ crossing
checks by~\eqref{cut}. Each touches the next layer, which therefore
has size at least $\alpha|U|$ divided by the incidence bound. Every
ball reaches $\eta n$ in $O(\log n)$ steps. A geodesic contains only
$O(1/\eta)$ disjoint balls of this radius. This bounds the site
diameter per component, hence the check diameter by adding one hop.
The upper bound applies also to the changed lists. Once they flood,
a linear central radius precludes continuing an unsaturated linear
profile.
\end{proof}

\paragraph{Saturation robust to remeasurement.}
The paired blocks of Theorem~\ref{thm:every-p} permit fast
remeasurement. A tapered strip gives a different answer if every
replacement check must be minimal. In this construction $q$ is the
order of a binary Reed--Muller code, independent of the tower notation.

\begin{thm}[Sharp profile without a coordinate factor]\label{main}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For each fixed integer $q\ge1$ there is a good CSS LDPC family with the following properties for all sufficiently large members.
\begin{enumerate}
\item No nontrivial partition splits the stabilizer space. Each of the two measured lists is a basis consisting of support-minimal words of its span. Every site belongs to an inclusion-minimal logical support of each type.
\item In both channels $P_\infty=2^q-1$. For every round $r\ge0$ and every incident ownership,
\begin{equation}\label{profiles}
 L_r^C(o)=\min\{b(d),\lfloor(r+1)/2\rfloor\},\qquad
 L_r^T=\min\{b(d),\lfloor(r+1)/4\rfloor\}.
\end{equation}
The formulas also hold jointly with $d=d_Q$.
\item Fix any weight bound $K$. Replace either or both lists by any spanning lists of support-minimal stabilizers of the corresponding type of weight at most $K$, allowing redundancy. In either metric $L_r=\Theta_K(\min\{r,n\})$ for $r\ge3$, with the family fixed. The exact equalities in \eqref{profiles} concern the displayed basis.
\end{enumerate}
\end{thm}
Thus the first logical gain over $p=P_\infty$ occurs at $2p+1$ or $4p+3$ hops in the two displayed models. A support-minimal word has no nonzero word of its space on a proper subset. This differs from having the smallest weight in the space. The construction uses this distinction.
\begin{lem}[Every site participates]\label{logical}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Suppose the CSS code is coordinate-indecomposable and $d_Q$ exceeds the maximum generator weight. Each stabilizer space separately is indecomposable. For any $x\in S^\perp\setminus\row H$ and site $i$ there is $z\in\ker H$ through $i$ with $x\cdot z=1$ and no nonempty silent proper subset.
\end{lem}
\begin{proof}
If $\row H$ split, each opposite generator restricted to either side would be silent and shorter than $d_Q$, hence in $S$. This would split the full code.

Adjoin a column $p=(0,1)$ to the columns $(H_j,x_j)$. Choose a column basis containing $p$ and otherwise lifting a basis of $H$. Join each nonbasis column to the basis columns occurring in its expansion. After deleting $p$ this graph is connected, since distinct components would give disjoint row-space factors of $H$ by using basis coordinates as rows. Also $p$ has a neighbor, since otherwise $x$ agrees with a linear combination of rows of $H$.

Take a shortest path from $p$ to $i$. For each nonbasis vertex on the path sum, over $\F$, its dependence on the basis, including that vertex itself. The resulting dependence contains both endpoints. Interior basis vertices cancel, and the path has no chords. Any subdependence has equal coefficients on consecutive nonbasis vertices along the path because the intervening basis vertex is absent. Thus the dependence is minimal. Removing $p$ leaves the desired word. Indeed a proper silent subset would give a smaller dependence, with or without $p$ according to its pairing.
\end{proof}

\paragraph{A seed with no detached coordinates.}
Start from the binary good CSS LDPC existence theorem of Panteleev and Kalachev~\cite[Thm.~2]{pk}. Split each generating row recursively into disjoint support-minimal words of its own space, then keep an independent spanning sublist. Neither weight nor incidence increases. The joint incidence components are code factors. Select one of at least the original rate. Its distance is at least the original distance, so its length $N$ grows. It is indecomposable, because no selected minimal word could cross a splitting. Hence every site meets both types. Otherwise a silent unit must be a stabilizer, and a unit stabilizer splits off a coordinate. Write $d_0$ for this seed's distance. All subsequent operations are deterministic given fixed orders. No expansion theorem about this seed is used.

\subsubsection{Attaching a strip to an encoded coordinate}\label{strip}
Take two different seed sites. Set
\[
 h=2^{q+1},\quad \lambda=h-1,\quad M=2^{2q+1},\quad
 D=\lambda(N+1),\quad B=2D+2,\quad
 w_i=1+\lfloor\sqrt{B/i}\rfloor.
\]
For $1\le i\le B$ use $w_i$ rows of sites at level $i$. The strip is widest at the tip $i=1$. At level $i$ add sites $A_{ij}$ for $1\le j\le w_i$ and $C_{ij}$ for $1\le j<w_i$. Write the same symbols for their unit vectors. Missing sites are zero, including $C_{0j}$. At the first chosen seed coordinate $o$ impose
\begin{align}
 X:\quad R_{ij}&=A_{ij}+A_{i+1,j}+C_{i,j-1}+C_{ij}+[i=B][j\le2]\,e_o,\quad j\le w_i, \label{R}\\
 Z:\quad T_{ij}&=A_{ij}+A_{i,j+1}+C_{ij}+C_{i-1,j},\qquad j<w_i .\label{T}
\end{align}
Keep the seed $X$ rows. Replace every seed $Z$ row $z$ by $z+z_o C_{B,1}$. At the other site attach a second copy interchanging $X$ and $Z$. Each argument below has the exchanged counterpart.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.32cm,y=.78cm,font=\small]
\fill[black!9] (.26,.63) rectangle (.74,4.37);
\foreach \i/\w in {1/4,2/3,3/2,4/2,5/2,6/2,7/2,8/2,9/2}{
  \foreach \j in {1,...,\w}{
    \draw[black!48] (\i-1,\j)--(\i,\j);
    \ifnum\j>1
     \draw[black!48] (\i,\j-1)--(\i,\j);
     \filldraw[fill=white,draw=black] (\i,\j-.5) circle(2pt);
    \fi
    \filldraw[fill=white,draw=black] (\i-.5,\j) circle(2pt);
    \fill[black] (\i-.05,\j-.085) rectangle (\i+.05,\j+.085);
  }
  \node[below] at (\i,.85) {\i};
}
\foreach \i in {1,2,3,4}{
  \draw[black,very thick] (\i-.91,1)--(\i-.09,1);
  \fill[black] (\i-.5,1) circle(3pt);}
\filldraw[fill=white,draw=black,line width=.9pt] (3.89,.82) rectangle (4.11,1.18);
\fill[black] (3.94,.90) rectangle (4.06,1.10);
\draw[black] (9,2)--(9.6,2)--(9.6,1)--(9,1);
\filldraw[fill=white,draw=black] (9.6,1.5) circle(2.3pt);
\node[right] at (9.64,1.5) {$e_o$};
\node[above] at (.5,4.35) {$W_1$};
\node[left] at (.1,.46) {$i$};
\node at (2,-.28) {error $E_4$};
\draw[black] (2.5,-.03)--(2.5,.8);
\draw[black] (4.14,1.18)--(4.52,2.86)--(4.8,2.86);
\node[right] at (4.8,2.86) {only defect $R_{41}$};
\node[anchor=west] at (4.6,4.2) {$\square$ \,check $R_{ij}$};
\node[anchor=west] at (4.6,3.6) {$\circ$ \,site $A_{ij}$ or $C_{ij}$};
\end{tikzpicture}
\caption{Incidence of the $R$ rows before inner encoding, with $B=9$ for illustration. Horizontal sites enter from the left. Vertical sites link adjacent rows of a level. The two terminal rows share one seed site. The shaded parity at the tip tests the prefix even though its only defect is three check hops away.}
\label{fig:strip}
\end{figure}

\paragraph{Commutation and dimension.}
Each $T_{ij}$ meets any $R$ in zero or two sites. Both new $X$ rows meeting $o$ also meet $C_{B,1}$, compensating the extended seed row. For coefficients $g_{ij}$ on $R$ the $A$ and $C$ entries are respectively
\begin{equation}\label{diff}
 g_{ij}+g_{i-1,j},\qquad g_{ij}+g_{i,j+1},
\end{equation}
using $g_{0,j}=0$. Thus the $A$ entries determine these coefficients. For $T$ the $A$ entries at each level are the boundary of a path on $w_i$ vertices, also injective on coefficients. Thus independence holds even with the lifted seed basis. The number of added rows equals the number of added sites, preserving $k$. By $\sum_i\sqrt{B/i}\le2B$ the length is at most $N+10B$.

\paragraph{Projection to the seed.}
For a silent $Z$ word, add $T$ rows starting at level $B$ and moving down to clear all $C$ sites. Equations~\eqref{R} then give $A_{ij}=z_o$ along the first two columns and zero elsewhere, with $z$ the seed restriction. Equivalently, before clearing, the word differs from $z+z_o C_{B,1}$ by $T$ rows. Thus projection to $z$ induces an isomorphism on logical classes and never increases weight. For a silent $X$ word clear the $A$ sites successively from level one using $R$. The $T$ equations then force all $C$ sites to vanish. The seed output is
\[
 x_{\rm seed}+x_{C_{B,1}} e_o
\]
by the extended seed checks' form, or directly because both $R$ rows touching $o$ toggle $C_{B,1}$ as well. Again projection preserves the quotient and cannot increase weight. Apply these arguments successively to the two strips. Thus each channel distance is at least $d_0$ and at most $N+1$ by lifting a seed logical.

\paragraph{Minimality and connectedness.}
A stabilizer supported on a lifted seed row has no $A$ entries, hence no strip coefficients. It is zero or the whole row by seed minimality. For support inside $T_{ij}$, even $A$ parity at every level forces both displayed $A$ sites or neither. This determines the $T$ coefficients and there is no seed part. For support inside $R_{ij}$, the possible $A$ sites are just $A_{ij}$ and its successor if present. When both exist, choosing exactly one forces a single nonzero coefficient at level $i+1$, by~\eqref{diff}. Its path difference there gives an unwanted $C$ site since $w_{i+1}\ge2$. There is no seed $X$ contribution to that strip's $C$ entries. The remaining choices of $A$ sites force the full row coefficients or none. A seed word supported on at most $\{o\}$ cannot change this conclusion. The other strip has zero $A$ projection throughout this test.

Any splitting must keep each of these minimal supports intact. The $T$ rows connect every level horizontally and through the shared $C$ sites to the previous level. The terminal $R$ rows touch the seed. Its lifted rows retain all their original incidences. Consequently there is no splitting. Every site meets both types, so any silent unit would be impossible. All weights and incidences remain bounded, as every strip row has weight at most four and every added site meets at most four strip rows plus a bounded number of seed rows.

\subsubsection{Protecting the physical threshold}\label{sec:protect}
In both strips leave the first rail $A_{i1}$ bare. Replace every other site, including the seed, by the same CSS block. The following details ensure that the replacement does not hide a factor.

Use the self-dual $D_*=\mathrm{RM}(q,2q+1)$ of
Theorem~\ref{thm:delay}, of length $M$, dimension $M/2$ and
distance $h$. Here the choice of a minimum-word basis matters.

Use the shortening $D_0$ at zero for both types of stabilizers on $M-1$ sites. It has dimension $M/2-1$ and distance $h$. It is generated by the indicators of affine flats of codimension $q$ avoiding zero. Indeed each nonconstant monomial of degree at most $q$ is the sum of indicators obtained by prescribing additional coordinates. Choose a basis from these minimum words. The dual space $D_0^\perp$ is the puncturing of $D_*$ by dimension. The nontrivial coset has minimum weight $\lambda$ attained by the punctured indicator $p$ of a linear flat of codimension $q$. The same $p$ represents both logical types since its weight is odd. Lift each old row by putting $p$ in place of every selected encoded site.

A silent word restricts to $s+cp$ on each block, $s\in D_0$. Keeping $c$ and all bare coordinates gives a silent old word. It is an old stabilizer precisely when the original is a stabilizer, by subtracting the block terms. Since $p$ is orthogonal to $D_0$ and $p\cdot p=1$, lifted commutators are unchanged. Projecting any row dependence kills all outer coefficients, then inner independence applies. Each replaced site gains $M-2$ sites and equally many independent rows. Each old logical lifts at cost at most $\lambda$ times its weight.

The block stays together under any splitting. Any two distinct nonzero points $u,v$ lie on a minimum flat avoiding zero. Choose $q$ independent forms annihilating $u+v$, one taking value one on $u$, and prescribe their values at $u$. No extra stabilizer can live on a single block since its projection would be supported on a single old site. Thus the minimum inner words are support-minimal in the whole code. A stabilizer contained in any lifted row projects to zero or to that entire old row. Since $|p|<h$, the only inner word supported inside $p$ is zero. Both cases therefore lift uniquely. Hence every displayed row is minimal, and the connectedness argument survives block replacement.

The only silent word supported entirely on bare rails is zero. In one strip the equations from $R_{i1}$ give successive differences and the terminal value, and in the other $T_{i1}$ reads each bare bit separately. This holds in both channels. A nonzero silent word projecting nontrivially must then have a nonzero encoded coordinate and one further old coordinate. Its weight is at least $\lambda+1=h$. A nonzero word projecting to zero costs at least $h$ as well. An inner word attains $h$, so $\mu=h$ exactly.

We now have
\[
 n\le(M-1)(N+10B),\qquad k=k_{\rm seed},\qquad d_0\le d\le D .
\]
If the maximum seed row weight and per-type incidence are $a,b$, final row weight is at most $\max(h,\lambda\max(4,2a))$ and per-type incidence at most $M/2-1+b+4$. The constants depend on $q$ and the seed family. In particular the family is good and Lemma~\ref{logical} applies.

\subsubsection{Why one bit of syndrome takes linearly many hops}
Work on $Z$ errors in the first strip. Until stated otherwise rows and words are understood to be lifted through the inner blocks.
Let $W_i=\sum_{j\le w_i} A_{ij}$. By summing \eqref{R} across each level,
\[
 \sum_{j\le w_i}R_{ij}=W_i+W_{i+1},\qquad
 W_{B+1}=0 .
\]
The two terminal seed entries cancel. Consequently $W_1$ is an $X$ stabilizer. For $1\le m\le B$ consider
\[
 E_m=\sum_{i=1}^m A_{i1}.
\]
Its syndrome is a single bit at $R_{m1}$ and $W_1\cdot E_m=1$. Indeed the $W_i$ are disjoint stabilizers by summing from $i$ through $B$. The first $m$ all pair oddly with $E_m$, so every syndrome fit has weight at least $m$. This prefix attains the minimum.

\paragraph{A logical support containing all prefixes.}
Choose an inclusion-minimal seed $Z$ logical $z$ through $o$ by Lemma~\ref{logical}. Then
\[
 \bar z=z+\sum_{i=1}^B(A_{i1}+A_{i2})
\]
is silent and projects to $z$. No proper nonempty subset is silent. Before block replacement a silent subset must restrict to zero or $z$ on the seed, since no site in the opposite strip is available. The $R$ equations with all $C$ entries zero then determine every remaining bit. Inside a lifted $p$ there is no nonzero proper silent subset for the inner checks by the minimum coset weight. Thus $\bar z$ is inclusion-minimal after replacement too. This single logical contains every $E_m$. Inclusion-minimality here does not assert that $\bar z$ has weight $d$.

There is also a logical parity test. Take any seed $X$ logical and lift it by the seed-row rule, including the possible $C_{B,1}$ of the second strip. It stays logical by projection. Adding $W_1$ gives an $X$ logical $x^*$ pairing oddly with $E_m$ whose support is confined to the tip and the far end. The following obstruction works using either $W_1$ or $x^*$.

\paragraph{The exact clocks.}
Give all sites in level $i$ height $i$, including their inner blocks. Set $R_{ij},T_{ij}$ and the inner rows there at height $i$. Give the rest of the code height $B$. Checks sharing a site differ in height by at most one, including across types. Indeed the rows touching $A_{ij}$ are at heights $i-1,i$ and those touching $C_{ij}$ at $i,i+1$ (clipped at the ends). All rows touching the tip sites in $W_1$ are at height one.

For $0\le j\le D-3$ take $m=j+2$. Split $E_m$ between two errors as evenly as possible. The only changed check is at height $m$, at least $j+1$ check hops or $2j+3$ Tanner hops from the respective outputs tested on $W_1$. The added logical part at height $B$ is also out of reach since $B=2D+2$. The two corrections must therefore agree on the tested sites at times $j$ and $2j+2$, respectively. Successful corrections must have opposite parities there, because the residuals lie in $S$. This contradiction proves
\[
 \max(L_j^C,L_{2j+2}^T)\le \lceil(j+2)/2\rceil-1
   =\lfloor(j+1)/2\rfloor .
\]
At $j\ge D-2$ the central ceiling is already at most the right side. Tanner times $2j+1,2j+2$ see the same input rows, and time zero has no input. Proposition~\ref{prop:component-gluing} supplies equality. Exchanging the strips proves the other channel.

\subsubsection{The effect of changing the measured basis}\label{remeasure}
Enlarge $K$ to the maximum of its ceiling, two and the uniform row weight bound of both original lists. Take $N$ sufficiently large that $K<d_Q$. In either type, a support-minimal stabilizer of weight at most $K$ has height span at most $K-1$. Indeed its support is connected by shared opposite checks from the original lists. Each disconnected component would commute with all those checks, and therefore be a stabilizer by distance. Each shared row changes site height by at most one, as is also true for the seed extensions.

Suppose an alternative measured $X$ row of weight at most $K$ detects $E_m$, where $w_m>K$. Project it through the inner blocks. Its first-strip $A$ entries are exactly those of~\eqref{diff}, so $g_{m1}=1$ by telescoping. If the entire $g_m$ were one, then for every $j\le w_m$ there would be a first change from zero along column $j$ by time $m$. This would require more than $K$ distinct $A$ entries. Consequently $g_m$ has a horizontal change. For $m<B$ this forces a site of height $m$ on the detecting row, by its projected $C$ entries. There is no seed $X$ term on first-strip $C$ sites.

After $r$ check hops every row visible on $W_1$ is confined to heights at most $1+(r+1)(K-1)$. The same coarse bound suffices for $r$ Tanner hops, even with opposite relays. Take
\[
 m=2+K(r+1),\qquad m\le B/(K+1)^2 .
\]
No detected bit is visible. The same split gives $L_r\le\lceil m/2\rceil-1$. Beyond this range $r+1$ is already at least a fixed positive fraction of $B$ for fixed $K$, so $L_r\le n$ supplies the upper order. Proposition~\ref{prop:component-gluing} supplies the lower order. This finishes Theorem~\ref{main}. The taper is essential to this argument. A fixed width would not defeat every fixed weight bound. Unrestricted products of distant rows can introduce new links and are excluded by the support-minimality condition.

\subsection{A hidden stabilizer or a fast decoder}\label{obstruction}
The example raises a converse question. If a short stabilizer always has a short expression in measured rows, could linear delay persist? The following finite alternative rules it out with a fixed fraction of distance to spare.

Let $G$ join sites sharing a measured row. For $A$ a site set, $H_A$ is the restriction to those columns. All distances in this section are in $G$. We take rows to be nonempty.

\begin{thm}[A hidden stabilizer or a fast decoder]\label{ann}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Choose integers $2\le s\le R\le n$ and $t\ge1$. Put
\[
 a=16s n^2/R^2,\qquad b_*=16n^2/R^2,\qquad J=4R+\lfloor a\rfloor .
\]
If $2t+a<d$, at least one of the following holds.
\begin{enumerate}
\item Every error of weight through $t$ can be corrected in $J+1$ check hops for any ownership or $2J+1$ Tanner hops.
\item Some support-minimal $z\in\row H$ has $0<|z|\le b_*$. Every representation $z=H^\top c$ uses a row all of whose sites are at distance at least $s-1$ from $\supp z$. Every representation needs at least $s-1$ rows.
\end{enumerate}
\end{thm}
\begin{proof}
In components with at least $R$ sites choose a maximal set of centers at pairwise distances greater than $R$. Their $R$-balls cover these components and their disjoint $\lfloor R/2\rfloor$-balls give at most $2n/R$ centers. Write $V_i$ for the distance-$i$ layer from one center. For this center choose a radius $r$ in $R,\ldots,2R-1$ with
\[
 |V_{r-s}|+|V_{r+s}|\le 8n/R,\qquad
 \Big|\bigcup_{r-s<i<r+s}V_i\Big|\le 8sn/R .
\]
The sums of the left sides over all choices are at most $2n$ and $(2s-1)n$. Each bound excludes at most a quarter of the choices. Take $A$ to be the union of the open annuli in the second inequality over all centers. Thus $|A|\le a$ and the exterior neighbors of $A$ occupy at most $b_*$ sites by the first inequality.

Assign each site to the first chosen closed ball containing it. Take smaller components as separate clusters. Every cluster has ambient diameter at most $4R$. On a row crossing between clusters, distances to the first ball center whose ball meets the row are $r,r+1$, because the row is a clique. Its entire support lies at distance at least $s-1$ from $A^c$.

Fit the syndrome on rows internal to each cluster by minimum weight separately. Their concatenation $u$ has weight at most $t$, since the true restrictions are feasible. The residual syndrome $y=H(e+u)$ is supported only on crossing rows. Try to solve $H_Av=y$. On success output $u+v$, extending by zero. The residual is silent and weighs at most $2t+a<d$.

If all promised inputs succeed, these operations are local in the stated times. Fits need rows incident to a $4R$-ball. The second system splits over components of $G[A]$, since no row meets two of them. From a site in such a component all sites in rows touching that component are within $|A|$ steps. Hence all required fits and data are visible on rows incident to a $J$-ball, taking $J+1$ check or $2J+1$ Tanner hops. Use fixed orders throughout, arbitrary local outputs in unsolvable components, and no global success signal.

Otherwise choose $c$ with $H_A^\top c=0$, $c\cdot y=1$. Delete entries on rows missing $A$. This preserves both conditions. Then $H^\top c$ lives on exterior neighbors and pairs oddly with $e+u$. Split it into disjoint support-minimal words of $\row H$, and keep a piece $z$ with odd pairing. Every representation of $z$ uses a crossing row by pairing against $y$. A shortest representation has no zero-sum component under row overlap. The component of that crossing row must therefore reach $\supp z$. A chain of $m$ overlapping cliques can travel at most $m$ site steps, proving the count.
\end{proof}

\begin{cor}[Sublinear generation precludes linear delay]\label{cor:hidden}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Suppose $d-2t\ge\gamma n$ for a fixed $\gamma>0$. If correcting through $t$ requires at least $cn$ hops for fixed $c>0$, some bounded-weight support-minimal stabilizer requires $\Omega(n)$ measured rows, reaching $\Omega(n)$ site distance in every expression. In a good CSS LDPC family this stabilizer even has bounded site diameter.
\end{cor}
\begin{proof}
Choose $0<\eta<\min(1,c/12,\gamma)$, $R=\lfloor\eta n\rfloor$ and $s=\lfloor\eta R^2/(32n)\rfloor$. Eventually $a\le\eta n/2$, $s=\Theta(n)$, $b_*=O_\eta(1)$ and both decoder times are below $cn$.

For diameter, split each opposite generator into connected pieces in $G$. Every piece is silent and below $d_Q$, hence in $S$. If opposite weight is at most $u$ each piece has diameter at most $u-1$. Join sites of $z$ within distance $u-1$. No piece meets two resulting components, so every component commutes with every piece. By distance each component is itself in $\row H$. Minimality forces just one, giving diameter at most $(|z|-1)(u-1)$.
\end{proof}
In particular if for each fixed weight all stabilizers of that weight have uniformly $o(n)$-size representations in the measured lists, the exact profile cannot hold. Apply the corollary to $t=\lfloor d_Q/4\rfloor$. For the tapered strips this obstruction can be seen directly. At $i=\lceil B/2\rceil$ the word $W_i$ has bounded weight, yet the unique basis expansion uses all $R$ rows from $i$ to $B$. Measuring all short minimal words up to some fixed bound and requiring short generation at \emph{every} fixed weight are different conditions.

\subsection{What a long delay forces at a cut}
\begin{prop}[A necessary narrow cut]\label{slab}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
In a good LDPC family, if some centrally feasible target requires $\Omega(n)$ hops, there is a set $U$ of size $\Theta(n)$ below $d_Q$ with $E(U)=O(1)$.
\end{prop}
\begin{proof}
Flooding every connected component of the measured site graph and choosing its least fit realizes the central radius. Hence some component has diameter at least $cn$ for a fixed $c>0$, allowing the obstructed channel to depend on length. Let $d_Q\ge\delta n$. From a diameter endpoint, at most $cn/4$ layers contain more than $4/c$ sites. Partition the remaining layer indices in increasing order into disjoint groups of $\lfloor c\delta n/16\rfloor$ indices, dropping a possible final remainder. Eventually there are more than $1/\delta$ groups. For a group with first and last indices $i,j$ take all layers strictly after $i$ through $j$. These slabs are disjoint, and each contains linearly many sites. One has size smaller than $\delta n$. Crossing rows touch layer $i$ or $j$, so bounded incidence and~\eqref{cut} give the claim.
\end{proof}

\subsubsection{A bounded change at the boundary}
In the tapered strip, one can undo the first attachment before inner encoding by a single controlled-NOT from $C_{B,1}$ to $o$. It removes the two copies of $e_o$ and the extensions of the seed rows. Reverse control and target for the exchanged strip. After encoding, decode the two constant-size endpoint blocks, perform the gate and re-encode. These operations can be routed in bounded depth, since the two blocks share an incident lifted check and the inner blocks have bounded connected incidence. This exposes the strips as fixed states. The distinction is consequential. We next prove that even a different construction cannot avoid a detachable region under the full linear-delay hypothesis.

\begin{lem}[Separating a correctable region]\label{bell}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Take $|U|<d_Q$ in a CSS code with measured $X$ list $H$ and opposite list $F$. Let $G$ join sites sharing a row of $H$. Suppose the lists are LDPC and only boundedly many rows cross the cut, each connected in $G$. A CSS-preserving Clifford circuit using only a bounded number of sites and gates along edges of $G$ makes the code a tensor product of a fixed pure state on $U$ and a code on $U^c$. All gates can be confined to the union of crossing supports.
\end{lem}
\begin{proof}
The rank of $H_UF_U^\top$ is exactly $E(U)$. Its row map pairs the restrictions of $X$ checks with the restricted $Z$ checks. The kernel in the space of restricted $X$ words is precisely $S_X[U]$ by correctability, and $\rank H_U=|U|-\dim S_Z[U]$. Every nonzero entry uses two crossing rows, by full commutation.

Group crossing supports by connected components of their union in $G$. The pairing matrix splits into these groups. In each choose an invertible minor of size equal to its rank, and take invertible combinations of the selected $Z$ rows to make this minor the identity. The corresponding pairings on the other side are identical. On either side write $A,B'$ for the resulting $X,Z$ restrictions, so $A(B')^\top=I$. Form an invertible matrix $T$ with first columns $(B')^\top$ and remaining columns a basis of $\ker A$, on the sites of that side in the group. Then
\[
 AT=B'T^{-\top}=[I\ \ 0].
\]
Binary column additions and swaps realize these dual changes by controlled-NOTs and swaps. Routing by swaps within the connected group restores intermediate sites, even when a path traverses both sides of the cut. Group sizes and their total are bounded.

The selected generators now fix $E(U)$ disjoint Bell pairs across the cut. They account for all the entropy on $U$, since side-preserving changes leave it invariant. One controlled-NOT per pair makes both qubits pure. The normalized projector now has pure reduction on $U$, so the entire codespace has the claimed factorization. Only a bounded number of rows change. The remaining code retains dimension and loses at most a bounded factor in distance by inverse conjugation.
\end{proof}

\begin{thm}[A detachable region with slow recovery]\label{strong}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
In a good CSS LDPC family suppose, in one channel, correcting through $t$ requires $\Omega(n)$ hops in either metric, with $d-2t\ge\gamma n$ for a constant $\gamma>0$. There is a connected set $U$ in the original measured site graph with
\[
 |U|=\Theta(n),\qquad |U|<\min(t,d_Q),
\]
which can be separated as in Lemma~\ref{bell}. Use the transformed measured rows restricted to $U$, dropping zeros and optionally taking a spanning sublist. The fixed state itself then has worst-case syndrome recovery radii
\[
 L_r^C,L_r^T=\Theta(\min\{r,|U|\})\qquad(r\ge3)
\]
for all incident ownerships. Opposite relays may be used from the connected-piece list described below. For a fixed state success means returning a frame with the right syndrome. The radius is capped at its length.
\end{thm}
\begin{proof}
Take $H$ of type $X$ without loss of generality. By Proposition~\ref{prop:component-gluing}, $t=\Omega(n)$. Corollary~\ref{cor:hidden} gives a stabilizer $z\in\row H$ in a bounded ball about some site $v$, with no expression using just rows meeting the ball of radius $L$ about $v$, for some $L=\Theta(n)$. Work only in that component. By binary duality there is a vector $e$ with
\[
 z\cdot e=1,\qquad (He)_a=0\quad\text{for every row $a$ meeting the $L$-ball}.
\]
No weight promise is imposed on $e$.

\emph{Transport of the odd parity.}
Write $V_l$ for layers about $v$. In any expression for $z$ within the component, let $z_l$ be the sum of the rows whose minimum layer is at least $l$. For $l$ beyond the support of $z$ and through $L$, $z_l$ is supported on $V_l$ and $z_l\cdot e=1$. Indeed excluded rows extend at most to layer $l$, and all pair evenly with $e$. Moreover $z_l+z_{l+1}$ is a sum of rows contained in $V_l\cup V_{l+1}$.

\emph{Choosing a component.}
Partition the available layer interval into a sufficiently large fixed number of intervals of nearly equal lengths. Since $\min(t,d_Q)$ is linear, one interval contains fewer than $\min(t,d_Q)$ sites. Choose indices $i,j$ in its first and last quarters with $|V_i|,|V_j|=O(1)$ by averaging. For each component of the induced slab $i<l\le j$ the pairing of the restrictions of $z_l,e$ is constant over that range. Indeed each intervening row stays in one component and pairs evenly. Choose a component $U$ where the pairing is one. It meets every layer and has the required size.

\emph{Separating the sector.}
Split each opposite row into its $G$-connected pieces. These are stabilizers because each is silent and shorter than $d_Q$. They still span, with no increase in incidences. Every crossing row of either list now contains a path exiting the slab and thus meets $V_i$ or $V_j$. There are boundedly many such rows, all within bounded distance of the ends. Apply Lemma~\ref{bell}. Restricted transformed rows span the stabilizers of the detached state by factorization. In the middle third of the slab, $z_l$ is unchanged by the circuit, so its restriction to $U$ is an $X$ stabilizer of that state.

\emph{Keeping the delay.}
Choose a constant $D_*$ bounding the range of layer indices of any transformed row, including opposite pieces. Such a bound follows from connectedness and the bounded circuit support in each group. For a requested $r$ let $s=(D_*+1)(r+3)$. For $r\le c n$ and $c>0$ sufficiently small, every band $[l-s,l+s]$ about a middle-third index lies inside the slab away from the modified rows. Some such band contains $O(r+1)$ sites, as the sum over centers is at most $(2s+1)n$. Restrict $e$ to that band in $U$, setting all other entries to zero. It still pairs oddly with $z_l|_U$. Every measured row visible at its parity outputs through $r$ hops stays inside the band, since one more incident row increases layer range by at most $D_*$. Such rows are unchanged, contained in $U$ by connectivity, and give zero syndrome. The error and zero therefore force identical output parity where they require opposite parity. This gives the upper bound through $cn$ and the length cap suffices thereafter. A fixed CSS state has $\ker H_{\rm state}=S_{\rm state}$ in the indicated channel, so the common-fit proof gives the lower order without a distance restriction.
\end{proof}

The theorem concerns a connected region in the original graph. It neither asserts that the fixed state is a product of single sites nor gives a shallow circuit preparing it. The inherited measurement rule matters. Arbitrarily multiplying distant generators after separation can change the communication problem.

\subsubsection{The converse for general stabilizer measurements}
The two CSS clocks distinguish channels. There is also a channel-free formulation of the no-go result in the full stabilizer graph.

\begin{cor}[General Pauli measurements]\label{pauli}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Theorem~\ref{strong} holds for good binary stabilizer LDPC codes with all stabilizer generators measured, Pauli errors and frames, a Clifford in place of a CSS-preserving Clifford, and $d=d_Q$. The radius conclusion applies for $r\ge4$.
\end{cor}
\begin{proof}
Represent a Pauli modulo phase by a pair of bits per site, with pairing
$[v,w]=v^\top J_s w$, where $J_s$ exchanges $X$ and $Z$ coordinates. Let $F$ be the generator matrix and $H=FJ_s$ the syndrome map. Graphs use the nonidentity sites of each row. Swapping competing strings on a connected disagreement component still proves the common-fit bound, allowing $2t$ check hops or $4t-1$ Tanner hops. A single differing Pauli could commute with the owning row, so start the check count from one known site.

In Theorem~\ref{ann} restrict both columns per site in $A$, and count sites in the two least fits and the repair. The dual obstruction now gives $F^\top c$, supported on the same exterior neighbors, pairing symplectically to one with the fit difference. Split it into connected components in the measured graph. Each commutes with every generator and has bounded weight in the linear-delay application, so each is a stabilizer. Keep an oddly pairing component. Every expression still needs a crossing row, which is all that the parity transport proof uses. Disjointness or minimality of alternative Pauli labels is unnecessary.

For the separating circuit, let $S[U]$ denote all supported stabilizers in binary form. Correctability gives $(\row F_U)^{\perp_s}=S[U]$, so the alternating form on $\row F_U$ has radical $S[U]$ and rank $2(|U|-\dim S[U])$. Only crossing generators contribute. Within each connected group of crossing supports, pair off rows with pairing one on $U$, clearing both pairings from later rows by addition. The resulting symplectic pairs have identical pairings on the other side. On each side they reduce to single-site $X,Z$ pairs by local Clifford gates. Indeed single-site gates and controlled-NOTs first make one member a single $Z$. Its partner has $X$ or $Y$ there. A phase gate makes this $X$, then controlled Paulis from that pivot remove the partner's other entries while preserving the first member. Commutation clears the pivot from the remaining pairs. This gives one Bell pair per two dimensions of rank, up to removable signs. The entropy argument and routing are unchanged.

Finally use symplectic pairing in place of the dot product in every layer. Odd pairing is additive on components and forces a change of the output parity. The restricted transformed generator sublists and the band argument therefore give the same order bounds.
\end{proof}

\subsection{Growing width and the sharp time scale}
The converse leaves room for nearly linear delays even if no growing correctable subset has bounded entropy. We give details because the distinction between zero entropy and bounded entropy matters for interpreting the main example.

\begin{thm}[No large bounded-entropy region]\label{wide}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Fix $q\ge1$. Let $m$ run over lengths of a good binary CSS LDPC seed family. Choose even $w=w(m)$ tending to infinity with $w\le\lfloor\sqrt m\rfloor$. There are indecomposable good CSS LDPC codes with $n=\Theta(m)$ and the same $P_\infty=2^q-1$ as before, satisfying
\[
 E(U)\ \ge\ c_q\min\{\sqrt{\min(|U|,n-|U|)},\,w\}
\]
for every $U$, with a positive constant depending also on the degree bounds. The equalities~\eqref{profiles} hold at least for $0\le r\le\lfloor m/w\rfloor-3$. In particular $w$ of order $\log m$ gives exact linear growth through order $n/\log n$ rounds.
\end{thm}
\begin{proof}
\emph{A graph witnessing a lower bound.}
Use any lists of $X,Z$ stabilizers $F_X,F_Z$ with bounded weight and incidence. Set $M_U=F_X|_U(F_Z|_U)^\top$. Then
\[
 \rank M_U\le E(U).
\]
Both arguments in the pairing on $U$ are orthogonal to the opposite local stabilizer spaces by commutation. The first argument therefore takes values in $S_Z[U]^\perp/S_X[U]$ on $U$, of dimension $E(U)$. With bounded row and column weights of $M_U$, its rank is at least a fixed fraction of its nonzero entry count. Indeed a row basis covers all nonzero columns. In particular draw an edge between two sites if a pair of rows intersects at exactly these sites. Every cut edge gives a distinct nonzero entry. The resulting graph has bounded degree.

\emph{Seed geometry.}
First replace each seed qubit by a seven-site block from Section~\ref{sec:protect} with $q=1$. Put these blocks on a rectangular grid of width $u=\lfloor\sqrt m\rfloor$ with $\lfloor m/u\rfloor$ full rows and possibly one partial row. Assign a different site of a block to each incident edge. Apply one layer of disjoint controlled-NOT gates, one per edge, in any orientations. This is a CSS-preserving change of coordinates, with each output support at most twice as large as the input and likewise for the inverse. It preserves goodness. In binary notation the controlling $X$ gains a target $X$ and a target $Z$ gains a controlling $Z$.

In the graph just defined, each seven-site block remains a clique. Indeed the nonzero simplex words on its seven points are the indicators of nonzero linear forms. For any pair of distinct points choose two independent forms both taking value one on both points. Their common one-set is precisely that pair. The extra $X$ and $Z$ entries from the gates cannot meet outside the block since ports are distinct. Each interblock edge also occurs. Use an $X$ word containing its control in the source block and a $Z$ word containing its target in the destination. They intersect exactly on the gate pair, as the grid is simple and all ports distinct.

\emph{Two wide strips.}
Use this new seed with $N=7m$ sites. Attach two strips of width $w=w(m)$ independent of level and length $B=\lfloor m/w\rfloor$. For each pair of adjacent terminal indices $(2j-1,2j)$ use its own attachment site $o_j$ in place of $o$ in~\eqref{R}. Extend the seed $Z$ rows by $\sum_j z_{o_j} C_{B,2j-1}$. Use disjoint sites for the exchanged strip. Choose one port per block along a full boundary row for one strip, and along the last complete row for the other, with each set of $w/2$ in distinct blocks. These ports need not be reserved from the earlier layer of gates.

The commutation and projection proofs apply pair by pair. The seed projection adds $x_{C_{B,2j-1}}$ at $o_j$, with no site used twice. In~\eqref{diff} the same one-coordinate argument shows minimality of each strip row. Take a minimal independent seed basis before attachment. The row-weight increase on extension is at most a factor of two. The two copies of each attachment cancel in the sum producing $W_1$. Make the same final inner replacements as before, omitting just the first rail on each strip. This proves the physical threshold and the prefix obstruction for $0\le j\le B-3$ with $m'=j+2$ prefix sites, using only $W_1$. Together with Proposition~\ref{prop:component-gluing} and the central upper bound this gives~\eqref{profiles} through the stated interval.

\emph{Edges before the final replacement.}
Use all conjugated local words used to certify the seed graph, extended through the terminals by the same rule. Their mutual intersections on the seed are unchanged and the extra coordinates of opposite types are disjoint. Each terminal port meets its $C_{B,2j-1}$ by a graph edge, using one incident seed row and a terminal $R$. Inside a strip, $C_{ij}$ is joined to $A_{ij},A_{i,j+1}$ and their next-level copies when present, by intersecting $R$ and $T$ rows. Consequently the graph is connected. In particular it witnesses indecomposability, since a cut splitting the code would give zero restricted pairings.

\emph{Counting cut edges.}
We give the details of the square-root estimate. For an ordinary rectangle of sides $l\ge v$ let $b$ be the number of cut edges. If $b<v$, at most $b$ rows and $b$ columns can be mixed. Entirely monochromatic rows and columns exist and all have one common color, by intersection. Therefore at most $b^2$ sites differ from that color.

Represent each seed block by one site, and each strip cell by $A_{ij}$. Adjacent representatives in each of the three rectangles are joined by paths of length at most three in the graph. For the strip use the $C$ sites between columns, choosing the preceding column at the right boundary. The same holds from each selected terminal $A_{B,2j-1}$ to its corresponding seed representative through the $C$ site and port. For a cut with $b$ edges in the graph the total number of broken rectangle edges and terminal links is at most $C b$ for a fixed constant $C$. Indeed every representing path through a given edge starts within distance three and there are boundedly many paths per starting site. Each extra site, including sites of the partial seed row, can similarly be assigned to a full rectangle representative within bounded distance with bounded multiplicity. At most $C' b$ such assignments cross.

If $C b<w/8$, apply the rectangle estimate to each of the three rectangles. All full seed rows and strip terminal rows agree with their respective common colors except at most $C b$ entries per row, since only mixed columns can disagree. Different common colors would break at least $w/2-2C b>C b$ terminal links. Thus the smaller side of the whole cut has size at most a constant times $b^2+b$. For a nontrivial cut $b\ge1$. The alternative $C b\ge w/8$ gives the other term of the bound.

\emph{Passing through the final blocks.}
Inside each final encoded block every pair of distinct sites occurs as an exact two-point $X,Z$ intersection. In the flat argument of Section~\ref{sec:protect} let $L=\langle u+v\rangle$ for the two points. In the $2q$-dimensional quotient by $L$ choose complementary $q$-spaces neither containing the nonzero image of $u$. This is possible by taking a basis in which that image is the sum of one basis vector in each half. Their preimages translated by $u$ give the required two flats. Use all minimum flat checks in the rank test, at constant cost for fixed $q$.

Color each old site by the parity on its lifted $p$, or its own color if bare. Every broken old edge gives a nonzero restricted pairing between the lifted rows since $|p|$ is odd. Thus old cut size and the number of mixed final blocks are both $O_q(E(U))$. Every unmixed block has its assigned color. If the old cut is small, the smaller new side therefore has size at most $O_q(E(U)^2+E(U))$. If $E(U)=0$ every block is unmixed with the same color. This proves the bound including trivial cuts and again precludes splitting.
\end{proof}

\begin{cor}[Sharp time scale under the cut bound]\label{scale}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Assume the entropy inequality of Theorem~\ref{wide} with $1\le w\le\sqrt n$ for a good CSS LDPC family. The central radius is attainable in $O(n/w)$ hops. For the codes of that theorem the time needed to correct through $\lfloor d_Q/4\rfloor$ is $\Theta(n/w)$. No unitary supported on $O(1)$ sites can detach a fixed state on a growing set with growing complement when $w\to\infty$.
\end{cor}
\begin{proof}
In either measured site graph grow a ball of size $v$ toward $\eta n$, for a fixed $\eta<\min(1/2,d_Q/n)$ bounded away from zero. By~\eqref{cut}, at least $c_q\min(\sqrt v,w)$ measured rows cross its boundary. Each hits the next layer, whose size is therefore at least this number divided by the incidence bound. Up to $w^2$ the square root of the size increases by a fixed positive amount per step, by rationalizing $\sqrt{v+a\sqrt v}-\sqrt v$ for fixed $a>0$. Thereafter each step gains $\Omega(w)$ sites. Thus balls of radius $O(w+n/w)$ contain at least $\eta n$ sites. Packing disjoint such balls along a geodesic gives the diameter bound in each component. Flooding proves the upper bound. The exact profile up to $\lfloor m/w\rfloor-3=o(n)$ proves the matching lower bound.

If a unitary supported on $s$ sites exposed a pure factor on $U$, undo it starting from that factor. The reduction on the untouched part of $U$ has rank at most $2^s$ by Schmidt decomposition and stays unchanged. Adding back the touched sites gives rank at most $2^{2s}$ on $U$. Hence $E(U)\le2s$, proving the last assertion.
\end{proof}

\section{An architecture-independent expansion criterion}\label{sec:glue}
The preceding obstructions use only communication and algebra.
Here we give a positive test on the two binary maps before specifying
a code architecture. The test separates expansion of the syndrome
from the work of selecting consistent stabilizer corrections. The
square constructions in Sections~\ref{sec:bench}--\ref{sec:edge}
provide a separate route by charts and by contraction. Their
unconditional guarantees do not require an appeal to this test.

Fix a channel and write $B$ for a binary matrix whose columns
generate $S$, so $HB=0$. In the site graph two qubits are adjacent
if they share a row of $H$. Write $N_a(i)$ for its closed balls.
Assume each generator support has diameter at most $s\ge1$ in
this graph, and fix a site $i_g$ in the support of each generator
$g$. Zero generators can be discarded. Let $b_H,b_B\ge1$ bound
the column weights of $H,B$, respectively.

\begin{thm}[Agreement from two expansion bounds]\label{thm:glue}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Suppose $\beta,\eta>0$ and $K\ge1$. For all $|x|\le A$ assume
\begin{align*}
 |Hx|&\ge\beta\min_u|x+Bu|,\\
 Hx=0&\quad\Longrightarrow\quad
    \exists u\quad (x=Bu,\ |u|\le K|x|).
\end{align*}
Also assume $|Bu|\ge\eta|u|$ for $|u|\le D_B$.
Set $p_H=1+\beta/b_H$ and $p_B=1+\eta/b_B$.
For positive integers $t,\ell,m$ with $t\le n$ satisfying
\begin{equation}\label{eq:glue-budget}
 4t\le A,\qquad 12Kt\le D_B,\qquad
 2t<p_H^\ell,\qquad 12Kt<p_B^m,
\end{equation}
put $j=s(m+1)+\ell$, taking $s$ integral. Then in this channel
\[
 L_{j+1}^C(o)\ge t\quad(\forall o),\qquad L_{2j+1}^T\ge t .
\]
\end{thm}

The first inequality controls distance to the stabilizer space.
The second bounds the number of generators needed to express
a small stabilizer. The last expansion condition controls
relations among the chosen generators. In particular the theorem
does not apply to a list with a nonzero dependency of weight
at most $D_B$.

\begin{proof}
\emph{Growth in successive shells.}
For a binary matrix $M$ with column weights at most $b$, join two
column indices when they share a row. Let $v$ be in the support of
$w$, and let $w_a$ be $w$ restricted to the closed $a$-ball about
$v$. Suppose for $0\le a<L$ that $|Mw_a|\ge\rho|w_a|$ and that
$Mw$ vanishes on every row touching that ball. Each nonzero row
of $Mw_a$ must also touch the support of $w$ outside the ball,
necessarily in the next shell. Thus
\[
 \rho |w_a|\le |Mw_a|\le b\bigl(|w_{a+1}|-|w_a|\bigr),
 \qquad |w|\ge(1+\rho/b)^L .
\]

\emph{Choices for a pair of fits.}
For each $|x|\le2t$, choose a least-weight
$y(x)\in x+\operatorname{im}B$. Since $|x+y(x)|\le4t$ and
$H(x+y(x))=0$, we may write
\[
 x=y(x)+Bu(x),\qquad |u(x)|\le4Kt.
\]
Choose a least-weight lift, breaking all ties by fixed coordinate
orders, so the choices depend only on $x$. Every restriction $w$
of $y(x)$ to a subset of its support also minimizes weight modulo
$\operatorname{im}B$. Otherwise replacing $w$ by a lighter
equivalent word in $y(x)$ would strictly decrease the total weight.
In particular $|Hw|\ge\beta |w|$.

\emph{Local fits.}
For each site $i$ take $f_i$ to be the least-weight fit to the
syndrome on the rows incident to $N_{sm+\ell}(i)$, again with a
common tie rule. For a true error $e$ of weight at most $t$ these
fits have weight at most $t$. A fit is zero outside the union of
the incident rows. For $B_{ig}=1$, the site $i$ can compute both
$f_i$ and $f_{i_g}$ from the rows incident to $N_j(i)$ since
$\operatorname{dist}(i,i_g)\le s$. All such rows are visible in
$2j+1$ Tanner rounds or $j+1$ check rounds from any incident owner.
Output the bit
\begin{equation}\label{eq:glue-bit}
 c_i=(f_i)_i+\sum_{g:B_{ig}=1} u(f_i+f_{i_g})_g .
\end{equation}
Define arbitrary outputs on local data violating the weight promise.

\emph{Consistency of three fits.}
Fix $i,g$ with $B_{ig}=1$. For each of
$x=e+f_i,\ e+f_{i_g},\ f_i+f_{i_g}$, the vector $Hy(x)=Hx$
vanishes on the rows incident to the intersection of the two
$(sm+\ell)$-balls. Hence $y(x)$ vanishes on
\[
 W=N_{sm}(i)\cap N_{sm}(i_g).
\]
Indeed a support site in $W$ would have its entire $\ell$-ball
in the larger intersection. Applying the shell bound with $M=H$
and $\rho=\beta$ there would give $|y(x)|\ge p_H^\ell>2t$.

Now put $v=u(e+f_i)+u(e+f_{i_g})+u(f_i+f_{i_g})$. Its weight is
at most $12Kt$, and $Bv$ vanishes on $W$ since the three arguments
sum to zero. In the graph of columns of $B$, every column at distance
$a$ from $g$ has support within site distance $s(a+1)$ of
\emph{both} $i$ and $i_g$. This follows by chaining the shared
sites and using the diameter bound on each column. Thus every
row of $B$ touching the $(m-1)$-ball about $g$ belongs to $W$.
If $v_g=1$, the shell bound with $M=B$ and $\rho=\eta$ gives
$|v|\ge p_B^m>12Kt$, a contradiction. Here all the restrictions
have weight at most $D_B$.

Finally define $z_g=u(e+f_{i_g})_g$, the same value for every
site using $g$. Substituting $v_g=0$ into~\eqref{eq:glue-bit}
and using $y(e+f_i)_i=0$ gives $c_i+e_i=(Bz)_i$.
For a site in no generator the same vanishing follows by applying
the first shell argument to $y(e+f_i)$ about $i$ alone. Thus $c+e\in S$.
\end{proof}

\paragraph{Explicit growth rate.}
With natural logarithms put
\[
 \chi=\frac{1}{\log p_H}+\frac{s}{\log p_B},\qquad
 J_0=2s+1+\frac{\log 2}{\log p_H}
             +\frac{s\log(12K)}{\log p_B}.
\]
Taking $\ell=1+\lfloor\log_{p_H}(2t)\rfloor$ and
$m=1+\lfloor\log_{p_B}(12Kt)\rfloor$ gives
$j\le J_0+\chi\log t$. Consequently for every integer $a\ge0$,
\[
 \min\{L_{a+1}^C(o),L_{2a+1}^T\}\ge
 \left\lfloor\min\left\{n,\frac A4,\frac{D_B}{12K},
                 \exp\bigl((a-J_0)/\chi\bigr)\right\}\right\rfloor .
\]
For a joint guarantee take the smaller of the channel bounds.
Uniform constants and linear cutoffs suffice for exponential growth
up to a linear target. These are additional hypotheses on a
presentation.

\paragraph{Local cost.}
If the site degree is at most $d$, at most
$R=b_H\sum_{a=0}^j d^a$ measured bits enter any output.
With the public presentation one may tabulate~\eqref{eq:glue-bit}
in at most $2^R$ bits per output and use at most $R$ binary tests
after flooding, independently of length for fixed $t$ and uniform
bounds. This counts online local work and allows preprocessing.
In particular, it gives no claim of efficient scaling with $t$.

\section{The square-qubit benchmark}\label{sec:bench}
We first group the measured rows at each corner into a single processor.
Proposition~\ref{prop:bench} relates the resulting recovery radii to the
factor distances and the number of codeword lines needed to represent a
local error. We use these bounds below to analyze individual checks.

In the four-part version of quantum Tanner codes \cite{qt,lzdec} the corners of a face $(g,a,b)$ have coordinates $g,ag,gb,agb$ at the four tags $00,01,10,11$ respectively. The two labels operate on opposite sides of the group. Measured corners of a channel are one diagonal pair of tags. Their blocks have kernel
\[
 C_A\otimes\F^\Delta+\F^\Delta\otimes C_B,\qquad
 a_0=d(C_A),\quad b_0=d(C_B),\quad d=\min(a_0,b_0).
\]
This is the kernel of the tensor of parity checks by dimension. Stabilizer corners on the other diagonal carry $C_A\otimes C_B$. The opposite channel interchanges the diagonals and dualizes the factors. Here one entire measured tag owns the outputs in the grouped benchmark. A depth-$R$ chart identifies the box of radii $R,R$ in two regular labelled trees at each center injectively, including all squares. A face pairs one tree edge from each coordinate. Assume such charts, and a line bound $\lambda_0$ meaning that a kernel matrix of weight $w$ is a sum of at most $w/\lambda_0$ nonzero codeword rows and columns. A nonzero kernel matrix costs at least $d$, since on fewer than $a_0$ occupied rows the corresponding columns of a parity check for $C_A$ are independent, forcing each row into $C_B$. In particular $\lambda_0\le d$.

\begin{prop}[Whole-tag benchmark]\label{prop:bench}\hspace{.2em}\status{Chart-based}\par\nobreak\noindent
In one channel, for $d\ge4$, $\max(a_0,b_0)<\lceil3d/2\rceil$ and $R\ge6$,
\[
 P_\infty=P_2^C=b(a_0b_0),\qquad L_1^C=P_1^C=b(d^2),\qquad
 L_2^C>P_\infty .
\]
Also $12t<d\lambda_0^2$ suffices for $L_2^C\ge t$, and
$L_2^C\le b(d^3-d^2+d)$. Thus at linear factor distances and linear line bound the two-hop separation is quadratic versus cubic. The first gain is at two check hops and three Tanner hops, with $P^T_3=P_\infty$.
\end{prop}
\begin{proof}
Each measured corner is one grouped processor. Recode the local syndrome in a common tensor parity basis. The kernels agree in the aligned labels, so this loses no information. Call the other measured tag the relays. A difference through an owner, silent there and at its neighboring relays, costs $d^2$ because its at least $d$ occupied slots reach distinct relays. At time zero the single-grid minimum distance gives $P^C_0\ge b(d)$. For the converse at $r=0,1,2$, pair a fixed edge of the second factor with the subtree obtained by continuing one minimum word of the first factor to depth $r+1$, interchanging directions if necessary. Its weight is $d\sum_{j=0}^r(d-1)^j$. Only leaves fire. The XOR of the leaf blocks of each first branch equals the nonzero tensor column on the first edge, since internal blocks vanish and both ends see the same column. Split the support in halves. Changed outputs must be owned within $r$ hops of leaves. At $r=0$ no owner sees a leaf. Otherwise by owner parity their first coordinates are within $r-1$ of leaves. Both ends of each changed face therefore lie within radius $r$ of one leaf. These neighborhoods are disjoint across first branches, and the chart contains them. Summing the two endpoint contributions gives zero per branch, contradicting the required nonzero XOR.

For two-hop achievability first take a discrepancy through the owner silent throughout the view and of weight below $d\lceil3d/2\rceil$. At the root it has weight $w<\lceil3d/2\rceil$ by counting relays. It is a single codeword line. Indeed if its occupied rectangle has $m<a_0$ rows, all rows are words and only one is nonzero, and similarly for columns. Otherwise with $n'$ occupied columns the parity equation bounds matrix rank by $m-a_0+1+n'-b_0+1$ by restricting the checks to these labels. Rank is at least $m+n'-w$ by the components of the bipartite support, a contradiction.

Suppose this line varies in the first direction. At each reached relay consider the row returning along the first edge. Either all its sites lie in this row or at least $d-1$ lie off it. Indeed fewer off it force all rows to be words. Off-row sites reach distinct new owners by uniqueness of the outward two-step path, separate from the returning rows. If all relays are impure this costs at least $d^2(d-1)$ away from the root. In the mixed case a pure row also reaches $d-1$ new owners, costing at least $d(2d-1)$ including the root. Both exceed the allowed budget. If two pure rows differ, their union occupies at least $\lceil3b_0/2\rceil$ labels by counting both words and their sum. Each label requires another silent block, counting the root once. Thus the rows coincide and the discrepancy contains a complete stabilizer rectangle. Its weight is at least $a_0b_0$, attained by a minimum tensor. This proves the physical claim. Comparing minimum local and global fits with common lexicographic ties excludes disagreement by toggling that rectangle. Repeated removal also shows any globally silent difference below the threshold is a stabilizer. This gives strict gain since $2\lceil a_0b_0/2\rceil<d\lceil3d/2\rceil$.

\paragraph{Three Tanner hops suffice for the same first gain.}
In fact $P^T_3=b(a_0b_0)$ and $L^T_3>P_\infty$ in the grouped model. Exchange axes so $a_0=d\le b_0$ and let $t=\lceil db_0/2\rceil$. Consider any discrepancy of weight at most $2t$ through a disputed face, silent on its Tanner view at time three. It is silent at both endpoints $x,y$ and at all their neighbors. Since $2t\le db_0+1<d\lceil3d/2\rceil$, the same rank and relay counts force a single word line at each of $x,y$.

If the two lines vary along the same axis, let them reach $u,v$ opposite blocks respectively. Count occupied sites incident to each set of blocks, paying at least $d$ per block. The two counts overlap in just $u+v-1$ faces. Indeed every neighbor of $x$ on its line other than $y$ has varying coordinate at tree distance three from every neighbor of $y$ on its line other than $x$. The overlap thus consists just of the two lines through $x,y$. The total is at least $(u+v)(d-1)+1\ge2d(d-1)+1>db_0+1$.

Otherwise the lines are perpendicular in one stabilizer grid. Call the line in the factor of distance $b_0$ the line at $x$ and write $Y$ for its opposite blocks, $X$ for those on the line at $y$. The blocks of $Y$ each cost at least $d$. Hence $|Y|=b_0$ and at most one occupied face lies outside those blocks. At every block of $X$ all faces meeting $Y$ are confined to the returning line, by the chart. At most one face off that line forces complete purity by the same parity argument as above. Its word has weight at least $b_0$ and at most one position outside $Y$. In aligned edge labels its distance from the word supported on $Y$ is therefore at most two, forcing equality. The discrepancy contains the full stabilizer rectangle $X\times Y$. This proves the physical claim and minimum-fit agreement at $t$. The conversion theorem and the whole-tag upper bound at check time one exclude earlier Tanner gain.

For the cubic bound let each owner choose a minimum fit on its own block. Their union $f$ costs at most $t$. Send these bits to the relays and return the residual syndromes. The true residual $e+f$ consists of at most $s=\lfloor2t/\lambda_0\rfloor$ owner lines. Group them at stabilizer corners $K$, orienting the matrix so owners index rows, relays columns. Write $P_K$ for such a candidate. Denote the relays adjacent to $K$ or owner $x$ by $Y(K),Y(x)$ respectively. For $K\sim x$, $Y(K)\subset Y(x)$. A line on a different grid sends at most one site to $Y(K)$. A line on a grid not adjacent to $x$ sends at most one site to $Y(x)$. Indeed the neighbors of $x$ are indexed by first steps $(i,j)$. Incident grids fix one of these coordinates, while any other contributing grid has an outward second step with unique parent.

A candidate is a decomposition on all grids into at most $s$ owner lines in total, constrained only on the specified relay syndromes. A line missing the prescribed relays can be dropped. Hence searches may be restricted to their incident neighborhood, with all choices fixed by a common order. For two candidates $P,Q$ fitting $Y(K)$ their difference there can be corrected on $K$ to a tensor by a unique matrix $E_K(P,Q)$ of at most $h=\lfloor2s/\lambda_0\rfloor$ codeword rows. More precisely,
$P_K+Q_K+E_K(P,Q)$ belongs to the stabilizer tensor space on $K$, with the
factors ordered according to the chosen row and column orientation.
At each relay the specified column differs from a codeword column by at most the weight supplied by all other grids at that relay. To see this, contract the silent matrix with a dual row word taking value one in that position, available since the row code contains no unit vector. Summing these costs gives at most $2s$. The resulting error matrix lies in the sum of the two line spaces. Its row part in a shortest line decomposition gives the desired correction. Two such choices differ by a tensor on at most $2h<d$ rows. The same proof on three candidates gives the triangle identity since $3h\le12t/\lambda_0^2<d$.

Use a common reference $Q$ fitting $Y(K)$ on each grid, replacing $P_K$ by $Q_K+E_K(P,Q)$. This only adds stabilizers. Each owner takes any candidate fitting $Y(x)$ and writes its part after this replacement and addition of $f$. The identity $E_K(P,Q)+E_K(P',Q)=E_K(P,P')$ shows that two choices differ after replacement on at most $h$ rows per incident grid. For the comparison at $x$, modify only the grids incident to $x$. All other grids retain their sparse decompositions. The modifications preserve the relay equations and the output at $x$ is the same as with all modifications. A nonzero disagreement at $x$ reaches at least $d$ silent relays. At each, the two incident grids can supply only $2h$ sites, so the other grids must supply $d(d-2h)$ in total. They supply at most $2s<(h+1)\lambda_0\le d(d-2h)$. Thus every answer agrees with the one assembled from the true residual.
\end{proof}

These are conditional local calculations for charts. Identical lists can give many parallel edges at the identity, preventing such charts even at small depth. The expansion schedules below use different assumptions. The comparison should not be read as applying the chart bound to every Ramanujan example.

\section{From a parallel decoding guarantee to a radius}\label{sec:parallel-audit}

We count the hops needed to execute one ordered sweep. This separates
the combinatorial progress estimate from the placement of the data.
All page references below use the linked preprints.

\begin{thm}[Fixed schedules and integer thresholds]\label{thm:integer-sweep}\hspace{.2em}\status{Contraction-based}\par\nobreak\noindent
Suppose a deterministic decoder on the specified graph uses $I$ initial
hops, $k_{\rm col}$ successive substeps per sweep costing at most $c_0$
hops each, and $J$ final hops to the specified outputs. Write
$H_{\rm sw}=c_0k_{\rm col}$ and $k=\lfloor(r-I-J)/H_{\rm sw}\rfloor$
for $r\ge I+J$, with $H_{\rm sw}>0$. Suppose for every error of
weight $t\le T_*$ an integer potential satisfies
\[
 0\le p_0\le Mt,\qquad 0\le p_{j+1}\le \rho p_j,\qquad
 M>0,\quad 0<\rho<1 .
\]
Require that finalizing when $p_j=0$ gives logical success and that
all sweeps, including padding, are local without a global test. Put
\[
 a_0=0,\qquad a_{j+1}=\left\lceil\frac{a_j+1}{\rho}\right\rceil-1 .
\]
Then the radius is at least
$\min\{T_*,\lceil(a_k+1)/M\rceil-1\}$, assuming an integral cap
$0\le T_*\le n$. In particular it is at least
$\min\{T_*,\lceil \rho^{-k}/M\rceil-1\}$.
The latter bound alone holds if one has just an end-to-end guarantee
$|e+f_k|_R\le M\rho^k t$, where $|x|_R=\min_{s\in S}|x+s|$.
\end{thm}
\begin{proof}
The largest possible successor of an integer $p$ is $\lfloor\rho p\rfloor$.
It is at most $a_j$ exactly when $p<(a_j+1)/\rho$.
This proves the recurrence and its sharpness from these inequalities
alone, by iterating the largest possible successor. Apply it to
$\lfloor Mt\rfloor$. For the simpler bound $M\rho^kt<1$ suffices by
integrality. An estimate comparing each output only to the original
error gives no recurrence comparing consecutive reduced weights.
\end{proof}

\subsection{The strict endpoint and the cost of a sweep}
For contraction of the reduced residual take $M=1$ and $T_*=\lfloor\gamma n\rfloor$, assuming reapplication on each residual is legitimate. A syndrome-only sweep with fresh state can be analyzed on a minimum representative since stabilizers do not change its input. With state one needs contraction on every reachable state. A sufficient onset for $p=P_\infty<T_*$ is
\[
 I+J+H_{\rm sw}\big(\lfloor\log_{1/\rho}(p+1)\rfloor+1\big).
\]
The exact guarantee from the recurrence uses the first $k$ with $a_k\ge p+1$. At $\rho=1/2$ the sequence is $2^k-1$. Rounding down $\rho^{-k}$ would miss equality. At zero sweeps that proposed guarantee would already correct one error without reading any syndrome in the qubit model. Throughout, $H_{\rm sw}$ is the duration of a specified padded schedule. Constant work at fixed onset requires bounded local update cost or finite labelled transition tables with bounded input and state, a condition separate from contraction.

\paragraph{Why a greedy step does not imply a sweep estimate.}
On $m$ bits allow bit $i$ to be removed only if it is set and its predecessor is clear, with a fixed clear boundary on the left. This radius-one rule has a strict improvement on every nonempty input and takes at most $m$ moves. Two color phases can take an all-one string merely to length $m-2$. This refutes the inference from strict descent alone. Whether a particular greedy algorithm parallelizes requires a separate argument.

\paragraph{A positive-time counterexample to rounding down.}
Take three state blocks of the preceding construction at $q=1$, with the modified checks for the $Z$ error channel. At processor $i$ group the three nonconstant checks of block $i$ with the $i$th modified row. These groups form a path. Assign every bit in block $i$ to $i$. With block parities $u,v,w$ the extra inputs are $a=u+v$, $b=v+w$, $c=w$. In one hop the second and third processors can recover their own full syndrome (their parities are $b+c,c$). The first estimates $u$ by $a(1+b)$. This is correct for every single error. Decode each four-bit block syndrome by a fixed section. A wrong first parity leaves a residual equivalent to one origin bit, since this bit has precisely the missing syndrome and the block encodes no qubits. The first sweep therefore contracts reduced weight by $1/2$ on all errors of weight at most two. At zero reduced weight every input bit of syndrome vanishes, and at reduced weight one the singleton reasoning applies. One more hop shares $c$ with the first processor, which toggles the origin if needed. Later sweeps do nothing. The state includes the sweep phase and forwarded measurements. There is no global test.

To give positive encoded dimension include the shortened seven-bit outer code protected by the same inner code as in the finite table, with all its measured rows at one processor. Its distance nine permits exact logical correction through two immediately. This gives a $[[73,1,9]]$ code. The opposite state channel measures one full, unmodified block at each processor. The direct sum has $P_\infty=1$. Take all three origins, split one against two. Only the last check differs. No one-hop decoder can recover their first-block parities. Thus $L_1^C=1$, $L_2^C\ge2$ for the stated owners. The binary ball contains $2,702$ errors, of which $192$ leave reduced weight one after the first hop. Across all $23,872$ Pauli inputs through weight two, $768$ do so. This realizes the failure of both non-strict formulas at positive time, even with $I=J=0$, $c_0=k_{\rm col}=1$, $M=1$ and $\rho=1/2$.

\subsection{The four-color mismatch decoder}\label{sec:lz-audit}

Use the quadripartite square complex of \cite[pp.~9--12]{lzdec}.
Each face has one corner of each tag $ij\in\{00,01,10,11\}$.
An $A$ edge changes $j$ and a $B$ edge changes $i$.
Around a vertex the $\Delta^2$ faces form an $A\times B$ array,
with aligned labels along common edges. A column along a $B$ edge
carries a word of $U\subseteq\F^A$, a row along an $A$ edge one
of $W\subseteq\F^B$. Write $U\boxplus W$ for sums of these lines.
A product expansion constant $\kappa$ means that each such array $x$
admits a decomposition using at most $|x|/(\kappa\Delta)$ nonzero
lines. For the following imports assume the hypotheses of
\cite[Secs.~2.4--2.7, Thms.~12, 20]{lzdec}, in particular the required
Ramanujan expansion, sufficiently large fixed $\Delta$ for the chosen
constants, complementary factor rates, distances at least
$d_r\Delta$ for both factors and their duals, and product expansion
$\kappa$ for both pairs. Take $0<\epsilon<1/6$. Set
\[
 N=\Delta^2|V_{00}|,\quad
 \rho_\epsilon=1-(1-6\epsilon)/16,\qquad
 T_{\rm LZ}=\left\lceil
 \frac{d_r^2\kappa^2 N}{2^{12}\Delta}
       \min\{\epsilon^3/16,\kappa\}\right\rceil-1 .
\]
Here $N$ counts faces. It equals the quantum Tanner length.

For one channel the measured checks are a basis of
$U^\perp\otimes W^\perp$ at odd corners $01,10$.
The stabilizers are generated by $U\otimes W$ at even corners.
Interchange parities and dualize the factors for the other channel.
At each measured corner choose a minimum-weight local syndrome fit
$\varepsilon_v$. Sum the two fits at each face into the mismatch $Z$.
In tag order $00,01,10,11$, at each vertex of the current tag choose a
maximum-weight $x\in U\boxplus W$ with
$|Z|-|Z+x|\ge |x|/2$, allowing zero. Write $x=c+r$ with a minimum
total number of column and row words. Add $c,r$ to the arrays
$C_j,R_i$, initially zero, and add $x$ to $Z$. The weight difference
uses only that array. Fix all remaining ties by public local orders.
The answer on this channel is $\sum_{v\in V_{10}}\varepsilon_v+C_0+R_1$.
With the other parity one uses the corresponding fit at $00$ and
$C_0+R_0$. These are \cite[pp.~17--20, Algs.~1, 3]{lzdec}.

The initial $|Z|$ is at most $2t$ since each fit costs at most the
true local weight and each face occurs twice. The weaker $4t$ estimate
of \cite[Lem.~17, p.~24]{lzdec} also controls a decomposition via
the differences from the true restrictions. In the setting of Lemmas~18--19 and
Theorem~20 there (pp.~26--31), for $t\le T_{\rm LZ}$ every completed
sweep contracts $|Z|$ by the factor $\rho_\epsilon$ or better, and
the zero-mismatch answer succeeds. We give the constants directly to avoid relying on the printed Hamming-distance prefactor in Theorem~9 there. Same-tag arrays are disjoint, so
each substep serializes into legal half-gain steps. The continuation
argument applies to every resulting state. The maximization in a
substep matters for Lemma~18. Delete the global while and failure
tests and run the chosen number of sweeps. At zero the only possible
update is zero. Thus Theorem~\ref{thm:integer-sweep} applies with
$M=2$, $T_*=T_{\rm LZ}$, and $\rho=\rho_\epsilon$.

For completeness, for each measured tag decompose the difference between true restrictions and fits into lines. Summed over the two tags this costs at most $4t/(\kappa\Delta)$ lines. The resulting sum represents $Z_0$. All increments in any serialized prefix together cost at most $2|Z_0|/(\kappa\Delta)\le4t/(\kappa\Delta)$, by the half-gain condition. This remains true if one continues with steps of gain at least $(1-\epsilon)|x|$. Thus at every point the minimum line count is at most
\[
 \frac{8t}{\kappa\Delta}<\frac{d_r^2\kappa N}{512\Delta^2}
 \min\{\epsilon^3/16,\kappa\}.
\]
For $t=0$ the state is already zero. This bound also puts the active counts below the threshold of Theorem~12 there. One line in the chosen decomposition contributes to the activity test only at its two edge endpoints. Hence a strong continuation exists whenever needed, giving the contraction by Lemma~18. At zero mismatch the two candidate answers, from $10$ with $C_0+R_1$ and $01$ with $C_1+R_0$, coincide since their sum is zero. Adding the true error gives two line representations, one on each measured tag, proving silence. Their combined cost obeys the same bound because each increment appears once. This time the estimate bounds the \emph{codeword} norm of \cite[Sec.~3]{lzdec}. Lemma~8 there forces a stabilizer. This direct use of line norm avoids multiplying its lower bound by $\kappa\Delta/2$, which on its own gives a denominator $1024$ rather than the $256$ printed in Theorem~9.

\paragraph{Communication.}
With one grouped processor per measured corner and full local support,
one initial hop makes the current face data available at both measured
endpoints. Keep identical copies there, including both fits and all
counters. For a measured update the center computes the update and
sends it to the other endpoints in one hop. For an unmeasured update
the neighboring measured corners index the rows and columns of its
array. The face links join every row to every column. Each row
receives all the columns in one hop, and conversely. Both endpoints
therefore reconstruct the same update for each shared face, even
with coincident neighbors if ports are kept. This proves by induction
the copy invariant. Either incident processor can finalize without
a hop. In particular
\[
 (I,c_0,k_{\rm col},H_{\rm sw},J)_C=(1,1,4,4,0).
\]
For individual checks suppose the support-intersection graph
\emph{within} each measured block has diameter at most $D$.
Gather at one representative in $D$ hops. Every grouped hop can be
carried between representatives in $h=2D+1$ hops via two rows
containing the shared face. Deliver in $D$ hops to any incident
owner. This gives $(D+h,h,4,4h,D)$ on $C$.
For any schedule on $C$ the tuple on $T$ can be taken to be
$(2I,2c_0,k_{\rm col},2H_{\rm sw},2J+1)$ by routing through qubits.
A tensor basis whose factor rows pairwise intersect has $D\le1$.
Without a routing hypothesis a grouped hop need not be a row hop.

\paragraph{Independent residual certificate.}
Gu et al.\ \cite[Algs.~3--4, pp.~13--14, Thm.~4.20, pp.~31--33]{gu}
visit the four tags successively (we use the order above) and finalize from $01$ with $C_1+R_0$.
This second answer is also available at either endpoint.
Under their hypotheses, put $0<\xi<1/18$, using $\xi$ for their
$\delta$, and specialize to perfect syndrome. Their constants
(pp.~23, 27) give
\[
 A=48/(\kappa\Delta),\quad
 C_\xi=2^{-12}d_r^2\xi^3\kappa\Delta^{-2},\quad
 T_*=\left\lfloor\min\{C_\xi N,d_{\rm Q}/\Delta\}/A\right\rfloor .
\]
For $t\le T_*$ their input condition holds since $|e|_R\le t$.
For $k\ge1$ use the end-to-end part of
Theorem~\ref{thm:integer-sweep} with
$M=24/(5\kappa)$ and $\rho=1-(1-18\xi)/16$.
This is a worst-case guarantee. The virtual sequential continuation in
their proof consumes no communication in the implemented algorithm.

\paragraph{Limits of other direct imports.}
Gu--Pattison--Tang \cite[Alg.~1, Thms.~10, 12--13, pp.~7--8]{gpt}
find a strict decrease in a positive local cost sum in their small-error regime.
Dinur et al.\ \cite[Algs.~2--3, Lem.~4.4, Thms.~4.1--4.2, pp.~24--27]{dhlv}
use local syndrome decreases and a reduction between two decoders.
The stated linear work bounds and existence of an improving move
do not by themselves quantify a uniform fractional decrease per
parallel sweep. The quantum construction of \cite[Thm.~2, p.~40]{pk}
proves distance. The decoding discussion there is conjectural.
Leverrier and Z\'emor already give the expander lifted-product
reduction and note its parallel implementation~\cite[Sec.~7]{lzreduce}\cite[p.~7]{lzdec}.
Here we account for the individual measured rows, routing the
projected syndrome and delivering each output.

\paragraph{Comparison of schedules.}
The table counts one message traversal as one hop. These are sufficient implementation costs for deterministic choices, with padding and simultaneous messages. Local work is bounded for each substep at fixed degree. The entries for the two asymmetric complexes use the transfers proved in the following section.

\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccc l@{}}
\toprule
Procedure on $C$ & $I$ & $c_0$ & $k_{\rm col}$ & $H_{\rm sw}$ & $J$ & Progress measure\\
\midrule
Leverrier--Z\'emor, blocks &1&1&4&4&0& Mismatch\\
Gu et al., blocks &1&1&4&4&0& Final residual\\
Either, rows ($h=2D+1$) &$D+h$&$h$&4&$4h$&$D$& As above\\
DHLV transfer, $X$ &0&4&4&16&0& Face syndrome\\
DHLV transfer, $Z$ &12&10&4&40&2& Face mismatch\\
PK transfer, either &10&7&4&28&3& Projected mismatch\\
\bottomrule
\end{tabular*}
\end{center}
All guarantees here are adversarial. The check budget for $k$ sweeps is $I+kH_{\rm sw}+J$. Doubling it and adding one gives a Tanner implementation. None of the rows needs a global decision. The cited arguments for sequential rules and for PK existence supply no fractional decrease per sweep.

For scale, with $M=2$ and $\epsilon=1/12$ the simple mismatch test needs $2(31/32)^k(p+1)<1$. Even at the illustrative target $p+1=2$ this first holds at $k=44$, or $177$ grouped check hops. This is an arithmetic example of a sufficient test. The two-hop proof in Proposition~\ref{prop:bench} uses the geometry of disagreements instead of waiting for a mismatch estimate to fall below one.

\section{Two further square-complex presentations}\label{sec:native-audit}

We work over $\F$ on the labelled four-part complex above. The edge
graphs are simple, and each pair of different edges lies on at most
one common face. Let $H_A,H_B$ be full row rank binary matrices of
sizes $m_A\times\Delta,m_B\times\Delta$, with no zero columns, and
write $h_A(a),h_B(b)$ for their columns. Put
\[
 K_i=\ker H_i,\quad D_i=\operatorname{row} H_i,\quad
 d_i=d(K_i),\quad d'_i=d(D_i)\qquad(i=A,B).
\]
Use $d(\{0\})=\infty$. Write $p_i,q_i$ for the minimum column and row weights of $H_i$. In hop bounds
assume additionally that any two rows of the same $H_i$ have
intersecting supports. Every stated hop count uses individual binary
checks. For each complex set $H_X=\partial_1$ and
$H_Z=\partial_2^\top$. We give bounds on the two silent weights
$\mu_1,\mu_2$ for these matrices respectively. Apply
Proposition~\ref{prop:physical} to their minimum for the joint ceiling.

\subsection{Dinur--Hsieh--Lin--Vidick (DHLV)}\label{sec:dhlv-transfer}

Write $F$ for faces and $E_A,E_B$ for the edges changing the
respective labels. In \cite[Eq.~(6), pp.~12--14]{dhlv} the complex is
\[
 \F^F\xrightarrow{\partial_2}
 (\F^{m_A})^{E_B}\oplus(\F^{m_B})^{E_A}
 \xrightarrow{\partial_1}(\F^{m_A\times m_B})^V .
\]
Qubits are the coordinates of edge blocks. The face map at a $B$ edge
is $H_A$ applied to the incident face vector, and at an $A$ edge it
is $H_B$. Denote these edge matrices by $H_e$. At a vertex, putting
$x_b,x_a$ for incident edge blocks,
\[
 (\partial_1x)_v=\sum_b x_b h_B(b)^\top+\sum_a h_A(a)x_a^\top .
\]
Each corner of a face contributes the same outer product twice.
For $\partial_2^\top$ the syndrome at a face is the sum there of
the four incident lines $H_e^\top x_e$.

\begin{prop}[DHLV physical bounds]\label{prop:dhlvphys}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Put $s_i=\min_{u\ne0}(|u|+|H_i u|)$. Then
\[
 \max\{4,\min(s_A,s_B)\}\le\mu_1\le2(p_A+p_B),\qquad
 1+\min(d'_A,d'_B)\le\mu_2\le q_A+q_B .
\]
\end{prop}
\begin{proof}
At a vertex of a silent chain write $X$ for the matrix of columns
$x_b$ and $Y$ for the matrix of rows $x_a^\top$. If $XH_B^\top=0$,
any nonzero row of $X$ or column of $Y$ costs at least the
corresponding kernel distance. Otherwise choose a nonzero column
of $XH_B^\top=H_A Y$. It is $H_Au$ for a column $u$ of $Y$.
Its weight is at most $|X|$, giving the bound $s_A$.
Every active vertex has at least two active edges, so the support
contains a cycle of length at least four. For a silent cochain a
nonzero edge line must be canceled at each of its occupied faces
by distinct other edges. For the upper bounds use one face and one
vertex coordinate, respectively, minimizing the indicated weights.
\end{proof}

\paragraph{What expansion is available?}
DHLV count occupied geometric objects in Section~3.2.
For a cochain locally minimal under \emph{any} one vertex block,
their Theorem~3.4, p.~15, gives
\[
 |\partial_2^\top x|\ge a\|x\|_E-b\|x\|_E^2/|V_{00}|,\qquad
 a=\frac{d_1d_2-\lambda d_2-8\lambda\Delta}{4d_2+8\Delta},
 \quad b=\frac{\Delta d_2/2+2\Delta}{4d_2+8\Delta}.
\]
Here $d_1,d_2$ denote their dual distance and robustness parameters.
For $a>0$ and $\|x\|_E\le a|V_{00}|/(2b)$ this controls bit weight
with factor $a/(2\max_i m_i)$. A single-bit local minimum need
not minimize over a block. On the chain side Theorem~3.8 (p.~17)
with Corollary~3.10 (p.~23) for the dual factors controls weight
\emph{after} adding a boundary, under the stated expansion
hypotheses. The distinction from local minimality is explicit after
Definition~2.15 (p.~11).

\begin{lem}[Starting from a sum of lines]\label{lem:line-start}\hspace{.2em}\status{Contraction-based}\par\nobreak\noindent
Assume the mismatch hypotheses of Section~\ref{sec:lz-audit}
for $(U,W)$. Let $y$ be a face array expressible as a sum of at most
$u$ edge lines in this pair. Write
$B_*=2^{-12}d_r^2\epsilon^3\kappa |V_{00}|$.
If $u+2|y|/(\kappa\Delta)\le B_*$, the four-color procedure starting
at $y$ contracts its weight by $\rho_\epsilon$ per sweep.
The cumulative number of lines used, counting repetitions, is at
most $2|y|/(\kappa\Delta)$.
\end{lem}
\begin{proof}
Every chosen $x$ decreases weight by at least $|x|/2$, and costs
at most $|x|/(\kappa\Delta)$ lines. The same accounting holds after
serializing any prefix and continuing with steps of gain at least
$(1-\epsilon)|x|$. Thus the minimum line count never exceeds $B_*$.
Each line contributes to the activity test $(C_j+R_i)|_{Q(v)}$ only at its edge endpoints, at most one per tag. Thus this also
bounds all four active vertex counts. Theorem~12 of \cite[p.~20]{lzdec}
supplies the next strong step whenever nonzero. This proves the
continuation hypothesis of Lemma~18 there, as required.
\end{proof}

\begin{thm}[DHLV schedules]\label{thm:dhlv-schedule}\hspace{.2em}\status{Contraction-based}\par\nobreak\noindent
Use the mismatch hypotheses for both $(D_A,D_B)$ and $(K_A,K_B)$.
Take the common smaller expansion and distance parameters.
Theorem~\ref{thm:integer-sweep} applies with $\rho=\rho_\epsilon$.
For the $\partial_2^\top$ channel take $M=\Delta$ and any integral
cap $t=T_*\le n$ satisfying
\[
 (1+2/\kappa)t\le B_*,\qquad
 (1+2\Delta/\kappa)t<d_{\rm Q}.
\]
For $\partial_1$ take $M=2\Delta$ and a cap satisfying
\[
 (4\Delta+2+4/\kappa)t\le B_*,\qquad
 [3+8\Delta^2(2+4/\kappa)]t<d_{\rm Q}.
\]
Valid $(I,c_0,k_{\rm col},H_{\rm sw},J)_C$ are respectively
$(0,4,4,16,0)$ and $(12,10,4,40,2)$ for every incident assignment.
\end{thm}
\begin{proof}
For $\partial_2^\top$ use $y=\partial_2^\top x$ directly, a sum
of at most $t$ lines in $(D_A,D_B)$ of total weight at most
$\Delta t$. Apply Lemma~\ref{lem:line-start}. Always take as
correction the coefficient vectors of the accumulated lines under
$H_e^\top$. At zero this has weight at most $2\Delta t/\kappa$ and the right
syndrome, proving equivalence by distance. Two faces at a common
edge can communicate in at most two hops. Indeed their labels are
covered by rows of $H_e$, which intersect at an intermediate label.
The corresponding face checks share an edge qubit on each hop.
Changing the two labels in turn makes the diameter of a corner
array at most four. Each face can reproduce every update affecting
it and keep the incident line coefficients. Every incident owner
of a qubit sees the full line whenever that edge is updated.

For $\partial_1$ we adapt the local guesses of
\cite[Sec.~4.2, Eqs.~(30)--(41)]{dhlv}. At each vertex choose a
minimum bit-weight fit $s_{ve}$ on its incident edges, so that
$\sum_{v,e}|s_{ve}|\le2t$. For $e=vw$ choose deterministically a
line $l_e$ with $H_e l_e=s_{ve}+s_{we}$, taking zero at zero.
Put $y_f=\sum_{e\subset f}l_e(f)$. There are at most $2t$ nonzero
$l_e$ and $|y|\le2\Delta t$.

To justify the input to the mismatch algorithm, at each vertex there
exists a face array $P_v$ on its star with
$H_e P_v[e]=s_{ve}+x_e$, where brackets restrict to the indicated
line. Indeed the two prescribed arrays $X,Y$ satisfy
$XH_B^\top=H_A Y$. Solve $H_A P=X$ first. The columns of
$Y+PH_B^\top$ lie in $\ker H_A$, so adding
$(Y+PH_B^\top)R_B^\top$ to $P$, for $H_BR_B=1$, enforces both
equations. Take $P_v=0$ whenever the prescriptions vanish.
There are at most $2t$ vertices incident to the true error, and the
fits elsewhere are zero. Thus
$l_e+P_v[e]+P_w[e]$ give at most $(2+4\Delta)t$ nonzero lines
in the kernel pair with sum $y$, since every corner contribution
occurs twice. These witness arrays are used only in the proof.

After the prescribed sweeps let $z_e$ denote the accumulated kernel lines, at most
$4t/\kappa$ of them nonzero. At zero mismatch the values $l_e+z_e$ on each face sum
to zero around its boundary. Integrate them to corner bits $W_v(f)$
by fixing the $00$ bit to zero and summing on a fixed spanning tree of the face, whether or not the mismatch has cleared. For each output bit take the endpoint $v$ of its owner. Output
\[
 \widehat x_e=s_{ve}+H_e W_v[e].
\]
At zero mismatch both endpoints agree, and the vertex syndrome is unchanged because
each local face contribution cancels twice. At most
$\Delta(2+4/\kappa)t$ faces have nonzero edge data. Each affects at
most four corner bits, each of which contributes at most $2\Delta$
bits on two edges. Thus $|\widehat x|\le 2t+8\Delta^2(2+4/\kappa)t$.
The distance hypothesis with this bit bound ensures equivalence.

Within a vertex any two scalar checks are at distance at most two
by changing one matrix index at a time using intersecting rows.
Along an edge its endpoints share some measured qubit, so designated
representatives communicate in at most five hops. After two hops
of gathering, two edge steps (ten hops) give each representative the
fits at every corner of its incident faces. It can compute $l_e,y_f$
there. In each color the updating corner distributes its increments
to all corners of each affected face within ten hops. All four
therefore know the final data for face integration. A final two
hops suffice for any incident owner.
\end{proof}

\subsection{Panteleev--Kalachev (PK)}\label{sec:pk-transfer}

For the binary lifted product of a Tanner map and a transposed Tanner
map, the native complex is \cite[Sec.~2.3, Fig.~3, p.~25]{pk}
\[
 (\F^{m_B})^{E_A}\xrightarrow{\partial_2}
 \F^F\oplus(\F^{m_A\times m_B})^V
 \xrightarrow{\partial_1}(\F^{m_A})^{E_B}.
\]
Here we specialize to the four-part group lift of
\cite[Sec.~7, pp.~36--40]{lzreduce}. Write $P$ for the face bits
and $U_v$ for the vertex bits. At a $B$ edge $e=vw$ of label $b$,
\[
 (\partial_1(P,U))_e=H_A P[e]+(U_v+U_w)h_B(b).
\]
An $A$ edge of label $a$ with coefficient $z\in\F^{m_B}$ adds
$H_B^\top z$ on its incident faces and $h_A(a)z^\top$ at both
endpoints under $\partial_2$. The two terms cancel at each adjacent
$B$ edge. The transposed channel exchanges $A,B$ and transposes
vertex matrices. In particular the vertex qubits cannot be omitted
when counting length or computing the physical ceiling.

\begin{prop}[PK physical bounds]\label{prop:pkphys}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
One has
\[
 \min(d_A,1+d'_B)\le\mu_1\le q_B+2p_A,\qquad
 \min(d_B,1+d'_A)\le\mu_2\le q_A+2p_B .
\]
\end{prop}
\begin{proof}
If $U=0$, a nonzero restriction to a $B$ edge costs at least $d_A$.
At a nonzero vertex $U_vH_B$ has at least $d'_B$ nonzero columns.
For each such $b$ the opposite endpoint must be active or a face
at that edge must be occupied. The other endpoints are distinct
and these incident face sets are disjoint. Add the vertex itself.
For the upper bound take a unit edge coefficient with the minimizing
row and column. Exchange the factors for the second inequality.
\end{proof}

\paragraph{Which distance statement?}
Proposition~1 and Theorem~2 of \cite[pp.~38--40]{pk} use large
locally minimal distance in block weight for \emph{cycles} in both
complexes. In Lemma~1 (p.~21) the consequence at this index concerns
the boundary of a degree-two input. A linear lower bound on the
syndrome of every small locally minimal degree-one input is a
different estimate. We do not infer it from those results.

\begin{thm}[PK transfer with binary routing]\label{thm:pk-schedule}\hspace{.2em}\status{Contraction-based}\par\nobreak\noindent
For $\partial_1$ assume the quantum Tanner hypotheses of
Section~\ref{sec:lz-audit} for $(K_A,D_B)$. Then
Theorem~\ref{thm:integer-sweep} applies with
\[
 M=2(1+\Delta^2),\quad \rho=\rho_\epsilon,\quad
 T_*=\left\lfloor T_{\rm LZ}/(1+\Delta^2)\right\rfloor,\quad
 (I,c_0,k_{\rm col},H_{\rm sw},J)_C=(10,7,4,28,3).
\]
The same holds for $\partial_2^\top$ with the factors exchanged.
\end{thm}
\begin{proof}
We give the projection and lifting argument of
\cite[Lem.~28, Thm.~29]{lzreduce} in incidence coordinates, with
the four-color schedule inserted. For analysis only, remove all
odd vertex errors by adding boundaries. At an odd vertex the
incident $A$ edges realize every matrix because $H_A$ has full row
rank. Using a fixed right inverse requires at most $\Delta$ coefficient
bits per removed bit. Each such bit toggles at most $\Delta$ faces
and each edge has just one odd endpoint. Call the resulting face
error $P'$. Then $|P'|\le(1+\Delta^2)t$. The syndrome is identical.

Arrange the measured $B$ edge blocks around each even vertex as columns
of $S_v$. Let $G_B$ have rows a basis of $K_B$. We obtain
\[
 S_v=H_A P'_v+U'_v H_B,\qquad
 S_vG_B^\top=H_A P'_v G_B^\top .
\]
The right hand side is precisely the measured tensor syndrome for
the face problem with checks $D_A\otimes K_B$ at even vertices.
Its mismatch uses $(K_A,D_B)$. Run the decoder with swapped parity,
obtaining $\widehat P$. Set odd outputs to zero and even outputs to
$\widehat U_v=(S_v+H_A\widehat P_v)R_B$ where $H_BR_B=1$.
On success $\widehat P+P'$ is a sum of odd-corner tensors in
$K_A\otimes D_B$. Each such tensor has the form $YH_B$ with
$H_A Y=0$. Lift it using rows of $Y$ as transposed $A$ edge
coefficients at that corner. This introduces no odd vertex bits.
The new even vertex bits are uniquely determined by the unchanged
syndrome and the face bits, exactly as in the output formula.
Thus the result is equivalent in the original complex.

Within a measured $B$ edge block the different rows share face
qubits by intersection of $H_A$ rows. For a fixed row index,
any two $B$ edges at a vertex communicate in at most two hops via
vertex qubits, using intersecting $H_B$ rows covering their labels.
Hence the entire star at an even vertex has diameter at most three.
Gather there at a designated check in three hops. The two even
corners of a face have incident $B$ edge rows sharing that face
because its $H_A$ column is nonzero. A grouped quantum Tanner hop
therefore costs at most seven. One such hop initializes, four per
sweep update, and a final three native hops deliver the outputs.
Indeed every possible owner of a face lies on one of these two
stars, and an even vertex bit is owned in its own star.
\end{proof}

\paragraph{Simultaneous hypotheses.}
These are sufficient conditions on specific presentations. Any noninteger dimensions below are rounded subject to the stated exact sum or equality constraint. For
example, take fixed large admissible $\Delta$ and the expanding
four-part lifts used for the mismatch theorem. For DHLV take
$m_A+m_B=\Delta$ with $m_A/\Delta$ near $1/4$. For PK take
$m_A=m_B$ near $\Delta/4$. Counting qubits minus measured rows
gives respectively the dimension lower bounds
\[
 |V_{00}|\,[2\Delta(m_A+m_B)-\Delta^2-4m_A m_B],\qquad
 |V_{00}|\,[\Delta^2+4m_A m_B-2\Delta(m_A+m_B)] .
\]
Both are positive linear bounds. Independent fair binary matrices
of these shapes have full row rank, no zero columns and pairwise
intersecting rows with probability tending to one. For example the
failure probabilities for one matrix of height $m$ are at most
$2^{m-\Delta}$, $\Delta2^{-m}$ and $\binom m2(3/4)^\Delta$.
The same rank model yields uniform row codes conditional on full
rank. Linear primal and dual distances follow by a union bound on
small words, and simultaneous product expansion by
\cite[Thm.~1]{kp} applied separately to each required pair with a union bound. This statement accommodates rounding the dimensions. Product expansion gives robustness $d_2=\kappa\Delta$ in the normalization of \cite[Def.~2.8]{dhlv}. For DHLV the argument in Section~\ref{sec:ram-growth} for clearing lines
at zero also works here. In its intersection count use the trivial
cap of $\Delta$ per shared edge, replace $.106$ by the fixed relative
distance $d$, take $h=d/4$, and use $w\ge\kappa u$. Choose $\mu$
small enough and then $\Delta$ large enough that $\ell<\beta\kappa/2$,
$B>0$ and the analogue of~\eqref{eq:test4} holds with
$F=\beta\kappa h/2$. This gives linear distance. For PK the transfer itself proves linear distance,
since a linear guaranteed logical radius implies it.
Thus with these fixed parameters both presentations have a
degree-dependent physical ceiling and an exponential radius
guarantee up to a positive linear cap. No claim of a uniform
constant in growing $\Delta$ or of these schedules for arbitrary
lifted products is needed.

For these choices the joint physical ceilings can be taken to be
$\Theta(\Delta)$ as the admissible degree increases. Indeed for a
fair random $m_i$-row matrix and nonzero $u$, $H_i u$ is uniform.
Counting pairs $(u,H_i u)$ bounds the probability of
$s_i\le\eta\Delta$ by
$2^{-m_i}\sum_{j\le\eta\Delta}\binom{\Delta+m_i}{j}$, which vanishes
for small fixed $\eta>0$ since $m_i/\Delta$ stays bounded below.
Apply Propositions~\ref{prop:dhlvphys} and~\ref{prop:pkphys}.
The basis choice matters. In the edge and vertex qubit blocks a
basis change can change physical bit weights. In a measured tensor
block it can change the support-intersection diameter even when the
check span is fixed. The random choices above supply intersecting rows in the native lists. Pairwise intersecting columns also hold with high probability since the failure probability is at most $\binom{\Delta}{2}(3/4)^{m_i}$ per matrix. For the auxiliary quantum Tanner decoder
one may also choose intersecting factor bases, since a uniform basis
of a uniform subspace has the full-rank random matrix law. This last
choice is unnecessary when that decoder is simulated by grouped data.

\section{Local gluing and good families with scalar checks}\label{sec:edge}
Here labels agree at the ends of an edge and on parallel sides of a square. We use the boundary formula of Section~\ref{sec:dhlv-transfer}.

\subsection{An exact first gain with systematic columns}
\begin{thm}\label{thm:systematic}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Suppose both matrices have full row rank, distinct nonzero columns and an identity submatrix of full row rank. In the $Z$ error channel measure the entire tensor block at each vertex. Then
\[
 \mu_1=4,\qquad P_\infty=1,\qquad \tau_C(o)=1,\qquad\tau_T=3
\]
for the first logical gain and every incident assignment, provided $d_{\rm log}>4$. We assume a simple bipartite edge graph and a labelled square through each pair of incident perpendicular directions.
\end{thm}
\begin{proof}
A face with two unit labels attains the lower bound four in Proposition~\ref{prop:dhlvphys}. Its four site columns at their endpoints are the same elementary matrix.

Let a disagreement on at most four bits touch a vertex $v$ and be silent there and at all neighbors. At least two active edges touch $v$, since one edge block injects at a vertex. At each occupied neighbor at least one further edge must occur. These extra edges are distinct by bipartiteness. Thus there are two initial and two further edges, all with single bits. Cancellation at $v$ forces perpendicular edges with unit labels. Two distinct labels in one direction cannot give equal nonzero columns. At each neighbor the only possible continuation is the perpendicular edge with the specified unit label, by uniqueness of the column. The four bits are precisely the face stabilizer. A minimum fit to the one-hop data with common lexicographic ties agrees at the owner with a global minimum fit. Otherwise swapping the four differing bits improves one of the fits without changing either syndrome constraint. The global fit succeeds by distance.

For the obstruction, all even subsets of the four corners occur as syndromes in the single matrix entry by placing at most two errors around that face. In Tanner time one or two, each edge can read just its endpoints. Normalize the zero answer to zero by adding a fixed stabilizer. Aggregate the output on each edge into its contribution to the selected matrix entry, the same bit at both ends. An exterior vertex sees at most two varying neighbors by bipartiteness. Their bits vary independently, so the parity equation there forces each incident contribution to vanish identically. At each corner its own and its two neighbors' bits also vary freely. Its output parity must equal its own bit, so each of the two contributions is independent of the other endpoint's input. Applying this at both ends makes both contributions constant, a contradiction. Use Theorem~\ref{thm:conversion} to conclude.
\end{proof}

Invertible row changes to systematic form preserve the kernels and row codes. They act by invertible coordinate changes on each edge block of the chain complex, with inverse transpose on the other Pauli component. At fixed degree these changes distort distance by at most the maximum block width. Thus they preserve goodness. This example and the dense choice of Section~\ref{sec:native-audit} have the same four classical distances and different $P_\infty(Z)$. A formula using those distances alone cannot recover the bit threshold.

\subsection{An exact physical minimum in the face measurement channel}
Write $N_0=|V_{00}|$, $d'=\min(d'_A,d'_B)$. Assume the quoted cochain estimate through occupied edge weight $2\Delta$. Suppose each directional bipartite adjacency between consecutive tags has second singular value at most $\lambda$. Assume $d'\ge2$ and
\[
 a>0,\qquad 2\Delta<aN_0/b,\qquad
 2d'-2\lambda-2\Delta^2/N_0\ge 2\Delta/d',
\]
where $a,b$ are the cochain estimate constants of Section~\ref{sec:dhlv-transfer}. These hold for large degree when $d^\prime,d_1,d_2=\Omega(\Delta)$ and $\lambda=O(\sqrt\Delta)$, followed by sufficiently large $N_0$.
\begin{prop}\label{prop:xmin}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
The $X$ channel has
\[
 \mu_2=\min_{0\ne T\in\F^{m_A\times m_B}}
       \big(|H_A^\top T|+|T H_B|\big)=:w_V .
\]
Here weight counts individual matrix entries.
\end{prop}
\begin{proof}
One vertex produces the stated word injectively, and $w_V\le2\Delta$ by a unit entry. Take a minimum silent word. By the cochain estimate it reduces to zero by adding vertex blocks, each strictly decreasing the number of occupied edges. Otherwise its nonzero terminal form is locally minimal and has positive syndrome. Thus the word is a sum of contributions from $k\le 2\Delta$ distinct vertices carrying nonzero matrices. Each contributes on at least $d'$ edges of each direction. Only internally paired incidences can cancel. In one direction internal incidences number at most $\lambda k+\Delta k^2/(2N_0)$. Indeed for parts of sizes $u,v$ twice the internal edge count is at most $2\Delta uv/N_0+2\lambda\sqrt{uv}$ by decomposing indicators along the constants. Sum over the two pairs of tags. The bit weight is at least $k(2d'-2\lambda-2\Delta^2/N_0)$, giving $k\le d'$.

Discard every contribution on internally paired edges. At most $k-1$ positions are lost from any one nonzero row or column word of length $\Delta$, originally of weight at least $d'$. Surviving bits are on unshared edges. Their total is at least $k(1-(k-1)/d')w_V\ge w_V$.
\end{proof}

\subsection{A quadratic guarantee without contraction}
A product chart of depth two embeds the labelled box of depths two from two $\Delta$-regular trees at each vertex, with its squares. Put $\ell=1$ if every two columns of each $H_i$ intersect, or $\ell=2$ if we assume only pairwise intersection of rows, with nonzero columns as before.
\begin{thm}\label{thm:fan}\hspace{.2em}\status{Chart-based}\par\nobreak\noindent
Assume these charts and product expansion $\kappa$ for $(D_A,D_B)$. For integral $t\ge0$ with $h=2t/(\kappa\Delta)$, suppose
\[
 3h<d',\qquad (d'-2h)(d'-1)>2t .
\]
Then $L^C_{2\ell}(o),L^T_{4\ell+1}\ge t$ for $X$ errors. In particular, at fixed positive relative distance and expansion, intersecting columns give $L^C_2=\Theta(\Delta^2)$ and $L^C_1=O(\Delta)$ for positive dimension. For large degree the first gain then lies in $\{1,2\}$ on $C$ and $\{1,3,5\}$ on $T$.
\end{thm}
\begin{proof}
Two faces through one edge are at check distance at most $\ell$, by the intersection argument in Theorem~\ref{thm:dhlv-schedule}. For an edge $e=uv$ a processor incident to one of its bits starts at a face through $e$. It learns all faces through $e$ and all faces sharing any edge with those faces. Call this set $F_e$. It contains the full face stars at $u,v$.

For a discrepancy $J$ of at most $2t$ bits silent on the face star at $u$, sum the lines contributed by its incident edges. The resulting array has weight at most $2t$, since each nonincident edge occurs on at most one of these faces by the chart. Decompose this array using at most $h$ nonzero lines. The sum of the two column contributions (original plus new) equals the corresponding sum of the row contributions, hence lies in $D_A\otimes D_B$. By full rank it has unique coefficients $T_u(J)$. Adding that vertex stabilizer leaves at most $h$ active incident edges. Choices are unique at the coefficient level, since a nonzero vertex matrix occupies at least $d'$ edges and two sparse remainders occupy at most $2h$. Moreover for three such discrepancies summing to zero, the three matrices sum to zero by the same argument with $3h$.

Suppose $J$ is silent throughout $F_e$. Add both endpoint stabilizers just obtained. If $e$ remains active, its nonzero line needs cancellation on at least $d'$ faces. At most $2h$ cancellations can involve transverse edges at $u,v$. Thus at least $d'-2h$ parallel edges opposite $e$ are active. Each needs at least $d'-1$ further cancellations away from its face with $e$. These require distinct original edges outside the two endpoint stars. Indeed with $e$ horizontal, the opposite edges are copies at distinct first children in the vertical tree. The further faces use disjoint forward vertical branches, and in each branch the three other edges are distinct and untouched by the vertex changes. This contradicts the budget. Hence the two stabilizers agree with $J$ on $e$.

Fix deterministic fits of weight at most $t$ to $F_e$ and each vertex star, denoted $f_e,f_u,f_v$. Every owner on $e$ knows these three. Start with the block of $f_e$ at $e$ and add there the contributions of $T_u(f_e+f_u)$ and $T_v(f_e+f_v)$. For true error $x$, apply the preceding cancellation to $J=x+f_e$. The three-term identity at each endpoint shows the output differs from $x$ by exactly the single global sum of vertex stabilizers with coefficients $T_u(x+f_u)$ over all vertices. This also proves correctness if a block is split among owners.

For instance take $d'\ge\delta\Delta$ and $t=\lfloor\min(\kappa\delta/16,\delta^2/16)\Delta^2\rfloor$ for $\delta\Delta\ge2$. A face has at most $4(\Delta-1)$ neighbors. Counting checks at distances one and two in Theorem~\ref{thm:cone-rank} supplies the upper orders. The physical ceiling is at most $\Delta-1$ by Proposition~\ref{prop:dhlvphys}.
\end{proof}

\subsection{What the lift and the presentation determine}
In the left--right model let $u,v$ be endpoint multipliers of two paths in the two factor trees with the required endpoint parities. The image of the pair from $g$ is $ugv$. Collision with $(u',v')$ is exactly
\[
 (u')^{-1}u=g v'v^{-1}g^{-1}.
\]
Testing all reduced paths of depths at most $R$, excluding identical pairs, tests the vertex chart. With distinct generator images and the prescribed labelled incidence maps this embeds the induced tree-box cells as well. A prescription involving extra incidences should be tested one layer farther. The test involves conjugacy even when neither factor has short relations. In an abelian group equality loses the conjugation, and four distinct labels $a,b,c,d$ in one direction give equal reduced length-four products $ab^{-1}cd^{-1}$ and $cd^{-1}ab^{-1}$. In a nonabelian group identical lists still allow diagonal collisions, for example by using the same two-step multiplier on either axis at the identity with compatible label order. Distinct nonidentity products in one direction alone therefore give no mixed chart. The native schedules use line incidence and expansion without assuming these mixed charts. For fixed directions the criterion concerns the chosen covering labels, not a property of the quantum parameters.

\paragraph{An exact formula for specified check lists.}
For every measured matrix in the four architectures, let $W$ bound the weight of one nonzero same-type stabilizer. For a qubit $i$ let $\mathcal A_i(k)$ consist of all connected $k$-sets of sites containing $i$ in the graph of shared measured rows. Then
\[
 \mu=\min\{\,k\le W:\ \exists i,\ A\in\mathcal A_i(k),\
                         \textstyle\sum_{u\in A}H_{:,u}=0\,\}.
\]
Indeed each component of a silent word is silent. This is a finite local-pattern formula with a size bound independent of length for bounded degrees. It uses the actual columns, including their binary bases. No logical-distance theorem is needed. It also applies when a smaller stabilizer is hidden in a sum of generators.

For specified lists, compute $p=b(\mu)$ and take the first round at which the policy system~\eqref{eq:policy} at $t=p+1$ is consistent. This is exact, provided $p<n$. The search ends by $2p+1$ on $C$ or $4p+3$ on $T$ if $L_\infty>p$. The lower and upper bounds in this paper describe what can be asserted across subfamilies without this finite global calculation. In particular neither a choice of the four classical distances nor the name of a construction specifies the requested bit-level onset. The systematic example gives a different central threshold even with the same local row spaces. We do not have a unique first round for all growing DHLV or PK presentations.

\paragraph{Fixed-degree growth.}
For each fixed tuple $(I,c_0,k_{\rm col},H_{\rm sw},J)$ above, put $\omega=\rho^{-1}>1$ with the corresponding contraction factor. With input cap $T_*$ the logical radius is at least
$\min\{T_*,\lceil\omega^{\lfloor(r-I-J)/H_{\rm sw}\rfloor}/M\rceil-1\}$ for $r\ge I+J$ (at least one sweep for the single-shot residual estimate). In the liftable PK and DHLV regimes all these caps can be taken linear in blocklength with degree fixed. Together with Theorem~\ref{thm:cone-rank} this gives exponential growth for growing $r$ up to a positive constant times $\log n$, in either graph. At fixed $r$ a constant number of bounded local updates suffices. The total work per processor of these schedules grows with the number of sweeps. With bounded fan-in even inspecting a growing input support is a separate cost from communication.

\subsection{Equal degrees and injective charts at every root}\label{sec:arithmetic}
\paragraph{What non-conjugacy guarantees.}
Dinur, Evra, Livne, Lubotzky and Mozes (DELLM) impose total
no-conjugacy (TNC), $g^{-1}ag\ne b$ for every $a\in A$, $b\in B$
and $g\in G$. For their untagged complex this gives four different
vertices on each square and distinct incident squares indexed by
$A\times B$~\cite[Def.~3.6, Claim~3.7]{DELLM}. A different question is
whether two such squares can have the same opposite vertex. Mostad,
Rosnes and Lin~\cite[Def.~9]{MRL} call injectivity of
$(a,b)\mapsto agb$ for every $g$ the \emph{2-TNC} condition. For
inverse-closed lists without repetitions, this is exactly injectivity
on the vertices of our depth-one box. The four tags distinguish the
root, the two sets of neighbours and the opposite corners.

\paragraph{A maximal collision with two Ramanujan sides.}
In even characteristic DELLM~\cite[Sec.~6.1]{DELLM} pair
Morgenstern involutions $b_j$ with products of two generators.
Already $(b_0b_j)b_j=b_0$ for $j\ne0$. Their equal-degree example
for \emph{odd} $q$ uses the Lubotzky--Samuels--Vishne construction and a second torus
orbit~\cite[Secs.~6.2--6.3, Claims~6.5--6.7]{DELLM}.
Both sides are Ramanujan of degree $q+1$ before any thinning.
In their notation the lists are $a_u=ubu^{-1}$ and
$c_u=u(\alpha b)u^{-1}=\alpha a_u$ for $u$ in the same torus as
$\alpha$. Projectively $\alpha^2=c_u^2=1$, whereas $a_u$ has
order greater than two. The orders give TNC, yet
\[
                  a_uc_u=\alpha^{-1}c_u^2=\alpha .
\]
At the identity all $q+1$ matched squares share one opposite
corner, even with tag $11$. This is the largest possible fibre
since fixing $a$ determines $b$ for a given image. The collision
follows from their formulas and is consistent with their
distinct-square conclusion.

\paragraph{From one square to two trees.}
We use the two places of Rungtanapirom, Stix and
Vdovina~\cite[Sec.~2.5]{RSV} with the left--right labelling of
Larsen and Vdovina~\cite[Sec.~12.6]{LV26}. Their short-word
argument for the direct lattice quotient~\cite[Thm.~12.7]{LV26}
preserves the local factorization tables. Here the variable root
$g$ requires comparing words up to conjugacy. Jordan and
Livn\'e~\cite[Prop.~4.5]{JL} use trace valuations to bound girth
in arithmetic cubical quotients. Fujiwara~\cite[Lem.~1.4, Sec.~4]{Fuji}
separates finite sets from two surface groups by squared traces.
For our fixed lists the two poles yield an explicit bound on the
sum of the two word lengths. The step from a congruence to a
polynomial identity also occurs in the diameter lower bound of
Sardari and Zargar~\cite[Thm.~1.6, Sec.~2]{SZ20} for a single
Morgenstern graph.

\begin{lem}[Equal-degree sides and uniform product charts]\label{lem:ffcharts}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Let $q\ge3$ be a prime power, $\tau,\sigma$ distinct in
$\mathbb F_q^\times$, and $m\ge4$ even. Put $E=\mathbb F_{q^m}$
and $D_\rho(t)=1-t/\rho$. There exists $\theta\in E$ of degree
$m$ over $\mathbb F_q$ for which $D_\tau(\theta)$ and
$D_\sigma(\theta)$ are nonzero squares. For every such $\theta$,
the lists below on $G=\mathrm{PSL}_2(E)$ have degree $\Delta=q+1$
and mean-zero adjacency norm between fixed tags at most $2\sqrt q$ in each direction.
Reduced words of lengths $2u,2v$ on the two sides cannot be
projectively conjugate for $u+v<m$ unless both are empty.
At every root the four-part left--right complex therefore has
injective vertex boxes of depths $(s_A,s_B)$ for $s_A+s_B<m$,
and injective incidence boxes of depths $(R_A,R_B)$ for
$R_A+R_B+2<m$, including all incident sides, squares and corners.
\end{lem}
\begin{proof}
\emph{Choosing the level.}
In characteristic two every full-degree element works. For odd $q$
write $Q=q^m$ and let $\chi$ be the quadratic character on $E$,
extended by zero. Every nonzero base-field element is a square
in $E$. Summing
$(1+\chi(D_\tau(z)))(1+\chi(D_\sigma(z)))$ over $E$ gives $Q-1$.
Indeed the linear sums vanish, and for $z\ne\sigma$ the product
character equals $\chi((z-\tau)/(z-\sigma))$, whose argument runs
once through $E\setminus\{1\}$. The two excluded points $\tau,\sigma$
each contribute two to the original sum. Thus $(Q-5)/4$ choices
have both values nonzero squares. At most
$\sum_{i=1}^{m/2}q^i<3\sqrt Q/2<(Q-5)/4$ lie in proper subfields
over $\mathbb F_q$, since $\sqrt Q\ge9$. This uniform even-degree
threshold is sharp for existence. At $q=3,m=2$ the sole choice is zero.

Let $P$ be the minimal polynomial of $\theta$. Write a bar for
$q$-Frobenius on $\mathbb F_{q^2}\subset E$, fixing the indeterminate $t$.
For $\rho\in\{\tau,\sigma\}$ use the projective classes at $t=\theta$ of
\[
 U_\alpha(t)=\begin{pmatrix}1&t\alpha\\ \bar\alpha&1\end{pmatrix},
 \qquad \alpha\in\mathbb F_{q^2}^\times,\qquad
 \alpha\bar\alpha=\rho^{-1}.
\]
The norm map gives $q+1$ distinct classes per list. We have
$\det U_\alpha=D_\rho$ and $U_\alpha U_{-\alpha}=D_\rho I$.

\paragraph{Each side is a Morgenstern graph.}
Choose $c\in\mathbb F_{q^2}^\times$ with $c\bar c=-\rho$ and
put $\beta=c\alpha$. Then $\beta\bar\beta=-1$. With
$x=1-\theta/\rho$ for odd $q$ and $x=-\theta/\rho$ for even $q$,
Morgenstern's matrices~\cite[TR-91-11, Thms.~4.13(a), 5.13]{Mor94}
and a change of basis are
\[
 M_\beta=\begin{pmatrix}1&\bar\beta\\ -(\theta/\rho)\beta&1\end{pmatrix},
 \qquad C_\rho=\begin{pmatrix}0&\bar c\\1&0\end{pmatrix},
 \qquad C_\rho M_\beta=U_\alpha(\theta)C_\rho .
\]
Indeed the lower left coefficient of $\beta$ is $x-1$ in (16)
and $x$ in (22) of that report. In the latter take
$\beta=\gamma+\delta(i+1)$ with $\bar i=i+1$.
In both cases $x$ has degree $m$. For odd $q$, its monic
minimal polynomial is $g_\rho(X)=(-\rho)^{-m}P(\rho(1-X))$.
Here $x=D_\rho(\theta)$ is a nonzero square. Thus the odd case
uses the $\mathrm{PSL}$ branch of (16). Conjugation preserves
$\mathrm{PSL}_2(E)$, since it preserves the determinant square class.
The spectral estimate, generation and exclusion of bipartiteness
in~\cite[TR-91-11, Thm.~4.11, Lem.~4.12, Thm.~4.13(a)
and Sec.~5, results 5.11--5.13]{Mor94} give the bound on
$\ell^2_0(G)$ for each side. On the four tags we center on each
tag separately, since globally mean-zero functions constant on
tags can retain the full degree in absolute value.
The two changes of basis are used separately to establish generation,
nonbipartiteness and the spectral bounds. For the mixed calculation
we retain the displayed $U_\alpha$ in common coordinates.
Use the $\tau$-list on the left and the $\sigma$-list on the right,
retaining the label and inverting the multiplier on reversal as
in~\cite[Eqs.~(12.23)--(12.24)]{LV26}. Inversion interchanges
left and right Cayley operators. The bounds apply between fixed
tags, with identical transverse labels. In particular, no
prime progression or asymptotic spectral threshold is needed.

\paragraph{A pole detects the direction.}
Let $X$ be a product of $2u$ letters from one list and put
$T_X=\operatorname{tr}X$. In a diagonal term the two off-diagonal
entries alternate, so $\deg T_X\le u$. Multiplication preserves the form
$\left(\begin{smallmatrix}a&tb\\\bar b&\bar a\end{smallmatrix}\right)$,
so $T_X=a+\bar a\in\mathbb F_q[t]$ even though the letters use
the quadratic extension.
The trace of the determinant-one lift is $T_X/D_\rho^u$.
If the word is nonempty and reduced, this rational function
has a pole at $\rho$. Indeed, consecutive inverse parameters are
$\alpha,-\alpha$. Cyclically remove any inverse pair at the ends.
By cyclic invariance of trace this cancels a factor $D_\rho$
from numerator and denominator. The core is still nonempty and
even, since a reduced word cannot end this process with an
adjacent inverse pair. For its letters $\alpha_1,\ldots,\alpha_s$,
\[
 U_\alpha(\rho)=
 \binom{1}{\bar\alpha}(1,\rho\alpha),\qquad
 \operatorname{tr}\!\left(\prod_{i=1}^s U_{\alpha_i}(\rho)\right)
 =\prod_{i=1}^s(1+\alpha_i/\alpha_{i+1})\ne0,
 \qquad\alpha_{s+1}=\alpha_1 .
\]
Here the product contracts consecutive rank-one factors, including
the last with the first. Its nonvanishing proves the pole claim.

Suppose reduced words $X,Y$ of lengths $2u,2v$ in the two directions
are projectively conjugate at $\theta$. Their determinant-one
representatives have the same trace up to sign, so
\[
 T_X D_\sigma^v\equiv\pm T_Y D_\tau^u\pmod P.
\]
For $u+v<m$ this is an identity of polynomials by degree.
The two normalized traces can have poles only at distinct places.
Consequently both words are empty. This argument includes the
case where one word was empty to begin with. In odd characteristic
even a single generator in one list cannot be conjugate to a
generator in the other, since the projective invariant
$\operatorname{tr}^2/\det$ takes the distinct values
$4/D_\tau(\theta)$ and $4/D_\sigma(\theta)$.

\paragraph{From words to all incidences.}
At a root with group coordinate $g$, two vertices of the product
of trees of depths $(s_A,s_B)$ with the same image satisfy
$L_1gH_1=L_2gH_2$, where $L_i,H_i$ are the left and right path
multipliers. Equality of tags gives even lengths for the reduced
differences $L_2^{-1}L_1$ and $H_2H_1^{-1}$. These are conjugate
by $g$, with lengths at most $2s_A,2s_B$, respectively.
Thus $u+v\le s_A+s_B<m$ makes both differences freely trivial. In each tree
nonbacktracking paths give reduced words, since the tag alternates
and consecutive inverse multipliers mean retracing the same labelled
edge. The two paths in each coordinate thus coincide. Every side
or square incident to the $(R_A,R_B)$ box lifts uniquely from
its chosen corner and labels, and its other corners lie in the box
of depths $(R_A+1,R_B+1)$. Vertex injectivity there rules out extra identifications of
these incidences. Finally
$|G|=q^m(q^{2m}-1)/\gcd(2,q^m-1)$, giving logarithmic radius for
lengths proportional to $|G|$ at fixed $\Delta$.
\end{proof}

\paragraph{The characteristic-three tower.}
Take $\tau=1,\ \sigma=-1$ and $q=3^e$ with $e\ge11$ coprime
to $10$. In particular $3^{11}+1=177148$ suffices below.
One sequence requiring no search at successive levels is
\[
 f(t)=t^{16}-t^{15}-t^2+t+1,\qquad
 P_h(t)=f(t^{5^h}),\qquad m_h=16\cdot5^h,\qquad h\ge0.
\]
These polynomials take value one at $0,1,-1$. Here are short
certificates over $\mathbb F_3$, reproduced by the verifier.
\[
 t^{3^{16}}\equiv t\bmod f,\qquad
 \gcd(f,t^{3^8}-t)=1,\qquad t^{(3^{16}-1)/5}\not\equiv1\bmod f .
\]
The first two tests force every irreducible factor to have degree
$16$, since proper divisors of $16$ divide $8$. For a root $a$ of
$f$, the last test gives $v_5(\operatorname{ord}(a))=1$ as
$v_5(3^{16}-1)=1$. If $b^{5^h}=a$, the order of $b$ has
$5$-adic valuation $h+1$. Its degree over $\mathbb F_3$ is
$16s$ for some $s$, since it generates a field containing $a$.
The binomial theorem gives
$v_5(3^{16s}-1)=1+v_5(s)$, by first taking a power coprime to
five and then successive fifth powers. Hence $5^h\mid s$.
The degree is at most $\deg P_h$, proving irreducibility.
Over $\mathbb F_{3^e}$ the Frobenius orbit keeps its length
because $\gcd(e,16\cdot5^h)=1$.

For a root $\theta$ of $P_h$ and $\rho=\pm1$ the norm of $D_\rho(\theta)$ to $\mathbb F_q$
is $\rho^{-m_h}P_h(\rho)=1$, so $D_\rho(\theta)$ is a square
by the finite-field norm criterion. Thus both Ramanujan bounds
and the depth-six chart hold from $h=0$.

\begin{extra}[Exact chart depth at the first level]\label{pr:sharp-level}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For the characteristic-three seed $P_0=f$ above, the largest depth at which the vertex box
embeds at every root is seven. If we include all squares incident
to that box together with their corners, the largest such depth
is six. In particular the strict comparison $u+v<m$ in
Lemma~\ref{lem:ffcharts} cannot in general be relaxed to $u+v\le m$.
\end{extra}
\begin{proof}
The lower bounds follow from the lemma. For the obstruction take
$i^2=-1$ in $\mathbb F_9$. Since $e$ is odd, $\bar i=-i$.
Read each string from left to right, multiplying the matrices
$U_\alpha(t)$ in that order. A digit $j$ specifies the parameter
in the middle column.
\[
\begin{array}{ccc}
\text{word}&\alpha&\text{digits}\\
X&i^j&\mathtt{0000121221110003}\\
Y&(1+i)i^j&\mathtt{0303332230321223}
\end{array}
\]
The norms are $1$ and $-1$, respectively. Neither string has a
cyclically adjacent pair differing by two modulo four. Starting
from $(a,b)=(1,0)$ for the top row $(a,tb)$, update
$(a,b)\gets(a+t b\bar\alpha,b+a\alpha)$ at each letter.
The coefficients of $a+\bar a$ in ascending order are
\[
 T_X:\ (2,1,0,1,0,0,1,0,2),\qquad
 T_Y:\ (2,0,2,2,0,0,2,2,2).
\]
Thus in $\mathbb F_3[t]$ one has the exact identity
\[
               T_X(1+t)^8+T_Y(1-t)^8=f(t).
\]
At $t=\theta$ the determinant-one lifts of $X$ and $Y$ have
opposite traces. Neither trace is $\pm2$, since
$T_X\mp2(1-t)^8$ is nonzero of degree at most eight.
Negate the second lift. The two matrices now have the same
separable characteristic polynomial, hence are conjugate in
$\mathrm{GL}_2(E)$. The centralizer has surjective determinant,
by diagonal matrices in the split case and the quadratic field
norm otherwise. Adjusting the conjugator gives $g\in G$ with
$X=gYg^{-1}$ projectively.

Write $X=X_1X_2$ and $Y=Y_1Y_2$ in equal halves. Then
\[
                  X_2 gY_2^{-1}=X_1^{-1}gY_1 .
\]
These are distinct pairs of reduced paths of lengths $(8,8)$
with the same tag. Each endpoint upstairs is the far corner of a square
based at depth $(7,7)$. This proves both upper bounds.
\end{proof}

The distinction from TNC goes both ways. In characteristic two
the two lists of Lemma~\ref{lem:ffcharts} consist of nonidentity
involutions. They are all conjugate by the unipotent Jordan form
and $\mathrm{PGL}_2(E)=\mathrm{PSL}_2(E)$. Thus TNC fails even
for arbitrarily deep tagged charts. The preceding proposition
concerns the first level and the specified incidence requirement.
It gives no upper bound on a decoder's radius.

\paragraph{An explicit sequence at $\Delta=117974$.}
Take $\tau=1,\ \sigma=-1$ and $q=117973$. Trial division through
$343$ proves primality. The six odd integers from $117961$ through
$117971$ have respective coprime factorizations
$179\cdot659$, $27\cdot4369$, $5\cdot23593$, $529\cdot223$,
$3\cdot39323$, $7\cdot16853$. Thus $q$ is the least odd prime
power at least $117961$. Set
\[
 P(t)=t^{16}-t^4-t^3+t+1,\qquad
 P_h(t)=P(t^{5^h}),\qquad m_h=16\cdot5^h,\qquad h\ge0 .
\]
All $P_h$ take value one at $0,1,-1$. Over $\mathbb F_q$ the
checks in \texttt{anc/verify\_tower.py} give
\[
 t^{q^{16}}\equiv t\pmod P,\qquad
 \gcd(P,t^{q^8}-t)=1,\qquad
 [t^0]\bigl(t^{(q^{16}-1)/5}\bmod P\bigr)=14357 .
\]
The first two tests give irreducibility since every proper divisor
of $16$ divides $8$. As $q^{16}\equiv11\pmod{25}$, the last test
implies $v_5(\operatorname{ord}(a))=1$ for a root $a$ of $P$.
For any root $b$ of $P_h$ take $a=b^{5^h}$. Then
$v_5(\operatorname{ord}(b))=h+1$ and
$[\mathbb F_q(b):\mathbb F_q]=16s$ since this field contains $a$.
The binomial theorem gives $v_5(q^{16s}-1)=1+v_5(s)$ by taking
first a power coprime to five and then successive fifth powers.
Thus $5^h\mid s$, forcing the full degree $m_h$ and proving
irreducibility at every level. At $m=16,80$ the verifier also checks
irreducibility directly, both square determinants and ranks $15,79$
for $1$ and the powers of $t/(1\mp t)$ through $m/2-1$.
The corresponding certified incidence depths are $6,38$.
Proposition~\ref{pr:sharp-level} concerns the other seed.

\paragraph{Why the prime-field tower starts immediately.}
For $q=117973$ and a root $\theta$ of $P_h$, take $\rho=1,-1$.
The two identities $P_h(1)=P_h(-1)=1$ give
\[
 \operatorname{N}_{\mathbb F_{q^{m_h}}/\mathbb F_q}
             (1-\theta/\rho)=\rho^{-m_h}P_h(\rho)=1.
\]
Raising this norm to $(q-1)/2$ shows that each determinant is
a nonzero square. Thus each $x=1-\theta/\rho$ has the required
square class and full even degree $m_h$ in Morgenstern's theorem.
Here one may take $i^2=2$ for the quadratic extension since
$q\equiv5\pmod8$. Explicit choices $c=1+i$ for $\rho=1$ and
$c=3+2i$ for $\rho=-1$ have norms $-1$ and $1$, respectively.
The two conjugations in Lemma~\ref{lem:ffcharts}
give mean-zero norms at most $2\sqrt{117973}$ between fixed tags.
For the common coordinates, $2(6+1)=14<16\le m_h$ gives the
depth-six chart. Both conclusions therefore hold at every level
starting with $h=0$.

\subsection{Choosing the local checks at the same degree}\label{sec:local-choice}
Write $H[a]$ for the rows of a parity matrix $H$ having a one in column $a$.
These are the equations accessible when entering a block through one label.

\begin{lem}[Simultaneous choices]\label{lem:choose}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For every even $\Delta\ge 115000$ put $k_0=\lfloor .49\Delta\rfloor$.
The following choices exist with normalized product expansion bounds
\[
 \kappa_0=1/400,\qquad \kappa_1=1/900,\qquad \kappa_2=1/2250.
\]
\begin{enumerate}
\item For square qubits take factor dimensions $k_0,\Delta-k_0$.
The four codes including duals have distances between $.106\Delta$
and $.13\Delta$. Each parity basis begins with the all-ones word,
and rows pairwise intersect. In either channel one may replace
either or both parity matrices by $H[a]$, with any one label per
axis, taking the new kernels. Each restricted kernel has distance
greater than $.039\Delta$. Each pair with $i$ restrictions has
product expansion at least $\kappa_i$, including $i=0$.
\item For DHLV take $(m_A,m_B)=(k_0,\Delta-k_0)$ and for PK
$(k_0,k_0)$. All $d_i,d'_i$ exceed $.106\Delta$ and all $s_i$
exceed $.089\Delta$. Rows pairwise intersect and columns pairwise
intersect in each full row rank matrix. All pairs used in Sections~\ref{sec:native-audit}
and~\ref{sec:edge} for the corresponding presentation have product
expansion at least $\kappa_0$. For DHLV also $q_A,q_B\le\Delta/2$,
and in each matrix the sum of any one to four distinct rows
has weight at least $.45\Delta$.
\end{enumerate}
Every full factor has covering radius at most $.114\Delta$.
For any of these full pairs, let $w\Delta^2$ be the weight
of a member of the line sum and $s\Delta$ its minimum line count.
Then
\[
 w<.003816\quad\Longrightarrow\quad
 s<.212,\qquad w\ge .036\left(s-\frac{s^2}{4\cdot .106}\right).
\]
\end{lem}
\begin{proof}
Write $n=\Delta$ locally and let $H_2$ denote binary entropy.
We adapt the sparse-space argument of Kalachev and
Panteleev~\cite[Lemmas~4, 5, 8 and 9]{kp}. We count the sparse
spaces after puncturing and lower the line-weight threshold as
coordinates are deleted. This lets us charge each deleted entry once.

\paragraph{Two code distributions.}
Take a uniform binary code $C$ of codimension $r$, either unrestricted
or subject to $\langle\mathbf1\rangle\subset C\subset\mathbf1^\perp$.
For a fixed $j$-space $J$,
\[
 \Pr[J\subset C]\le 2^{-(r-1)(j-e)},
\]
where $e=1$ if the word is prescribed and belongs to $J$, and
$e=0$ otherwise. In the constrained case the probability is zero
unless $J$ is even. Pass to $\mathbf1^\perp/\langle\mathbf1\rangle$,
where the code is uniform of codimension $r-1$, and expose the
$j-e$ independent vectors successively. In the unrestricted case
the same argument gives $2^{-rj}$.

Use $F$ for a full factor and $R$ for a restricted one. In the
following table $r\ge cn$, $D$ is a distance fraction, $T$ controls
line weight and $U$ controls rank. The two rows for $R$ serve
different partners.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Factor & $c$ & $D$ & $T$ & $U$ & $H_2(T)$ below & $L$ above\\
\midrule
$F$ & .489 & .106 & .036 & .080 & .22365 & 1.1\\
$R$ paired with $F$ & .2395 & .039 & .01325 & .066 & .10165 & 1.6\\
$R$ paired with $R$ & .2395 & .039 & .0144 & .040 & .10873 & 1.6\\
\bottomrule
\end{tabular}
\end{center}
Here $L=(T/D)\log_2((1-T)/T)-1/2$. The distance exceeds $Dn$
except with probability at most $2^{1-.001n}$, by the containment
bound and $H_2(.106)<.488$, $H_2(.039)<.238$.

\paragraph{Sparse spaces on every puncturing.}
Delete any $an<Dn$ coordinates and write $C'$ for the puncture.
Set $t=T(1-a/D)$. We claim that simultaneously for all such
deletions and every $v$-space $V$ spanned by vectors of weight
at most $tn$, where $1\le v\le Un$,
\[
 \dim(V\cap C')<v/2 .
\]
For $v\le3$ this follows from the distance bound. Indeed a subspace
of dimension $j=\lceil v/2\rceil$ in $V$ contains a nonzero combination
of at most $v-j+1\le2$ of the spanning basis vectors, by setting
$j-1$ coefficients to zero. But $2t+a\le D$.

For $v\ge4$ count at most $2^{nH_2(a)+vnH_2(t)}$ choices of deleted
set and spanning list. Each $V$ contains at most $4\cdot 2^{j(v-j)}$
$j$-spaces by counting ordered bases and using
$\prod_{i\ge1}(1-2^{-i})>1/4$. For the latter inequality use the
first three factors and bound the tail below by $1-\sum_{i\ge4}2^{-i}$.
A $j$-space contained in $C'$ lifts to one in $C$ by lifting a basis.
There are at most $2^{anj}$ possible lifts. A lift containing
$\mathbf1$ requires $vt\ge1-a$, hence $v\ge1/T$.
Thus for these fixed $a,v$ the failure probability is at most
$4\cdot 2^{vn(B-c/2)}$, where
\[
 B=H_2(T)+\frac{H_2(a)}v-La+\frac{v}{4n}+\frac1n
     +\frac{c}{v}\mathbf1_{\{v\ge1/T\}} .
\]
Indeed the lift and containment terms give at most
$-(c-a)nj+j+cn\mathbf1_{\{v\ge1/T\}}$ in the exponent.
Use $j\ge v/2$, $j(v-j)\le v^2/4$ and the tangent to $H_2$ at $T$.

Here are details of the numerical margin $B<c/2-.0005$.
Maximizing over $a$ gives
\[
 H_2(a)/v-La\le v^{-1}\log_2(1+2^{-vL}).
\]
For $4\le v<1/T$ this costs less than $.0167$ for $F$ or
$.0043$ for $R$, and $(v/4+1)/n<.0002$. For $v\ge1/T$ it costs
less than $10^{-9}$. By convexity $v/(4n)+c/v$ is at most the
larger of $1/(4nT)+cT$ and $U/4+c/(Un)$, below $.0201,.0166,.0101$
respectively in table order. These bounds give the stated margin.
Summing adds at most $4(n+1)^2\,2^{-.002n}$ to the distance failure.

\paragraph{Matrices of large rank.}
Take two independent factors of the indicated laws with parity
matrices $P_1,P_2$. For a fixed matrix $M$ of rank $v$ put
$z=\operatorname{rank}(P_1M)$. For each possible $z$ the event
of that rank and $P_1MP_2^\top=0$ has probability at most
\[
 4\cdot 2^{3n-E},\qquad E=(v-z)(r_1-z)+r_2z .
\]
Indeed $\operatorname{im}M$ must contain a $(v-z)$-space in $C_1$,
costing a union over at most $4\cdot2^{z(v-z)}$ spaces. Given $C_1$,
the row space of $P_1M$ must lie in $C_2$. The losses in both
containment estimates sum to at most $v+r_1+r_2\le3n$.

Write $u=\min(U_1,U_2)$ and $\mu=\min(D_1T_2,D_2T_1)$.
When $v\ge un$ the following bounds hold.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Pair & $u$ & $\mu$ & $E/n^2$ at least & $H_2(\mu)$ below\\
\midrule
$FF$ & .080 & .003816 & .03752 & .03616\\
$FR$ & .066 & .001404 & .015807 & .01533\\
$RR$ & .040 & .0005616 & .00918 & .00688\\
\bottomrule
\end{tabular}
\end{center}
For $z\ge un$ use $r_2z$ alone. For $z<un$ and like factors
use $E\ge ucn^2-z(un-z)$. In the mixed case put $F$ first,
so $r_1-z\ge .2395n$ and $E\ge .2395nv$. The union bound over
all matrices of weight at most $\mu n^2$ and over $z$ now costs
at most $4(n+1)2^{3n-.00047n^2}$.

\paragraph{Deleting heavy lines.}
Every member of the line sum has a representation using at most
$n+\min(r_1,r_2)$ lines. Interpolate each column on an information
set of $C_1$ and subtract. The remaining $r_1$ rows are in $C_2$
since the complementary columns of $P_1$ are independent and
the tensor parity equation holds. Alternatively exchange the axes.
We will have $r_i\le .511n$ for $F$ and $r_i\le .2605n$ for $R$.
Thus for weight $wn^2$ with $w\ge\mu$ this representation suffices,
since $\kappa_i(1+\min(r_1,r_2)/n)\le\mu$ for $i$ restricted factors.

Otherwise let $a,b$ denote the fractions of rows and columns already
deleted. Delete any remaining row of current weight greater than
$nT_2(1-b/D_2)$ or column of current weight greater than
$nT_1(1-a/D_1)$. Each deletion removes at least the increase in
\[
 \mu n^2\left[1-(1-a/D_1)(1-b/D_2)\right].
\]
Neither fraction can reach its corresponding $D_i$, since the
first crossing would cost at least $\mu n^2$. At termination
the displayed quantity is at most $wn^2$ and at least
$\mu n^2(a/D_1+b/D_2)/2$.

The retained rectangle is in the line sum of the punctured codes.
Its rank $v$ is below $un$ by the large-rank estimate for the
original matrix. If $v>0$, its column and row spaces both satisfy
the sparse-space bound. Applying a parity matrix of the first
punctured code on the left leaves rank greater than $v/2$.
The resulting rows belong to the second punctured code and to
the original row space of the rectangle, a contradiction.
Thus the rectangle is zero. Choose an information set of each
code among the retained coordinates, possible by distance.
Interpolate each deleted column and each deleted row on the
respective information set. Subtraction leaves zero on both
information sets, and the complementary check columns on each
axis are independent, forcing zero everywhere by tensor parity.
This costs
\[
 n(a+b)\le \frac{2\max(D_1,D_2)wn}{\mu}\le \frac{wn}{\kappa_i}
\]
lines. For $FF$ we have $s\le a+b<2D$ and
$w\ge T(a+b-ab/D)$. Now $ab\le(a+b)^2/4$ and
$x-x^2/(4D)$ is increasing through $2D$, giving the additional claim.

\paragraph{Parity rows for square qubits.}
Choose each factor independently from the constrained law. Its
dual has the same law at complementary dimension. Conditionally on the codes take independent uniform
ordered parity bases starting with $\mathbf1$ for each of the
four codes. Marginally, for a basis of size $m$ one can sample
the remaining rows independently uniformly even and condition on
independence with the first. Failure before conditioning is at most
$2^{m-n+1}$, and two random even rows miss one another with probability
at most $4(3/4)^n$ before conditioning. All columns meet in the first row.

For a label $a$ write each sampled row as its $a$-entry times
$\mathbf1$ plus an even vector with $a$-entry zero. These components
are independent and the rank condition concerns only the latter
vectors. Hence the selected count is still $1+\operatorname{Bin}(m-1,1/2)$.
Given the selected indices, the selected vectors in the complement
form a uniform independent list there. The selected span is therefore
uniform between $\langle\mathbf1\rangle$ and $\mathbf1^\perp$ at
its dimension, as is its orthogonal at complementary dimension.

Put $N=m-1$. Failure of the selected count to lie in $[.2395n,.2605n]$
requires a deviation at least $.0055n-1$ from the mean.
By symmetry each tail is bounded by the lower tail through
$k=\lfloor N/2-(.0055n-1)\rfloor$. Write $p=k/N$, so
$.48<p<.491$ and $(N-k+1)/(N-2k+1)<29$.
The successive binomial masses going down from $k$ have ratio
at most $k/(N-k+1)$. Stirling's bounds give
$\binom Nk\le 2^{NH_2(p)}e^{1/(12N)}/\sqrt{2\pi Np(1-p)}
\le 2^{NH_2(p)}/\sqrt N$.
Using $1-H_2(p)\ge2(1/2-p)^2/\ln2$ by differentiation,
the failure probability for one count is at most
\[
 \frac{58}{\sqrt{.488n}}\exp\!\left(-2(.0055n-1)^2/(.511n)\right).
\]
For each of at most $2(n+1)^2$ pairs the two factors are independent
with the required laws conditional on their separate counts.
Intersect each failure with good counts on its own axes before summing.
No independence across pairs is needed.

For the upper distance bound take all words of even weight
$w'=2\lfloor .065n\rfloor$. They give distinct nonzero points
in $\mathbf1^\perp/\langle\mathbf1\rangle$. Their inclusion
probability in a dimension-$k'$ code is
$(2^{k'-1}-1)/(2^{n-2}-1)\ge 2^{k'-n}$, with pairwise nonpositive
covariances by exposing two independent points. Their expected
count exceeds $2^{.02n}$ by $\binom n{w'}\ge 2^{nH_2(w'/n)}/(n+1)$
and $H_2(.129)>.55$. The variance is at most the mean, so the
probability of seeing none is at most its reciprocal.

\paragraph{Covering the full factors.}
For any full factor of dimension $k\ge\lfloor .49n\rfloor$ start
with a uniform code of dimension $k-11$ under its law.
For each target $x$ use the shell of errors of largest weight
$j\le .114n$ of parity $|x|\bmod2$. Thus $j/n\ge.11398$.
The sums of the target with these errors are even, distinct also
modulo $\mathbf1$ since $2j<n$. A zero point in the relevant
quotient gives immediate coverage. Otherwise each point belongs
to the initial code with probability at least $2^{k-n-12}$ with
pairwise nonpositive covariances, by the same two-point count
(in the unrestricted case use the whole space).
By $H_2(.11398)>.5117$ the expected number of hits exceeds
$2^{.0017n-13}/(n+1)>2^{.0014n}$. The miss probability is at
most $2^{-.0014n}$.

Measure the uncovered fraction in each parity class for the
constrained law, in the whole space otherwise. Except with
probability $2\cdot2^{-.0004n}$ these fractions are at most
$2^{-.001n}$ by Markov. Adjoin eleven independent uniform vectors
from the even space or the whole space respectively.
Conditionally a fraction $p$ becomes $p^2$ in expectation,
by intersecting the missed set with a random translate.
Except with additional probability $22\cdot2^{-.0004n}$ each
step yields at most $2^{.0004n}p^2$ in each class. Finally the
fraction is at most $2^{-(.0004+.0006\cdot2^{11})n}<2^{-n}$.
Extend uniformly to dimension $k$ if necessary. The resulting
law is uniform by linear invariance in the quotient or whole
space. This proves the covering claim with failure at most
$24\cdot2^{-.0004n}$ per full factor.

\paragraph{Edge and lifted products.}
Use independent fair matrices. Apply the rank, row and column
union bounds in Section~\ref{sec:pk-transfer}. Conditional on full
rank each required pair has independent uniform factors, including
after dualizing either one. For $s_i$ use the pair count there,
bounded above by
\[
 2^{-m_i}\sum_{j\le .089n}\binom{n+m_i}{j}
 \le 2^{-m_i+1.511n H_2(.089/1.511)}<2^{-.0008n}.
\]
In the middle bound $xH_2(.089/x)$ increases with $x$.

For DHLV the probability either matrix has all rows heavier than
$n/2$ is less than $2\cdot2^{-56350}$ by independence within each
matrix and symmetry. Each fixed sum of distinct rows is uniform.
For $p=9/20$ its lower weight tail through $pn$ is less than
$2^{-n(1-H_2(p))}/4$. Indeed compare the binomial masses at
$i\le pn$ for parameters $1/2$ and $p$. Their ratio is
$2^{-n(1-H_2(p))}(9/11)^{pn-i}$. Each mass for parameter $p$
is below $1/22$ by convolution, since the mode for $400$ trials
has mass $\binom{400}{180}9^{180}11^{220}/20^{400}<1/22$.
The geometric sum contributes $11/2$, giving $(1/22)(11/2)=1/4$. Across both matrices there are at most
$(.511n)^4/12$ sums of one to four rows, using
$\sum_{s=1}^4\binom ms<m^4/24$ for $m\ge7$. At $n=115000$
this count is below $2^{60}$ and $n(1-H_2(p))>830$ by
$(9^9 11^{11})^{5750}>2^{830}10^{115000}$.
The combined failure is below $2^{-772}$, since
$n^4 2^{-830n/115000}$ decreases thereafter.

Combining the estimates, the bound for a selected count multiplied
by $4n$ is below $.15$ at $115000$ and decreases thereafter.
All remaining failure probabilities together are bounded by
\[
 1000(n+1)^4\,2^{-.0008n}+288\cdot2^{-.0004n}
      +2\cdot 2^{-56350}+2^{-772}<.001
\]
throughout this range.
Take the first passing lists in binary lexicographic order.
All conditions can be tested by finite searches, with no claim
that this selection is practical.
\end{proof}
\subsection{A bounded number of hops with individual binary checks}

The short schedules below use the actual scalar incidences. In particular,
an edge or vertex carrying several measured bits has no free internal
communication. The proofs use fixed local views and unrestricted
computation.

\begin{thm}[Scalar onset and growth guarantees]\label{thm:scalar}\hspace{.2em}\status{Chart-based}\par\nobreak\noindent
Assume product charts of depth six. Use full row rank factor matrices
with nonzero columns, pairwise intersecting row supports and pairwise
intersecting column supports. For the square-qubit presentation use
tensor products of such parity bases in each measured block, with aligned labels and the dualized pair on the other diagonal.
Fix $\delta>0$. In Section~\ref{sec:bench} require both distances and
the line bound in each channel to be at least $\delta\Delta$, with
the distance balance of Proposition~\ref{prop:bench}. In the edge
and lifted products require $d_i,d'_i\ge\delta\Delta$ for both factors,
and additionally $s_A,s_B\ge\delta\Delta$ in
Proposition~\ref{prop:dhlvphys} for DHLV.
Use normalized product expansion at least $\kappa>0$ for
$(D_A,D_B)$ in the DHLV face channel and $(K_A,D_B),(K_B,D_A)$
in the respective PK channels. Each row below uses only the assumptions
on its own presentation. For sufficiently large $\Delta$, every incident
assignment satisfies the indicated bounds, with some $c>0$ independent
of degree and length.
\begin{center}
\begin{tabular}{@{}lccr@{}}
\toprule
Measured checks & $r_C$ & $r_T$ & Lower bound on $L^C_{r_C}(o),L^T_{r_T}$\\
\midrule
Square-qubit, either diagonal & 4 & 7 & $\lfloor c\Delta^3\rfloor$\\
DHLV, faces & 2 & 5 & $\lfloor c\Delta^2\rfloor$\\
DHLV, vertices & 5 & 9 & $\lfloor c\Delta^2\rfloor$\\
PK, either edge type & 4 & 9 & $\lfloor c\Delta^2\rfloor$\\
\bottomrule
\end{tabular}
\end{center}
These times suffice for first strict gain, taking the larger
times for a joint guarantee. For square qubits with positive
encoded dimension, first gain obeys the sharper bounds
$1\le\tau_C(o)\le3$ and $3\le\tau_T\le5$, even without all-ones rows.
\end{thm}

\begin{proof}
At a measured square-qubit corner any two scalar rows intersect.
Any two face positions there are covered by a common row, since this
can be arranged independently on the two axes.
For onset simulate the \emph{entire} three-hop grouped Tanner view
of a face $q$ with measured endpoints $v,w$. It is the union
$B_1^{\rm grp}(v)\cup B_1^{\rm grp}(w)$. At each endpoint and
for every face $p$ there, one Tanner hop from $q$ reaches a row
covering $q,p$. Two more cross $p$ to a row at the other end of
$p$, and two more reach every row there. The initial blocks
themselves take at most three. Thus the grouped policy of
Proposition~\ref{prop:bench} works in five scalar Tanner hops
and by~\eqref{eq:conversion} three check hops for every owner.
Merging rows excludes Tanner gain before three, and the scalar
zero-hop obstruction in Section~\ref{sec:models} applies on $C$.

For cubic growth, run the grouped
two-hop rule of Proposition~\ref{prop:bench} with a fixed owning tag.
For an output face $q$ let $x$ be its corner of that tag. To see the
block at the end of a two-step path from $x$, take the two successive
faces of the path to be $p,p'$. At $x$ choose a row containing $q,p$.
The actual owner reaches it in at most one hop through $q$. At the
intermediate corner choose a row containing $p,p'$, then cross $p'$
and take at most one more hop inside the final block. Shorter paths
are covered as well. On $T$ the first row at $x$ is directly incident
to $q$, leaving at most three check transitions. This gives the first
row of the table by $12t<d\lambda_0^2$. For DHLV faces the second
row is Theorem~\ref{thm:fan} with $\ell=1$.

\paragraph{Local choices and their consistency.}
We give the two remaining constructions in detail. For an output bit
$q$ choose a set of visible rows and a fit $f_q$ of weight at most
$t$ to those data. For each stabilizer block $g$ choose a common
set of rows and a fit $f_g$ of weight at most $t$ to its data. Make
these choices deterministic, taking arbitrary defaults on impossible
inputs. For every output $q$ touched by $g$ we include the common
set for $g$ in the rows fitted by $f_q$.
Let $B_g$ denote the map from the coefficient of $g$ to its stabilizer
word. We construct coefficients $T_g(J)$ on discrepancies $J$ of weight
at most $2t$ silent on the common set. They satisfy
\[
 T_g(J_1)+T_g(J_2)+T_g(J_3)=0
 \quad\text{if }J_1+J_2+J_3=0
\]
for triples in this domain. For $J$ silent on the output set of $q$
we will prove
\[
 J_q=\sum_{g:\,q\in\operatorname{supp} B_g}
               (B_g T_g(J))_q ,
\]
where support means the union of the column supports. Then output
$(f_q)_q$ plus the displayed sum with argument $f_q+f_g$ in term $g$.
Indeed, with true error $x$, use the three discrepancies
$x+f_q,f_q+f_g,x+f_g$. The output vector differs from $x$ by the
single global stabilizer $\sum_g B_gT_g(x+f_g)$.

\paragraph{DHLV vertices.}
Write $s=\min(s_A,s_B)$, $d=\min(d_A,d_B)$, and assume
\[
 k_0=4t/s,\qquad 3k_0<d .
\]
Write $N(v)$ for all scalar rows at $v$ and its neighbors in the
edge graph. For a silent vertex incident to an active edge of a
discrepancy, the incident bit weight is at least $s$ by the local
calculation in Proposition~\ref{prop:dhlvphys}. Thus there are at
most $k_0$ such vertices, since each bit is counted at most twice.
If $J$ is silent on $N(v)$, at most $k_0$ edges are active at $v$,
as their other endpoints are distinct active silent vertices.

Let $I,J'$ be the active $A,B$ labels at $v$ and let
$A_0=H_A[:,I]$, $B_0=H_B[:,J']$ be the corresponding column
submatrices. Both have independent columns. In the notation of
Proposition~\ref{prop:dhlvphys}, silence gives
\[
 X_{:,J'} B_0^\top=A_0 Y_{I,:}.
\]
There is a unique face array $P_v$ supported on $I\times J'$ whose
edge images are these incident blocks. Indeed, multiply on the
right by a right inverse of $B_0^\top$ to write
$X_{:,J'}=A_0 P$ and cancel $A_0$ to get $Y_{I,:}=P B_0^\top$.
Extend $P$ by zero. If either label set is empty both arrays vanish.
Along any edge whose two endpoint arrays are defined, the restrictions
agree. They have the same image under $H_e$ and their difference has
weight at most $2k_0<d$. For three discrepancies summing to zero the
same argument on each line, using $3k_0<d$, makes the three arrays
sum to zero.

Take as common set for a face $g$ the union of $N(v)$ over its four
corners. The coefficient $T_g(J)$ is the common value there of the
four arrays at $g$. For $q$ on an $A$ edge of label $a$, at coordinate
$j$, take the union of these sets over faces with $H_B[j,b]=1$ on
that edge. At either endpoint the edge image of the local array
recovers $J_q$, as needed. Exchange the axes for a $B$ edge.

Within a vertex the scalar rows $(i,j)$ have diameter at most two.
One may change either index by row intersection on the corresponding
axis. Crossing an $A$ edge of label $a$ permits changing $i$ to any
index covering $a$ if the starting index also covers $a$, while
keeping $j$ fixed. The analogous rule holds on $B$. A scalar owner
of $q$ starts with $i$ covering $a$. It can reach either endpoint
with those indices in at most one hop, then cross the relevant $B$
edge in one hop because $j$ covers $b$. When crossing the first
edge of either type, its new index can be chosen to cover also the
next edge of that type by column intersection. To reach an arbitrary
neighbor of a face corner, the resulting path has at most three
crossings. If it has three, both first indices already cover the
first labels. If it has fewer, at most one extra change is needed
before the final crossing. Two hops inside the destination suffice.
On $T$, start at the nearer endpoint in one Tanner hop. For a path
through $b$ followed by another edge, choose the initial $i$ covering
both $a$ and any required $A$ label, and the index on arrival across
$b$ covering any subsequent $B$ label as well. A single arbitrary
crossing might require one index change beforehand. Either way the
destination block is reached in two check transitions, with two
more inside it after the initial Tanner hop.

\paragraph{PK, measuring $B$ edges.}
Here $J=(P,U)$, and the stabilizer blocks are $A$ edges.
Use the parameters
\[
D=d_A,\qquad D'=d'_B,\qquad M=4t/D',\qquad
 h=(2t+m_A M)/(\kappa\Delta).
\]
We require
\[
 3h<D,\qquad 2M+\frac{4t}{D-h}<D',\qquad
 D(D-2h-M)>2t .
\] Here $h$ may be replaced by any proved upper bound on the minimum line count for the matrices $Q$ below.
All hold for $t=\lfloor c\Delta^2\rfloor$ with sufficiently small
positive $c=c(\delta,\kappa)$, since $M/\Delta\le4c/\delta$ and
$h/\Delta\le(2+4/\delta)c/\kappa$.

Let $\Sigma(v)$ be all rows on $B$ edges at $v$, and $W(v)$ the
union of $\Sigma(v)$ with $\Sigma(w)$ over its $B$ neighbors $w$.
Call a vertex marked if its entire $\Sigma$ is required silent.
In any of the local sets used below, at most $M$ marked vertices
have $U_v\ne0$. Indeed $U_vH_B$ has at least $D'$ nonzero columns
there. For each such direction the other endpoint has nonzero
matrix or the $B$ edge has an occupied face. Including the opposite
endpoints, the $B$ edges used lie in a forest in the chart. Edges
with both matrices nonzero therefore account for at most $2|U|$
directed incidences. Every remaining incidence has only one nonzero
endpoint and must be paid for by an occupied face. Each face can
pay for at most two incidences, one on each of its two $B$ edges.
Thus the count times $D'$ is at most $2|U|+2|P|\le4t$.

If $J$ is silent on $W(v)$, there is a unique $Y_v$ of size
$\Delta\times m_B$ with at most $h$ nonzero rows such that
\[
 U_v=H_A Y_v .
\]
To see existence, put the incident face bits into a matrix with
$B$ labels as columns. For each $B$ neighbor $w$ of $v$ with
$U_w\ne0$, replace the corresponding column by a preimage under
$H_A$ of $U_vh_B(b)$ supported on a fixed set of $m_A$ independent
columns. There are at most $M$ replacements. The resulting matrix
$Q$ has weight at most $2t+m_A M$ and $H_A Q=U_vH_B$. Hence $Q$ belongs to
$K_A\otimes\F^\Delta+\F^\Delta\otimes D_B$, as is also seen by
subtracting a fixed lift of $U_v$ times $H_B$. Product expansion
writes it as a sum of at most $h$ lines. Its row part is $Y_vH_B$
with at most $h$ active rows. Applying $H_A$ and canceling $H_B$
gives the claim. Uniqueness and the triple identity follow column
by column from $3h<D$.

For an $A$ edge $\alpha=vz$ of label $a$ use the common set
$W(v)\cup W(z)$. The two rows $Y_v[a,:]$ and $Y_z[a,:]$ agree.
Indeed omit all $B$ labels with a nonzero opposite vertex matrix
at either end or with at least $D-h$ faces occupied on either
corresponding $B$ edge. There are at most $2M+4t/(D-h)$ omissions,
by counting faces separately at each end. On each remaining edge
$e$ at $v$,
\[
 P[e]+Y_v h_B(b)\in K_A,\qquad |P[e]+Y_v h_B(b)|<D ,
\]
so the two terms coincide. Likewise at $z$. Their $a$ entries
represent the same face. The difference of the two rows times $H_B$
is therefore a word of $D_B$ of weight less than $D'$, hence zero.
Take their common row transposed as $T_\alpha(J)$.

For a vertex output $(i,j)$ at $v$, take $W(v)$ and $W(z)$ for
every opposite endpoint along an $A$ label covered by row $i$.
The identity $U_v=H_A Y_v$ gives the output equation. For a face
output choose one incident $B$ edge $e=vw$ containing the owner.
Write $z_a,z'_a$ for the $A$ neighbors of $v,w$ at label $a$, and
$a_0,b$ for the face labels. Use
\[
 W(v)\cup W(w)\cup W(z_{a_0})\cup W(z'_{a_0})
 \ \cup\ \bigcup_a\big(\Sigma(z_a)\cup\Sigma(z'_a)\big).
\]
In particular both incident $A$ edges have their common data.
For a discrepancy silent here,
\[
 R=P[e]+(Y_v+Y_w)h_B(b)\in K_A .
\]
If nonzero, at least $D-2h-M$ positions of its support have neither
row active in $Y_v,Y_w$ and both $U_{z_a},U_{z'_a}$ zero. For each
such $a$ the opposite $B$ edge $z_a z'_a$ has a nonzero face and a
silent block, so its face vector has weight at least $D$. The face
sets of these edges are disjoint. They are copies over distinct
children in the $A$ tree, no two of which are adjacent. This violates
the last weight inequality. Thus $R=0$, giving the face output
equation. All marked vertices and their $B$ neighbors in these
arguments lie inside the asserted charts, using at most one $A$
step and three $B$ steps from a selected endpoint.

Finally the scalar rows on a single $B$ edge form a clique by row
intersection in $H_A$. At fixed index $i$, two $B$ edges at a
vertex communicate in one hop through a vertex qubit by column
intersection in $H_B$. A step to a parallel $B$ edge across an $A$
label $a$ costs one hop at fixed $i$ covering $a$, through a face.
Starting at the owner on $e$, two steps between incident $B$ edges
suffice to see the same row on $W(v)$ or $W(w)$. For the additional
$W$ sets first step across the relevant $A$ label, already covered
by the owner's row. For the remaining $\Sigma$ sets, change row
if necessary, cross, and take at most one incident-edge step.
One last internal hop in each case gives all rows, for a total of
at most four. Theorem~\ref{thm:conversion} gives nine Tanner hops.
Transposing and interchanging the factors proves the other channel.

The physical ceilings are $O(\Delta^2)$ for square qubits and
$O(\Delta)$ for the other two presentations by
Propositions~\ref{prop:bench}, \ref{prop:dhlvphys} and~\ref{prop:pkphys}.
This proves strict gain in all the stated ranges.
\end{proof}

The orders in the table are guarantees at the listed times.
In the DHLV face channel with positive encoded dimension the
two-check-hop upper bound of Theorem~\ref{thm:fan} matches the
quadratic lower bound. The proof of the table itself supplies no
matching upper bound at five Tanner hops, or for the vertex or
lifted-product rows. A grouped two-hop obstruction for square
qubits by itself does not upper bound four scalar hops.
\subsection{Sharp cubic orders for selected scalar bases}\label{sec:sharp-scalar}
For $q=117973$ the two-place tower already has the hypotheses on
the geometry at $h=0$. The values $P_0(\pm1)=1$ give both Ramanujan
bounds by Morgenstern conjugation. The depth-six chart at $m=16$
suffices for the check bounds. We use one longer axis for the
five-hop Tanner upper bound.
A scalar row can touch a whole grid while revealing only one bit.
The next proof uses exactly what two hops from that row reveal.
It distinguishes the radius of a particular assignment from a
uniform lower bound over all assignments.

\begin{thm}[A scalar two-hop radius]\label{thm:sharp-scalar}\hspace{.2em}\status{Chart-based}\par\nobreak\noindent
Take the square-qubit choices of Lemma~\ref{lem:choose} on a
depth-six chart. In each channel order the tensor of the two
all-ones rows first at every corner of one designated measured tag,
ahead of the other tag. Under this scalar assignment $o_*$,
\[
 P_\infty=\Theta(\Delta^2),\qquad
 L_2^C(o_*)=\Theta(\Delta^3),\qquad \tau_C(o_*)=2
\]
in each channel and jointly. On the towers of
Lemma~\ref{lem:ffcharts} with $m\ge16$,
\[
 L^T_{2j+1}=L^T_{2j+2}\le 2\Delta(1+\Delta^j)-1\quad(j=1,2),
 \qquad L^T_5=\Theta(\Delta^3).
\]
Thus five is the first Tanner time of cubic order, whereas
$L^T_3=L^T_4=O(\Delta^2)$. The constants are absolute.
\end{thm}
\begin{proof}
Write $X$ for the owning tag, $Y$ for the other measured tag,
and $X(K),Y(K)$ for the two sets of neighbors of a stabilizer
corner $K$. Orient its grid with rows indexed by $X(K)$ and
columns by $Y(K)$. Denote its tensor factors by $C,D$ in that
order. Let $d$ be the least ordinary factor distance and $d_s$ a
common lower bound on the distances of the ordinary and restricted
factors. Write $\lambda_0=\kappa_0\Delta$ for the ordinary line bound,
and $\lambda_1=\kappa_1\Delta$ for a line bound with just one factor
restricted, decreasing $\lambda_1$ if necessary so $\lambda_1\le d_s$.
Only the individual distances will be needed with both factors
restricted. We prove the lower bound for any nonnegative integer $t$
such that, with
\[
 s=2t/\lambda_1,\qquad h=s/\lambda_0,
\]
we have
\begin{equation}\label{eq:sharp-budget}
 3s/d_s+3h<d,\qquad s<d(d-1-2h).
\end{equation}
Here too $h$ may be replaced by any proved upper bound on the minimum line count of full-pair arrays of weight at most $s$.
\paragraph{The common data for $K$.}
Every $x\in X(K)$ sees the full blocks at $Y(K)$ in two hops.
Indeed it crosses one face to a row there and moves once inside
the block. It also sees, for every face at every $y\in Y(K)$,
all scalar rows containing that face at its $X$ end. The universal
row at $y$ supplies the bridge. These are the common data we use.
At $u\in X(K)$ they include the checks on all faces of the line
through $K$, i.e.\ $H_C[a]\otimes H_D$ in the local orientation,
where $a$ is the returning label at $u$ in the first direction.
At any other $X$ end of a face at $Y(K)$ we have at least
$H_C[a']\otimes H_D[b']$ for its two labels.

\paragraph{What a silent difference determines.}
Let $J$ have weight at most $2t$ and be silent on these data.
At each $u\in X(K)$ decompose its block into a minimum number
of lines for the indicated restricted pair, with fixed ties.
Take the row line parallel to $D$ on $K$, zero if absent, to
form row $u$ of $P_K$. Across these blocks each other line
contributes at most one site at $Y(K)$. Any other $X$ block meeting
$Y(K)$ meets it in a single face and, if occupied, costs at least
$d_s\ge\lambda_1$ by the single-block distance argument of
Section~\ref{sec:bench} for the restricted pair. Indeed the first coordinate
must be a neighbor of the first coordinate of $K$ and the second
coordinate, if different from that of $K$, is two steps out with
a unique parent. The total weight seen at $Y(K)$ apart from
$P_K$ is therefore at most $s$, counting the two types of blocks
against disjoint budgets.

By silence at $Y(K)$ the matrix $P_K$ differs from a matrix of
$C$-columns by a matrix of weight at most $s$. At each relay contract
against a dual word taking value one on the returning slot, as
in Proposition~\ref{prop:bench}. The difference lies in the
ordinary line sum. Its decomposition gives a unique correction
$E_K$ on at most $h$ rows in $D$ for which
$T_K(J)=P_K+E_K$ is a tensor. Uniqueness follows from $2h<d$.
For three such discrepancies summing to zero, a nonzero sum of
the chosen row parts at a block is also a sum of restricted
column parts. It is a tensor of the restricted pair, requiring
at least $d_s$ row lines at that block, since any nonzero column
has weight at least $d_s$. The restricted decompositions used
at $X(K)$ cost at most $s$ lines per discrepancy. Thus at most
$3s/d_s$ blocks can give a nonzero row sum in the three $P_K$'s.
The three tensors sum to a tensor on at most $3s/d_s+3h<d$ rows,
hence to zero.

\paragraph{Agreement at one owner.}
Let $J$ now be silent on the union of the common data for all
$K$ incident to $x$ and on the full block at $x$. Add the tensors
$T_K(J)$ for those $K$ only. The result remains silent at $x$
and all its relays $Y(x)$. If nonzero at $x$, it touches at least
$d$ relays, each of which must contain at least $d-1$ sites
away from $x$. At each such relay the two incident grids through
$x$ can supply at most $2h$ sites away from $x$ from the corrected
rows. All other contributions together supply at most $s$ sites
across $Y(x)$. To verify the last count, an $X$ end other than $x$
has tree distances $(2,0),(0,2)$ or $(2,2)$ from $x$. In the
first two cases it belongs to just one incident $X(K)$, and all
its contacts with $Y(x)$ are on the returning line. Each line
other than the assigned one adds at most one site there. In the
last case there is only one contact and the restricted block
costs at least $\lambda_1$ if occupied. Each block was charged
once. Consequently $d(d-1-2h)\le s$, impossible. This argument
does not require consistent restricted decompositions of the
block at $x$ itself.

Choose a common weight-at-most-$t$ fit $f_K$ to each common
data set, and such a fit $f_x$ to the owner's indicated union
including its own block. Fix all ties and arbitrary off-promise
defaults. Emit at $x$ the restriction of
$f_x+\sum_{K\sim x}T_K(f_x+f_K)$. The triple identity and the
vanishing just proved allow replacement of $f_x$ by the truth.
The resulting global answer differs from truth by stabilizers.
The grouped upper bounds at one and two hops apply by merging
rows under this assignment. Proposition~\ref{prop:bench} gives
the physical radius and excludes earlier gain, also jointly
by using the channel of smaller physical radius.

\paragraph{A detector for one branch.}
Use the aligned grouped tensor syndromes of
Proposition~\ref{prop:bench}. Fix one transverse $B$ edge and
grow a subtree in the $A$ tree to depth $j+2$. At the root use
the labels of a minimum $C_A$ word. At every subsequent internal
vertex use the same word, counting the incoming edge among its
labels. Pair each tree edge with the fixed $B$ edge to form
$J=\operatorname{supp}z$. Only the leaves fire. Over the leaves
of one first branch the XOR of the syndrome blocks equals the
nonzero tensor column of its first face. Indeed the two ends see
the same column in aligned coordinates, and internal sums vanish.
Choose a binary linear functional detecting this XOR.

Let $N$ be the union of the grouped check balls of radius $j+1$
about the leaves of that branch. The corresponding unions for
different branches are disjoint. To see this, take the $B$ root
at the common measured $B$ endpoint of all leaves, fixed by their
parity. Backward paths of length at most $j+1$ from these leaves
stay in vertex depths $(2j+3,j+1)$. The sum of depths is
$3j+4\le10<16\le m$. By Lemma~\ref{lem:ffcharts} the lifts of
an intersection would agree, contradicting $A$-distance
$2(j+2)$ between leaves of different branches.

Apply the functional at every block in $N$ and sum to obtain
$x\in\operatorname{row}H\subseteq S^\perp$ with $x\cdot z=1$.
If a face sees any leaf in $2j+1$ grouped Tanner hops, one
measured end is within $j$ check hops of it, hence both ends are
within $j+1$. Both lie in $N$ or both lie outside. Their equal
columns cancel in $x$. Thus $z$ is silent on every view required
by Theorem~\ref{thm:cone-rank}, also before grouping.

For each measured end of an arbitrary output, consider the
corners meeting $J$ in its grouped $j$-ball. Lifting paths from
such corners back to that end stays within $(2j+2,j+1)$, so
all lifts of the end coincide. Each touched corner is specified
by its $A$ coordinate, since the fixed edge and tag determine
its $B$ coordinate. There are at most $1+\Delta^j$ possibilities
in an $A$-ball of radius $j=1,2$, each meeting at most $\Delta$
faces of $J$. The two ends together therefore give restricted
rank at most $2\Delta(1+\Delta^j)$ even after grouping.
The localized rank bound proves both upper estimates.
The lower bound for $L^T_5$ follows from the two-hop owner
by~\eqref{eq:conversion}, with the explicit budgets below.
\end{proof}

By Theorem~\ref{thm:conversion} these same choices give
$L_3^C(o),L_5^T\ge t$ for every owner, for each $t$ satisfying
\eqref{eq:sharp-budget}.
The matching two-check-hop upper bound concerns $o_*$.
Neither the general $(3,5)$ onset nor the $(4,7)$ cubic guarantee
of Theorem~\ref{thm:scalar} needs a universal row.
\paragraph{Explicit scalar radii.}
Take $\Delta\ge115\,000$, ordinary distances at least
$d_0=.106\Delta$, square factor distances at most $.13\Delta$,
and $s_A,s_B\ge.01\Delta$ for DHLV. Use $m_A+m_B=\Delta$ for
DHLV and $m_A=m_B\le.49\Delta$ for PK. Set
\[
 \lambda_0=\Delta/400,\qquad \lambda_1=\Delta/900,\qquad
 d_s=.039\Delta,
\]
\[
 t_{\rm sq}=\left\lfloor\frac{\Delta^3}{5\,000\,000}\right\rfloor,
 \qquad t_{\rm e}=\left\lfloor\frac{\Delta^2}{50\,000}\right\rfloor .
\]
In \eqref{eq:sharp-budget} and in the PK argument, $h$ may be any
upper bound on the minimum line counts for the full-pair correction
arrays and the matrices $Q$, respectively. For a full pair, if a
shortest decomposition has $r$ rows and $l$ columns, put $L=r+l$.
Only crossings can cancel, so its weight $w$ satisfies
\[
 w\ge\max\{\lambda_0 L,\ d_0 L-2rl\}
 \ge\max\{\lambda_0 L,\ L(d_0-L/2)\}.
\]
Thus $w<2\lambda_0(d_0-\lambda_0)=.0005175\Delta^2$ implies
$L<2\lambda_0$. Indeed the first term gives $L<2(d_0-\lambda_0)$,
and the second excludes the interval from $2\lambda_0$ to
$2(d_0-\lambda_0)$.

For square qubits at $t_{\rm sq}$ the full-pair correction costs at
most $s=2t_{\rm sq}/\lambda_1\le.00036\Delta^2$ in weight.
Take $h=2\lambda_0=.005\Delta$. Then
$3s/d_s+3h<.043\Delta$ and $d(d-1-2h)>.01\Delta^2>s$.
This proves the two-hop bound for the designated owner, hence the
$(3,5)$ guarantee for all owners by Theorem~\ref{thm:conversion},
and the $(4,7)$ guarantee by monotonicity.

At $t_{\rm e}$ the DHLV face argument has $h\le.016\Delta$,
so $3h<d'$ and $(d'-2h)(d'-1)>.007\Delta^2>2t_{\rm e}$.
For DHLV vertices $12t_{\rm e}/\min(s_A,s_B)\le.024\Delta<d$.
In either PK channel,
\[
 M\le \frac{4\Delta}{.106\cdot50\,000}<.00076\Delta,\qquad
 |Q|\le2t_{\rm e}+m_A M<.000413\Delta^2.
\]
Again take $h=.005\Delta$. Then $3h<D$,
$2M+4t_{\rm e}/(D-h)<.003\Delta<D'$ and
$D(D-2h-M)>.01\Delta^2>2t_{\rm e}$.

Before flooring, the square bound is at least $.023\Delta^2$,
more than one above the physical ceiling $.13^2\Delta^2/2$.
For both other presentations, Propositions~\ref{prop:dhlvphys}
and~\ref{prop:pkphys} give silent words of weight at most
$2\Delta$ in each channel since $p_i\le m_i$ and $q_i\le\Delta$.
Their physical radii are at most $\Delta-1$, whereas
$t_{\rm e}\ge\Delta$. The gains remain strict under channel minima.

\subsection{A direct parallel estimate at finite degree}\label{sec:ram-growth}
A small mismatch can be a sum of many long lines with almost complete
cancellation on a few grids. We first combine the lines on such grids.
Where two grids share a side, we can move a whole codeword from one end
to the other. Minimizing the sum of their weights makes the covering
radius an upper bound on their remaining overlap.

Rows on an $A$ edge use $W$ and columns on a $B$ edge use $U$.
Write $n=\Delta$ within this subsection only and $N_0=|G|$.
The labels of~\cite[Prop.~12.9]{LV26} agree
with~\cite[Sec.~2.5]{lzdec}. Both side operators between tags
have nonconstant norm at most $2\sqrt{n-1}$, so their composition
on either diagonal has norm at most $4(n-1)$ off constants.

\begin{lem}[Overlap on a shared edge]\label{lem:overlap}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Two vertex arrays on grids sharing an edge admit simultaneous
addition of any word of the line code along that edge. Suppose
no such transfer decreases the sum of their weights. Then the
overlap on the edge is at most the covering radius of the code.
It is also at most the number of transverse lines in any line
representation of either array.
\end{lem}
\begin{proof}
Write $S,J$ for the common ones and the common zeros on the edge.
Transferring $y$ changes total weight by
$2(|J\cap y|-|S\cap y|)\ge0$. Thus $|S|\le|S+y|$, using
indicators, which proves the covering bound. Take $y$ to be the
word along the edge in a representation at either end, zero if
absent. Every site of $S\setminus y$ or $J\cap y$ requires a
separate transverse line at that end. Their count is at least
$|S|$ by the same inequality.
\end{proof}

\begin{lem}[Clearing at zero with few active vertices]\label{lem:zero-clearing}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For $n=\Delta\ge117962$ take a full pair $(U,W)$ from
Lemma~\ref{lem:choose} on the lifts of Lemma~\ref{lem:ffcharts}.
Set $\mu=10^{-9}$ and $h=.00126$. Let a face array $Z$ be a sum
of $E_0\le\mu N_0$ active edge lines. It can be written as a sum
of local line sums on vertex grids with total weight $P$ satisfying
$P-|Z|\le .35839P$. If $Z=0$, the original lines can be cleared
by adding tensors in $U\otimes W$ in both directions using at most
$(1+1/(hn))E_0$ vertices. In particular, for the DHLV face
syndrome of $w$ use $(U,W)=(D_A,D_B)$. At zero,
\[
 w=\partial_1^\top T,\qquad
 |\{v:T_v\ne0\}|\le (1+1/(hn))E_0 ,
\]
where $E_0$ counts occupied edges of $w$.
\end{lem}
\begin{proof}
Combine repeated lines. Adding a tensor at a single vertex to both
its row and column arrays preserves $Z$. Greedily make any such
move strictly reducing the number of active edges until none is
possible, using at most $E_0$ moves. At this point the edges
incident to each individual vertex minimize the line count for
their local sum, since two representations differ by such a tensor.
The choices here are only for the proof.

\paragraph{Choosing centers.}
Among subsets $H$ of vertices maximize the number
of active edges with at least one endpoint in $H$ minus $hn|H|$.
Each center in $H$ has at least $hn$ active edges leaving $H$
by testing removal. At a vertex outside $H$ there are at most
$hn$ active edges staying outside, by testing addition.
Keep these latter edges as individual lines, called the exterior
lines, of total count $m$. Assign each crossing line to its center.
On \emph{every} internal edge of $H$ split its line, possibly zero,
arbitrarily between the two ends into two codewords summing to it.
Let $X_v$ be the sum assigned to $v\in H$ and choose splits
minimizing $\sum_{v\in H}|X_v|$. Compress each $X_v$ locally to
a minimum representation using $s_v$ lines. This last change adds
only a tensor in both directions and leaves each $X_v$ fixed.
We have $m+hn|H|\le E_0\le\mu N_0$.

Put $P=\sum_{v\in H}|X_v|+\sum_{e\ {\rm exterior}}|y_e|$, where
$y_e$ is the individual line. These arrays sum to $Z$. We will prove
\begin{equation}\label{eq:mass}
                  P-|Z|\le \beta P,\qquad \beta=.35839.
\end{equation}
It suffices to pay twice each pairwise intersection, since a site
of multiplicity $j$ loses $j-(j\bmod 2)\le2\binom j2$.
Write $\ell=2/\sqrt n+\mu$. The side operator restricted to sets
of size at most $\mu N_0$ per tag has norm at most $\ell n$,
including the constant term. The analogous diagonal bound is
$4n+\mu n^2$. This follows by centering on each tag and adding
back the rank-one mean. The bounds extend to the symmetric
adjacencies of the disjoint pairs of tags in each direction.

\paragraph{Center pairs.}
Along an edge shared by two centers, minimality of the total
weight under splitting permits Lemma~\ref{lem:overlap}.
Compression leaves these arrays fixed. Thus overlap is at most
$.114n$ and at most the transverse count at either end.
For nonnegative counts $a_v$ supported on $H$, in either direction
$\sum_{vw}\min(a_v,a_w)\le(\ell n/2)\sum_v a_v$, by integrating
the induced edge bound over level sets. Use the transverse counts
capped at $.114n$ in each direction. Thus adjacent centers cost at
most $\ell n\sum_v\min(s_v,.228n)$ including doubling. Opposite
centers cost at most $(4n+\mu n^2)|H|$ by the diagonal bound, counting
both orders within each opposite tag pair.

\paragraph{Exterior lines.}
At exterior vertices with $a,b'$ exterior lines of the two types
we have $2ab'\le hn(a+b')/2$. Summing gives at most $hnm$ for
transverse pairs. Opposing parallel edges with a fixed label
form the transverse side graph on that label, by the aligned
coordinates of the four tags. Its induced bound charges at most
$\ell nm$ for all such pairs together. Both charges include doubling.

For a face containing an exterior edge and a center, one endpoint
of that edge neighbors the center in the transverse direction.
Count such contacts by mixing each direction separately. For
$m_A$ exterior lines on $A$ edges, the vector of their endpoint
counts has squared norm at most $2m_Ahn$. Each side from such an
endpoint to a center specifies one face per incident exterior
$A$ edge. Including $B$ edges and doubling, the cost is at most
\[
  2\ell n\sqrt{2hn|H|}(\sqrt{m_A}+\sqrt{m_B})
 \le Bnm+\frac{4\ell^2h}{B}n^2|H|,\qquad B=.106\beta-h-\ell>0.
\]
The exterior budget $\beta\sum |y_e|$ pays all $m$ terms by distance.

\paragraph{Exceptional centers.}
If $s_v<hn$, compression must have added a nonzero tensor at $v$,
as the initial crossing edges alone number at least $hn$.
Apply that tensor instead at $v$ to the terminal list from
greedy descent, before splitting. If the old and new incident
counts are $d,d'$, then $d'\ge d$ by single-vertex minimality,
and $d+d'\ge2\cdot .106n$ by the two
factor distances of a nonzero tensor. But $d'\le s_v+\deg_H(v)$
since the lists agree on crossing edges. Thus $\deg_H(v)>(.106-h)n$.
The internal adjacency has norm at most $2\ell n$ by adding the
two directions. Applying it to the indicator of $H$ bounds the
number of exceptions by $\xi|H|$, where $\xi=(2\ell/(.106-h))^2$.

\paragraph{Paying for intersections.}
Put $u=s_v/n$, $w=|X_v|/n^2$.
The unused adjacent-pair budget at $v$ in units of $n^2$ is
$\beta w-\ell\min(u,.228)$. If $w<.003816$, then $u<.212$.
Use $w\ge u(.106-u/2)$ through $.164$ by subtracting twice the
possible crossings, then the last bound of Lemma~\ref{lem:choose}
through $.212$. Both resulting bounds on the unused budget are
concave on their intervals. It suffices to test $0,h,.164,.212$,
using both expressions at $.164$. For $w\ge .003816$ use the cap.
The budget is nonnegative everywhere and at least
\[
  F=\min\{h[\beta(.106-h/2)-\ell],\ .003816\beta-.228\ell,\ .0001\}
\]
unless exceptional. In fact the tests at $.164,.212$ exceed
$.0001$ using $\ell<.005824$. The remaining charges fit since
\begin{equation}\label{eq:test4}
 (1-\xi)F> 4/n+\mu+4\ell^2 h/B .
\end{equation}
At $n=117962$ substitute $2/\sqrt n$ rounded upward to $10^{-15}$
and cross multiply. The difference is positive, whereas even
rounding downward at $117961$ gives a negative difference.
The real crossing is between $117961.796$ and $117961.797$
by the same directed tests. All margins improve with $n$.
This proves~\eqref{eq:mass}
for $n\ge117962$. At zero, $P=0$, so there are no exterior lines
and the two precompression arrays at each center agree, hence are a
tensor. Adding one such tensor per center clears the terminal
list because the two pieces of every split line recombine.
Including the initial descent, this costs at most
$E_0+|H|\le(1+1/(hn))E_0$ vertices. In DHLV each clearing tensor
is uniquely $H_A^\top T_v H_B$ by full row rank. Its two
families of lines change the edge coefficients by exactly the
vertex coboundary. Combine repeated moves at each vertex and use
injectivity of $H_e^\top$ to obtain the stated formula.
\end{proof}

\begin{lem}[Four-phase contraction]\label{lem:short-sweep}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Under the hypotheses of Lemma~\ref{lem:zero-clearing}, a
four-color sweep of Section~\ref{sec:lz-audit} with acceptance
fraction $b=1/7$ reduces the weight to at most $63|Z|/64$.
It uses the same hops, maximum-weight rule and number of phases.
\end{lem}
\begin{proof}
Use the decomposition and bound~\eqref{eq:mass} of
Lemma~\ref{lem:zero-clearing}.
Let $D$ be the union of supports of all updates. Take any summand
$X$ counted in $P$, locating an exterior line at either endpoint.
At that vertex, let $z$ be the update chosen, possibly zero.
As in the maximization argument of~\cite[Lem.~18, pp.~28--29]{lzdec},
\[
 |(Z\setminus D)\cap X|\le(1+b)|X|/2 .
\]
Otherwise after the update the move $X$ gives gain greater than
$b|X|$, because those bits survive. Thus $z+X$ would have been
legal at the original decision and strictly heavier than $z$ since
over half of $X$ avoids $D$. Same-color grids are disjoint.
Summing over all summands, even if several use one vertex, gives
\[
 |D|\ge |Z|-(1+b)P/2\ge |Z|/(64b),
 \qquad \beta\le 1-\frac{1+b}{2(1-1/(64b))}=\frac{143}{399}.
\]
The net gain is at least $b|D|$.
\end{proof}

The original acceptance $b=1/2$ works by the same proof for
$n\ge500000$ with $\beta=.225<7/31$ and $\ell\le .003$.
The $.212$ endpoint then exceeds $.0002$ and~\eqref{eq:test4}
still holds. In general the permitted $\beta$ on the right above
is maximized over $b>1/64$ at $b=(1+\sqrt{65})/64$ by differentiation.
Thus even discarding all other costs, the cap test for this
specific argument requires $n>(.456/(.003816\max_b\beta(b)))^2$,
where $\beta(b)$ denotes that right hand side before specialization.
This limitation concerns the proof, not code families.

\begin{prop}[Exact onset for the DHLV face channel]\label{prop:dhlv-exact}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
Take the DHLV matrices of Lemma~\ref{lem:choose} on the lifts of
Lemma~\ref{lem:ffcharts} with $m\ge16$ even, $q$ odd and
$\Delta=q+1\ge117962$. In the $X$ channel every incident assignment
satisfies
\[
 \mu_2=w_V=q_A+q_B,\qquad
 \tau_C(o)=2,\qquad \tau_T\in\{3,5\}.
\]
This includes every level of the tower at $\Delta=117974$.
\end{prop}
\begin{proof}
\emph{The physical minimum.}
Write $h=.00126$ for the clearing parameter.
For a nonzero vertex matrix with $c_1$ nonzero columns and $c_2$
nonzero rows, its weight contribution in
Proposition~\ref{prop:xmin} is a sum of $c_1$ word weights in
$D_A$ and $c_2$ in $D_B$. For $c_1+c_2\ge10$ this costs at least
$10d'>1.06\Delta$. For $3\le c_1+c_2\le9$ the larger count is at
least two, the smaller at most four. Each word on the more
numerous side is a sum of at most four rows, so the cost exceeds
$(2\cdot .45+.106)\Delta=1.006\Delta$. A single matrix entry
therefore attains the minimum $w_V=q_A+q_B\le\Delta$.

Take a minimum nonzero silent $w$. Since $N_0>\Delta^5$ by the
group order, even $9\Delta^3<\mu N_0$ for $\mu=10^{-9}$.
By Lemma~\ref{lem:zero-clearing}, $w=\partial_1^\top T$ on
$k\le\Delta+1/h<\Delta+794$ active vertices. Use just the
incidence count in the proof of Proposition~\ref{prop:xmin},
independently of its cochain hypothesis. With $\lambda=2\sqrt q$,
\[
 |w|\ge k(2d'-2\lambda-\Delta k/N_0)>k\Delta/5 .
\]
Indeed $.212-4/\sqrt\Delta-(\Delta+794)/\Delta^5>.2$ throughout.
At $\Delta=117974$ one has $d'\ge12506$ and $2d'-2\lambda>23638$.
Thus $1\le k\le4<d'$. Discarding internally paired positions as
in that proof gives $|w|\ge k(1-(k-1)/d')w_V\ge w_V$.

\paragraph{Hiding a discrepancy from the assigned owner.}
Exchange axes if needed so that $q_B\le q_A$. Let $S_j$ be the support
of a lightest row $j$ of $H_B$. At vertical depth zero choose a horizontal
edge $e=uv$, rooting the horizontal tree at $u$. Fix the actual
owner $f_0=(e,b_0)$ of bit $(e,j)$, so $b_0\in S_j$.
Form $J_2$ by setting bit $j$ on copies of $e$ at the vertical
vertices
\[
 \varnothing,\qquad (b)\quad(b\in S_j),\qquad
 (b_0,b')\quad(b'\in S_j\setminus\{b_0\}).
\]
Its weight $2q_B$ is at most $\mu_2\le2(P_\infty(X)+1)$.
A face fires exactly across a vertical edge with label in $S_j$
joining a selected vertex to an unselected one, over $e$. These
are the $q_B-1$ forward edges at each first child other than
$b_0$ in $S_j$, and the $q_B-1$ forward edges at each selected
grandchild. No fired face uses the root or $(b_0)$.

The entire check ball $B_1^C(f_0)$ is silent. The same holds
for every face through any other horizontal edge at vertical
depth zero with horizontal endpoints through depth five. Indeed
a neighbor across a horizontal side retains the horizontal
tree edge, so could fire only for $e$. At $f_0$ both horizontal
sides are at vertical vertices avoided by all fired faces.
A neighbor across a vertical side retains a vertical tree edge
incident to the root, also excluding a firing. All these comparisons
are inside the depth-six chart, since a face neighbor requires at
most one extra step on either axis.

Split $J_2$ into two errors of weight $q_B$. If a one-hop
policy succeeds through $P_\infty(X)+1$, its output difference
$\Delta_{\rm out}$ vanishes at $(e,j)$ and on all the other
horizontal edges just considered, whatever their owners.
Then $w=\Delta_{\rm out}+J_2\in S_X$, with $w_{(e,j)}=1$.
Only owners within one hop of a fired face can change any bit.
There are $2(q_B-1)^2$ fired faces, each has at most
$1+4(\Delta-1)$ faces in its ball, and each owner writes on at
most four edges. Hence $w$ occupies
\[
 E_0\le 2q_B+8(q_B-1)^2(1+4(\Delta-1))<9\Delta^3
\]
edges. By Lemma~\ref{lem:zero-clearing} it has a vertex
representation $\partial_1^\top T$ with
\[
 |\operatorname{supp}T|
 \le (1+1/(h\Delta))E_0 <9.1\Delta^3
 <(d'_A-1)^4<(d'_A-1)^5 ,
\]
where support counts vertices and $d'_A-1>.105\Delta$.

At any nonzero vertex matrix, $H_A^\top T_v$ contributes
nontrivially on at least $d'_A$ horizontal edges. Away from
$e$, every forward contribution in the indicated horizontal
tree must be canceled by a nonzero matrix at its other end.
Starting at $u$ and excluding $e$ gives at least $d'_A-1$
children per active vertex through five levels if $T_u\ne0$.
Starting at $v$ gives four further levels if $T_v\ne0$.
Distinct branches have distinct endpoints by the chart.
The support bound rules out both possibilities, contradicting
$w_{(e,j)}=1$.

Thus $L^C_1(o)\le P_\infty(X)$ for every owner, and
$L^T_1=L^T_2\le\min_o L^C_1(o)\le P_\infty(X)$
by~\eqref{eq:conversion}. Theorem~\ref{thm:fan} at $t_{\rm e}$
supplies the matching check onset and the five-hop Tanner bound.
\end{proof}

\paragraph{Linear cutoffs.}
Set $A=\mu N_0$, $k=\kappa_0$ and restore $n$ as the blocklength.
Use the maximum-weight sweep of Lemma~\ref{lem:short-sweep}
with $b=1/7$. For an initial weight $|Z_0|$, all updates
in any prefix together use at most $7|Z_0|/(k\Delta)$ lines
by telescoping. Hence it suffices for the initial representation
plus this allowance to cost at most $A$. The following caps are
rounded down, each in its own channel.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Input & Initial lines at most & $|Z_0|$ at most & Cap before flooring\\
\midrule
Square & $4t/(k\Delta)$ & $2t$ & $T=k\Delta A/18$\\
DHLV faces & $t$ & $\Delta t$ & $A/(1+7/k)$\\
DHLV vertices & $(4\Delta+2)t$ & $2\Delta t$ & $A/(4\Delta+2+14/k)$\\
PK & $4t'/(k\Delta)$ & $2t'$ & $T/(1+\Delta^2)$\\
\bottomrule
\end{tabular}
\end{center}
Here $t$ is the input weight bound and $t'=(1+\Delta^2)t$.
These are the initial representations of Sections~\ref{sec:lz-audit},
\ref{sec:dhlv-transfer} and~\ref{sec:pk-transfer}. The cap and
the sweep proof replace the continuation and distance assumptions
in those schedules. Their communication costs and final maps stay
unchanged. We verify equivalence at zero separately.

For square qubits each initial line belongs to exactly one
measured endpoint. Together with the increments, the lines read
at a single measured tag sum to the answer plus truth, by the
formulas for $C_j,R_i$. Clearing at a measured vertex changes this
sum by zero since it adds both directions or neither. Clearing at
the opposite parity adds one copy of a tensor, a stabilizer.
Thus the answer succeeds. In PK the projection to a face error of
weight at most $t'$ and the lifting of every stabilizer of this
form are exactly those in Theorem~\ref{thm:pk-schedule}.

For DHLV faces, clearing the lines $H_e^\top x_e$ plus increments
by Lemma~\ref{lem:zero-clearing} changes the corresponding
coefficients by coboundaries, by injectivity of the transposes.
For DHLV vertices use the witnesses $P_v$, lifts $l_e$ and updates
$z_e$ of Theorem~\ref{thm:dhlv-schedule}. At zero mismatch the lines
$l_e+P_v[e]+P_w[e]+z_e$ for $e=vw$ can be cleared. Absorb the clearing
tensors in $K_A\otimes K_B$ into the $P_v$ to obtain $P'_v$, leaving
their edge images unchanged. Then $l_e+z_e=P'_v[e]+P'_w[e]$.
The integration $W_v$ in that decoder differs from $P'_v$ by
a common bit around each face. Those bits form a global face array
whose boundary equals the output plus truth. This proves equivalence
without a prior distance estimate.

\begin{thm}[Good families with scalar checks]\label{thm:families}\hspace{.2em}\status{Unconditional}\par\nobreak\noindent
For the lifts of Lemma~\ref{lem:ffcharts} with even $m\ge16$, odd $q$ and
$\Delta=q+1\ge117962$ there are good CSS LDPC families in all
three presentations. At $\Delta=117974$ the tower of
Section~\ref{sec:arithmetic} over $\mathbb F_{117973}$ satisfies
both Ramanujan bounds and the depth-six chart condition starting
at $h=0$ ($m=16$). From this first level the families have
the scalar bounds of
Theorem~\ref{thm:scalar} for every incident assignment.
Square qubits have $p=\Theta(\Delta^2)$ and also satisfy
Theorem~\ref{thm:sharp-scalar}. In both other presentations each
channel has $p=\Theta(\Delta)$. In particular for DHLV faces
$\mu_2=q_A+q_B$, $L^C_2(o)=\Theta(\Delta^2)$,
$\tau_C(o)=2$ and $\tau_T\in\{3,5\}$ for every incident owner.
All three families admit exponential growth of guaranteed radius
with rounds up to a positive linear cutoff at fixed degree.
\end{thm}
\begin{proof}
Fix $q$ and take any even $m\ge16$ with the choices of
Lemma~\ref{lem:ffcharts}. In particular, for $q=117973$ or
$3^{11}$ the identities $P_h(\pm1)=1$ give square determinants
and the Morgenstern conjugations apply. The chart inequality
$14<m_h$ holds even for the first polynomial.
Odd $q$ gives even $\Delta$, as required by Lemma~\ref{lem:choose}. The square factors, the DHLV pairs
$(D_A,D_B),(K_A,K_B)$ and the PK pairs $(K_A,D_B),(K_B,D_A)$
all have complementary dimensions and satisfy the distance and
product expansion requirements, including after dualizing.
The square rate is at least $(1-2k_0/\Delta)^2$.
The two counts in Section~\ref{sec:pk-transfer} each leave at
least $N_0(\Delta-2k_0)^2$ logical qubits. Weights and degrees
are bounded at fixed $\Delta$. The physical and scalar claims
follow from Propositions~\ref{prop:bench}, \ref{prop:dhlvphys},
\ref{prop:pkphys}, \ref{prop:dhlv-exact} and
Theorems~\ref{thm:scalar}, \ref{thm:sharp-scalar}. The explicit radii above give the assertions with floors.
Use the preceding caps with Theorem~\ref{thm:integer-sweep},
taking $M$ from the weight column divided by $t$, and $\rho=63/64$.
Each cap grows linearly in length with fixed degree. Success
through the smaller cap $T_*$ in both channels implies
$d_{\rm Q}>2T_*$, since otherwise splitting a nontrivial silent
word gives two inequivalent errors of weight at most $T_*$ with
the same syndrome.
\end{proof}

\paragraph{Size of the first gain.}
At $\Delta=117974$ the floor for square qubits is $328389233$.
The physical ceiling is at most
$b(\lfloor .13\Delta\rfloor^2)=117596447$. This gives at least
$210792786$ additional errors at two check hops for $o_*$, or
three check and five Tanner hops under arbitrary incident ownership.
For DHLV and PK the floor is $278357$ against a ceiling of at most
$117973$. This gives a gain of at least $160384$ at each applicable
budget in Theorem~\ref{thm:scalar}. At $h=0$ write
$N_0=117973^{16}(117973^{32}-1)/2$ and $k_0=57807$.
Counting faces, edge coordinates and vertex coordinates as
appropriate gives the first blocklengths
\[
 n_{\rm sq}=\Delta^2N_0,\qquad
 n_{\rm DHLV}=2\Delta^2N_0,\qquad
 n_{\rm PK}=(\Delta^2+4k_0^2)N_0 .
\]
For faces the sharper identity $q_A+q_B\le\Delta$ gives a
physical ceiling of $58986$, hence at least $219371$ additional
errors. These specify the size of an existence construction. The local
matrices have not been enumerated.

\paragraph{Proof of Lemma~\ref{lem:square-core}.}\label{sec:core-proof}
Use the selected bases in Theorem~\ref{thm:families}. A nonzero
silent word meets a measured corner in a nonzero array in the
sum of the two line spaces. Fewer than the smaller factor distance
occupied slots would have independent parity columns on both
projections, which makes their tensor syndrome injective.
This proves the stated minimum. We verify that three additional
properties can hold simultaneously.

\emph{Expansion.} On either diagonal the faces are edges of a
bipartite graph of degree $d_0=\Delta^2$ between two corner tags.
Composing the side operators of Lemma~\ref{lem:ffcharts} gives
mean-zero norm at most $4q$ between tags. For its real unsigned
incidence matrix $B$, $BB^\top=d_0 I+\mathrm{Adj}$. Thus
$B^\top B$ has simple top eigenvalue $2d_0$ and all others at
most $d_0+4q$. The graph on faces meeting at a diagonal endpoint
has Laplacian $2d_0 I-B^\top B$, since distinct faces share at
most one such endpoint by the charts. The gap
$d_0-4q=(\Delta-2)^2$ applied to centered indicators gives
uniform edge expansion. The full face graph contains this graph
and has degree at most $4(d_0-1)$.

\emph{Local generation.} Root at a corner of the central face.
Faces at distance $u$ have corners within depth $u+1$ in each tree.
For fixed radius $s$, Lemma~\ref{lem:ffcharts} eventually supplies
charts through depth $s+3$ at every root. A face ball is a product
of finite edge balls in the two line graphs, since a step can move
on either or both axes. Write $U,V$ for the binary spaces on the
two finite edge sets. Let $U_j$ impose the first factor code at
every vertex of parity $j$ on that axis, extending by zero on
missing edges. Define $V_j$ similarly. A nonempty finite forest
has a leaf, so distance at least two gives
$U_0\cap U_1=V_0\cap V_1=0$.

Take measured parities $01,10$. Since stars of one parity partition
the edges on each axis and transverse labels agree, the checks at
one tag impose the kernel of the tensor of the two direct sums of
restricted parity maps. Silence therefore means membership in
\[
 (U_0\otimes V+U\otimes V_1)\cap(U_1\otimes V+U\otimes V_0)
 =U_0\otimes V_0+U_1\otimes V_1 .
\]
Complete the disjoint subspaces on each axis to direct sums to
obtain the equality. The right side is generated by corner tensors
in the ball, using shortened codes at the boundary. Dualize and
exchange tags for the other channel. The same argument on a
product of two stars already applies at $m=16$. At a stabilizer
corner it gives precisely that corner's tensor space, as the leaf
constraints kill the other summand.

\emph{Indecomposability.} For even $D=\Delta\ge115000$, sample a
dimension-$k$ square factor $C$ as in Lemma~\ref{lem:choose},
uniformly subject to
$\langle\mathbf1\rangle\subset C\subset\mathbf1^\perp$.
In $\mathbf1^\perp/\langle\mathbf1\rangle$, graphs of linear maps
from a fixed $(k-1)$-space to a complement give at least
$2^{(k-1)(D-k-1)}$ choices. For a fixed split into lengths $D_i$
and dimensions $k_i$, the binary Gaussian binomial bound gives
at most $16\,2^{\sum_i k_i(D_i-k_i)}$ split spaces. Indeed the
factor in excess of $2^{k_i(D_i-k_i)}$ is bounded by
$\prod_{j\ge1}(1-2^{-j})^{-1}<4$.
If the factor and dual have distances greater than $.106D$, the
same holds on each part by extension by zero, ruling out zero
and full parts. Singleton in both directions gives
$k_i,D_i-k_i\ge .106D-1$. Thus the exponent loss is
\[
 k(D-k)-\sum_i k_i(D_i-k_i)
 =k_1(D_2-k_2)+k_2(D_1-k_1)\ge2(.106D-1)^2 .
\]
Summing over coordinate sets and $k_1$, the probability of a
split \emph{and} the distance bounds is at most
\[
 16(D+1)2^D\,2^{D-1-2(.106D-1)^2}<2^{-.02D^2}
\]
per factor, since $.106D-1\ge.105D$ and $D+1\le2^D$.
Duality preserves a split. Before conditioning, the total failure
bound including Lemma~\ref{lem:choose} is therefore below
$.15+.001+2\cdot2^{-.02D^2}<1$.

A coordinate projection preserving both quantum spaces preserves
each corner tensor space by the star calculation. Project
$\mathbf1\otimes v$ for every $v$ in the second factor. Each row
must remain in that factor, so its coordinate projection preserves
the factor. By indecomposability each row stays whole or is
discarded whole. The column argument is identical, hence each
star stays whole. Connectedness forces the projection to be trivial.
\hfill$\square$

\subsection{Hypergraph products}
For the construction of \cite{tz} let $A,B$ be full-row-rank classical LDPC checks of comparable
lengths with positive rates and relative distances.
For $Z$ errors the syndrome on the two arrays is $AP+UB$,
and stabilizers are $(YB,AY)$. If the syndrome is zero and
$|P|<d(\ker A)$, then $Pv=0$ for every $v\in\ker B$ by the distance
of $\ker A$. Thus $P=YB$ and full row rank gives $U=AY$.
Conversely a minimum word of $\ker A$ in a column $j$ with
$e_j\notin\operatorname{row}B$, and $U=0$, is logical.
Transposition exchanges $A,B$ for $X$ errors. This proves the
distance order since the quantum length is quadratic in a factor
length. A bounded-weight stabilizer bounds $p$ in each channel,
so both onset intervals are bounded.

\section{Exact finite examples}\label{sec:toys}

We test scalar measured rows in both channels. All checks in the
lists below are retained, including dependent ones. The examples
specialize the complexes of~\cite{dhlv,pk} to small parameters.
They test the model and the first strict gain. They carry no
expansion or asymptotic goodness claim.

\paragraph{An edge-qubit square complex.}
In the fourfold construction of~\cite{dhlv} take $G=\mathbb Z/5$,
$A=(1,-1)$ and $B=(2,-2)$. Here only, the tag coordinates are listed in the opposite order to Section~\ref{sec:lz-audit} so that $A$ changes the first bit. Both local encoders send $x$ to $(x,x)$.
The face $(g,a,b)$ has corners
\[
 (0,0,g),\quad(1,0,g+a),\quad(0,1,g+b),\quad(1,1,g+a+b).
\]
The degree-one coordinates are its edges, shared between adjacent
faces. The vertex map writes the sum of the two endpoint bits
on each edge, and the face map sums the four edge bits.
Thus $H_X$ consists of stars and $H_Z$ of boundaries.
The grid map $(x,y)\mapsto(x\bmod 2,y\bmod 2,x+2y\bmod 5)$
identifies the quotient in Section~\ref{sec:owners} with this complex.
Order vertices lexicographically and faces by $g$ and then the
displayed list indices. Use the first incident row for ownership.

\paragraph{Two cyclic lifted products.}
Take the two length-one complexes over
$R=\F[u]/(u^m-1)$ given by multiplication by $a,b$.
Their lifted product~\cite{pk} has the form
\[
 R\xrightarrow{\binom{b}{a}}R^2\xrightarrow{[\,a\ \ b\,]}R .
\]
Multiplication by $u$ sends basis index $j$ to $j+1\bmod m$.
With binary multiplication matrices $A,B$ take
$H_X=[A\ B]$ and $H_Z=[B^\top\ A^\top]$. Commutation follows
from $AB+BA=0$. Use increasing row indices starting at zero.
The first instance uses $(m,a,b)=(13,1+u,1+u^5)$.
The second uses $(9,1+u+u^2,1+u^2+u^7)$, giving row weight six.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
Instance & $(n,k)$ & $\mu$ & $d_{\rm log}$ & $(P_\infty,L_\infty)$
& $(L^C_j)_{j=0}^3$ & $(L^T_j)_{j=0}^6$\\
\midrule
Edge qubits & $(40,2)$&4&6&$(1,2)$&$(0,1,2,2)$&$(0,1,1,2,2,2,2)$\\
Lift $13$ & $(26,2)$&4&5&$(1,2)$&$(0,1,2,2)$&$(0,1,1,2,2,2,2)$\\
Lift $9$ & $(18,4)$&4&4&$(1,1)$&$(0,1,1,1)$&$(0,1,1,1,1,1,1)$\\
\bottomrule
\end{tabular*}
\end{center}
Each entry holds in the $X$ and $Z$ error channels separately.
The length-$18$ example shows why a displayed check weight cannot
be substituted for the minimum silent weight. Here an undetectable
logical word is already shorter than a displayed check.
On adding the two redundant rows of Proposition~\ref{prop:owners}
to the edge example, the canonical check sequence becomes
$(0,2,2,2)$ in each channel. The even-endpoint assignment restores
$(0,1,2,2)$ for $Z$ errors. The Tanner sequence stays unchanged.

\paragraph{Exactness of the computation.}
The standalone script \texttt{anc/verify\_toys.py} uses integer
bit vectors and binary elimination. For the two central minima, group
the ball of weight $w$ by syndrome. Within each group enumerate every
pairwise difference. These give exactly the nonzero silent vectors
through weight $2w$ when the pairs are distinct, by splitting supports.
Test membership in $S$ with a basis of $S^\perp$. Increase $w$ until
both minima are certified. The script reports a support for each.

For a fixed list of views $V_q$, give every distinct pair $(q,v)$ of
output and attained local syndrome its own unknown $y_{q,v}$.
For every $|e|\le t$ and every basis row $h$ of $S^\perp$ impose
\[
 \sum_{q:h_q=1} y_{q,(He)|_{V_q}} = h\cdot e .
\]
Necessity follows by reading any decoder's truth tables. Conversely,
a solution defines the output functions on every attained view,
and $S^{\perp\perp}=S$ proves success. This tests arbitrary
deterministic policies, including nonlinear ones. On success the
script solves by back substitution and replays the table on every
error in the ball. On failure elimination has produced $0=1$.
The search stops at the first failed weight, trying the two halves
of a minimum logical word first when that obstruction is available.
For the two positive examples the last successful ball contains
$821$ and $352$ errors per channel, respectively. The script
also constructs both graphs independently and tests the view
identities and inclusions of Theorem~\ref{thm:conversion}
at every tabulated pair of radii.

\subsection{Checking the chart boundary in small fields}
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llp{.62\linewidth}@{}}
\toprule
Field & Places & Exact computation\\
\midrule
$\mathbb F_{3^4}$ & $1,-1$ &
$32$ basis identities. In the separate DELLM example the
generator orders are $41$ and $2$. All four matched products coincide.\\[5pt]
$\mathbb F_{4^4}$ & all three &
$75$ basis identities. The generators are conjugate involutions.
Each pair of lists satisfies 2-TNC.\\[5pt]
$\mathbb F_{3^{16}}$ & $1,-1$ &
The two words of Proposition~\ref{pr:sharp-level} give distinct
depth-eight path pairs with one image.\\
\bottomrule
\end{tabular*}
\end{center}

\noindent\textbf{Two-letter differences.}
Within a list with common determinant $d$, use
$U_a\operatorname{adj}(U_b)/d$ for $a\ne b$.
In the first two fields, the trace sets up to sign are disjoint
between places, proving 2-TNC at every root for the two-place lists.

\smallskip\noindent\textbf{Recovering the exceptional root.}
For the lifts $S,T$ after the sign change in
Proposition~\ref{pr:sharp-level}, take $B_S=(v,Sv)$ and
$B_T=(w,Tw)$. By Cayley--Hamilton, $G=B_S\operatorname{adj}(B_T)$
satisfies $SG=GT$ when both bases are invertible. The verifier
uses $v=(1,0)^{\mathsf T}$ and varies $w=(1,\theta^j)^{\mathsf T}$
until $\det G$ is a nonzero square. It checks both path images
at $g=[G]$ over $\mathbb F_{3^{16}}\subset\mathbb F_{q^{16}}$ for $q=3^e$ in that proposition.

\subsection{The first level at side degree 117974}
We check the side graphs and the chart of
Theorem~\ref{thm:families} on the same quotient.
With $q=117973$ and $P_0(t)=t^{16}-t^4-t^3+t+1$, the verifier
\texttt{anc/verify\_start.py} computes the Frobenius orbit of
$\theta=t\bmod P_0$. For each $\rho=\pm1$ the orbit of
$1-\theta/\rho$ has length $16$ and product one. Over the quadratic
extension, the script enumerates the solutions to
$a^2-2b^2=\rho^{-1}$ and checks the identity $C_\rho M_\beta
=U_\alpha C_\rho$ for every $\alpha=a+bi$. This gives $117974$
identities in each direction. Clearing the trace denominators by
$(1-t^2)^7$ gives fifteen polynomials of degree at most fourteen.
Their coefficient matrix has rank fifteen over $\mathbb F_q$.

\paragraph{Size and recovery at this level.}
Write $N_0=|\mathrm{PSL}_2(\mathbb F_{q^{16}})|$. The dimension
lower bound in each row is $2360^2N_0$. The radius column gives
a simultaneous guarantee for every incident owner at the indicated
check and Tanner budgets. For the square row we use the strengthened
estimate of Theorem~\ref{thm:sharp-scalar}.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Presentation & Length divided by $N_0$ & Check & Tanner & Radius at least\\
\midrule
Square & $13\,917\,864\,676$ & 3 & 5 & $328\,389\,233$\\
DHLV faces & $27\,835\,729\,352$ & 2 & 5 & $278\,357$\\
DHLV vertices & $27\,835\,729\,352$ & 5 & 9 & $278\,357$\\
PK, either channel & $27\,284\,461\,672$ & 4 & 9 & $278\,357$\\
\bottomrule
\end{tabular*}
\end{center}
The same verifier checks the four cap floors and the first integer
above each cap against the line budgets. It evaluates the scalar
radii by integer division. The spectral inference uses Morgenstern's
theorem and the local checks are supplied by Lemma~\ref{lem:choose}.
Neither step requires storing a graph of this order.

\subsection{The tapered strip and its separating circuit}\label{sec:finite-strip}
Take a seven-qubit seed with identical $X$ and $Z$ generators given by the three coordinate functions on the nonzero points of $\F^3$. Use the first two points in increasing binary order as ports, $q=1$, $B=50$. The widths sum to $124$. The $303$ encoded blocks and $100$ bare sites give $2{,}221$ sites in all.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Exact quantity & $X$ errors & $Z$ errors\\
\midrule
Rank of measured matrix & 1,110 & 1,110\\
Largest row weight / site incidence & 15 / 5 & 15 / 5\\
Minimum silent weight / logical distance & 4 / 9 & 4 / 9\\
Central physical / logical radius & 1 / 4 & 1 / 4\\
First gain in check / Tanner hops & 3 / 7 & 3 / 7\\
Weight of one minimal logical containing all prefixes & 209 & 209\\
\bottomrule
\end{tabular}
\end{center}

The two binary ranks leave one encoded qubit. In either channel projection to the seed uses disjoint encoded blocks, including the terminal block in the affected probe. Each nontrivial projection uses at least three active seed points, each costing at least three qubits. A weight-three seed logical avoiding both ports lifts at cost nine. Projection is an isomorphism because this witness has nonzero image and both quotients have dimension one. The proofs of the two clocks apply directly using the finite distances and prefix parities.

Both fundamental graphs are connected. Every displayed row has a one-dimensional space of stabilizers of its type supported inside it. A separate restricted rank check proves minimality of the two long logicals. For all $50$ prefix lengths the syndrome has weight one and the disjoint parity tests certify minimum cost. Breadth-first distances to the nearest tip output, minimizing over all incident owners or over all tip sites, are exactly $m-1$ and $2m-1$ for prefix length $m$, including with opposite relays.

\paragraph{Testing the separating circuit.}
In each strip take all sites on levels $9$ through $42$, including full inner blocks. Although these $566$ sites exceed the minimum distance, both restricted kernels equal the supported stabilizer spaces by rank. The entropy is three bits. The crossing supports occupy $40$ sites. Binary elimination gives a circuit of $48$ controlled-NOTs before routing, each with a path of length at most two inside this union. The output entropy on the region is zero, while the remaining code still encodes one qubit. In the separated region the twelve centered runs on levels $25-a$ through $25+a$, $1\le a\le12$, have two syndrome defects each. The nearest defect is exactly $a$ check hops or $2a+1$ Tanner hops from the central parity outputs, with or without opposite relays. This tests an interior cut independently of the endpoint gate.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\filldraw[fill=black!4,draw=black!35,rounded corners=3pt] (0,0) rectangle (14,1.2);
\fill[black!10] (2,0) rectangle (12,1.2);
\foreach \x in {2,12}{
  \fill[black!22] (\x-.27,0) rectangle (\x+.27,1.2);
  \draw[black,densely dashed] (\x,-.14)--(\x,1.34);}
\foreach \x in {0.5,1,...,13.5}{\draw[black!38] (\x,.45)--(\x,.75);}
\draw[black!70] (.35,.6)--(13.65,.6);
\draw[black,ultra thick] (4.25,.6)--(9.75,.6);
\foreach \x in {4,10}{\filldraw[fill=white,draw=black,line width=.85pt] (\x-.11,.49) rectangle (\x+.11,.71);}
\draw[black,very thick] (7,.15)--(7,1.05);
\draw[black,<->] (2,1.68)--(12,1.68);
\node[above] at (7,1.68) {detached fixed state on 566 qubits};
\node[below] at (2,-.16) {9};
\node[below] at (12,-.16) {42};
\node[below] at (7,-.16) {level 25};
\node[above] at (4,.79) {defect};
\node[above] at (10,.79) {defect};
\node[above] at (1,.76) {tip};
\node[above] at (13,.76) {seed};
\end{tikzpicture}
\caption{Interior separation in the finite example, schematically. The two narrow shaded bands contain the separating gates. A centered run (heavy segment) has odd overlap with the middle parity. Both syndrome defects lie outside the view of its writers at short times.}
\end{figure}

\section{Comparison across presentations}\label{sec:taxonomy}

\begingroup
\small
\noindent
Write $p=P_\infty=b(\mu)$ and $l=L_\infty=b(d_{\rm Q})$ for the
two channels together, taking the smaller silent weight and the
smaller logical distance separately. A row marked $X$ or $Z$ uses
only that channel and its own threshold. The first times $\tau_C,\tau_T$
refer to $L>p$. Take the first incident measured row in a fixed order
unless a block or another owner is specified. All interval bounds for
scalar checks below hold for every incident assignment. Assume positive
encoded dimension, and $l>p$ except where indicated. Put
\[
 U_C=2p+1,\qquad U_T=4p+3,\qquad
 F_C(r)=\min\{l,\lfloor(r+1)/2\rfloor\},\quad
 F_T(r)=\min\{l,\lfloor(r+1)/4\rfloor\}.
\]
Tanner times in finite intervals are odd. If $l=p$, both times are
infinite. For $l>p$ the universal guarantees are $L_r^C\ge F_C(r)$
and $L_r^T\ge F_T(r)$ by Proposition~\ref{prop:component-gluing}.
Upper bounds are the central cap and Theorem~\ref{thm:cone-rank}.
The exact finite test is~\eqref{eq:policy}.

\medskip
\noindent\textbf{Uniformity across degrees.}
Table 11 uses a different quantifier for a fixed family and for a
collection of families. For $t=p+1$ and $2t<d_{\rm Q}$, the following
results apply to scalar checks with every incident assignment.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.42\linewidth}llp{.24\linewidth}@{}}
\toprule
Condition & $\tau_C$ & $\tau_T$ & Source\\
\midrule
Patch inverse at $2b-1$, $\widetilde\sigma_R\ge t$ &
$\le3b+2$ & $\le6b+3$ & Thm.~\ref{thm:patch}\\
Same inverse, $\widetilde\sigma_R\ge\alpha t$ &
$\le J$ & $\le 2J-1$ & Eq.~\eqref{eq:packed}, $m=\lceil\alpha t\rceil$\\
Expanding site graphs, local inverse at all fixed radii &
$\Theta(p)$ & $\Theta(p)$ & Example in Prop.~\ref{prop:all-radii}\\
Same codes, changed generators & $1$ & $1$ & Prop.~\ref{prop:one-hop}\\
\bottomrule
\end{tabular*}
\end{center}
Only the last two rows describe a specific pair of lists. Their
ratio of onset times is unbounded even with uniform rate and
relative distance. The slow and fast lists have equal lengths but
can have different row weights, qubit degrees and diameters.

\medskip
\noindent\textbf{Growing targets at fixed degree.}
Here $t$ is the target, not necessarily $p+1$. The times in the
middle column are check hops. An exact slow time $2t-1$ corresponds
to $4t-1$ Tanner hops in the displayed constructions. In order
bounds the two metrics agree up to constants.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Presentation & Time & Range or target\\
\midrule
Square, native (Thm.~\ref{thm:bare-gap}) & $\Theta(\log(t+1))$ & $1\le t\le cn$\\
Same, changed checks & $2t-1$ & $1\le t\le\lfloor(R+1)/2\rfloor$\\
Coupled core, fast (Thm.~\ref{thm:every-p}) & $\Theta_p(\log(t+1))$ & $1\le t\le c_p n$\\
Same, differences & $2t-1$ & $1\le t\le l$\\
Taper, displayed basis (Thm.~\ref{main}) & $2t-1$ & $1\le t\le l$\\
Taper, minimal rows of weight $\le K$ & $\Theta_K(t)$ & $1\le t\le l$\\
Growing width (Cor.~\ref{scale}) & $\Theta(n/w)$ & $t=\lfloor d_Q/4\rfloor$\\
\bottomrule
\end{tabular*}
\end{center}
Here $R=\Theta(\log n)$. The two rows about the taper compare
a specific independent basis with arbitrary spanning lists of the
indicated kind. They apply to the same code. The last row describes
a different family.

\medskip
\clearpage
\noindent\textbf{Table 11. First strict gain and guaranteed radius by presentation}\par
\noindent Theorem~\ref{thm:families} permits $\Delta=117974$ throughout the equal-degree rows. Bold times are
absolute upper bounds.

\begin{center}
\small
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.09}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}%
 >{\raggedright\arraybackslash}p{.242\linewidth}%
 >{\raggedright\arraybackslash}p{.128\linewidth}%
 >{\raggedright\arraybackslash}p{.12\linewidth}%
 >{\raggedright\arraybackslash}p{.125\linewidth}%
 >{\raggedright\arraybackslash}p{.32\linewidth}@{}}
\toprule
Presentation & $p$ & $\tau_C$ & $\tau_T$ & Radius or additional condition\\
\midrule
General CSS, scalar rows &
$b(\mu)$ & $[1,U_C]$ & $[1,U_T]$ &
Both bounds $F_C,F_T$ apply also to blocks.\\[3pt]
Delayed family, $q$ fixed &
$2^q-1$ & $U_C$ & $U_T$ &
Exact $F_C,F_T$ at every round, $l=\Theta(n)$.\\[3pt]
Coupled core, slow (Thm.~\ref{thm:every-p}) &
any $p\ge1$ & $U_C$ & $U_T$ & Exact $F_C,F_T$ through saturation.\\[3pt]
Taper, Thm.~\ref{main} &
$2^q-1$ & $U_C$ & $U_T$ & Exact with minimal independent rows.\\[3pt]
Indecomposable after Thm.~\ref{thm:bare} &
unchanged & $U_C$ & $U_T$ &
For large $n$, exact floors through $\Omega(\log n)$.\\[3pt]
\midrule
Equal-degree Tanner &
$\Theta(\Delta^2)$ & $[1,\mathbf3]$ & $[3,\mathbf5]$ &
Cubic lower bound at $(4,7)$, or $(3,5)$ for selected bases.\\[3pt]
Selected Tanner, $o_*$ &
$\Theta(\Delta^2)$ & $\mathbf2$ & $[3,\mathbf5]$ &
$L_2^C(o_*),L_5^T=\Theta(\Delta^3)$.
$L^T_3=L^T_4=O(\Delta^2)$.\\[3pt]
Equal-degree DHLV, $X$ &
$\Theta(\Delta)$ & $\mathbf2$ & $[3,\mathbf5]$ &
$\mu_2=q_A+q_B$ and $L_2^C(o)=\Theta(\Delta^2)$.\\[3pt]
Equal-degree DHLV, $Z$ &
$\Theta(\Delta)$ & $[1,\mathbf5]$ & $[1,\mathbf9]$ &
$L_5^C(o)=\Omega(\Delta^2)$.\\[3pt]
Equal-degree PK, either &
$\Theta(\Delta)$ & $[1,\mathbf4]$ & $[1,\mathbf9]$ &
$L_4^C(o)=\Omega(\Delta^2)$.\\[3pt]
\midrule
Hypergraph product, comparable good factors &
$b(\mu)$ & $[1,U_C]$ & $[1,U_T]$ &
$l=\Theta(\sqrt n)$, bounded $p$ for LDPC factors.\\[3pt]
Balanced square Tanner, whole-tag blocks &
$b(d\tilde d)$ & $2$ & $3$ &
$P^C_j=L^C_j=b(d^{j+1})$ for $j=0,1$.
$P^C_2=p$.\\[3pt]
Balanced Tanner, scalar rows &
$b(d\tilde d)$ & $[1,U_C]$ & $[3,U_T]$ &
With internal diameter $D$, also $\tau_C\le2D+2$,
$\tau_T\le4D+3$.\\[3pt]
DHLV, scalar, $s_A,s_B=\Omega(\Delta)$ &
$\Theta(\Delta)$ & $[1,U_C]$ & $[1,U_T]$ &
Linear factor distances, Theorem~\ref{thm:dhlv-schedule}.\\[3pt]
DHLV $Z$, systematic, vertex blocks &
$1$ & $1$ & $3$ &
Distinct columns and $d_{\rm log}>4$ as in
Theorem~\ref{thm:systematic}.\\[3pt]
DHLV $X$, face rows, intersecting columns &
$b(\mu_2)$ & $[1,2]$ & $[1,5]$ &
$L^C_2=\Theta(\Delta^2)$ under Theorem~\ref{thm:fan}.
With Proposition~\ref{prop:xmin}, $\mu_2=w_V$.\\[3pt]
PK, scalar Tanner lift &
$\Theta(\Delta)$ & $[1,U_C]$ & $[1,U_T]$ &
Linear factor distances, Theorem~\ref{thm:pk-schedule}.\\[3pt]
Finite edge and cyclic examples &
$1$ & $2$ & $3$ &
Lengths $40,26$. At length $18$, $l=p=1$ and there is no gain.\\
\bottomrule
\end{tabular*}
\end{center}

\clearpage
\noindent\textbf{Onset versus order.}
Along the admissible degree sequence in Theorem~\ref{thm:families},
the selected square lists first attain a radius of cubic order in
$\Delta$ at five Tanner hops. Whether the first strict gain occurs at three or five
is a separate question. Proposition~\ref{prop:dhlv-exact} rules
out one check hop for every owner of a selected DHLV face list.
The chart-only entries below the divider in Table 11 use weaker
hypotheses and therefore retain wider intervals.

\noindent\textbf{Which bounds transfer.}
Both balanced Tanner rows assume Proposition~\ref{prop:bench} in both channels with a common unordered distance pair, writing the
factor distances $d\le\tilde d$ in either order and the owning tag
first. For the conditions in Proposition~\ref{prop:bench} the two-hop calculation is independent of length. Fixed-degree exhaustive search suffices. The equal-degree construction uses Lemma~\ref{lem:short-sweep}
directly, with the side spectra of Lemma~\ref{lem:ffcharts}.
Merging rows into blocks can only enlarge Tanner views.
Conversely, at a face, one scalar Tanner step reaches a row of each incident block. Within $D$ row hops one can get to a bridge row, cross once and then visit any desired row in the neighboring block in at most $D$ further row hops. The entire grouped three-hop view is therefore available after $1+2(D+1+D)=4D+3$ scalar Tanner hops. Equation~\eqref{eq:conversion} gives $2D+2$ scalar check hops for every incident assignment. This uses a single consistent Tanner policy.\par
\smallskip
\noindent\textbf{Costs beyond the first gain.}
For the random dense choices of Section~\ref{sec:native-audit}, degree is
fixed before length grows. Under the respective expansion, distance
and routing hypotheses, the check costs for $k$ sweeps are $16k$
and $14+40k$ for DHLV $X,Z$, and $13+28k$ for PK in either channel.
The grouped Tanner mismatch schedule costs $1+4k$.
A check cost $c$ gives Tanner cost $2c+1$.
These schedules guarantee exponential growth up to a linear cap
with fixed local work per sweep at fixed degree. Every row with strict gain permits constant online work per processor at first gain for fixed degree and bounded block size, by the finite view argument of Section~\ref{sec:cone-rank}. Theorem~\ref{thm:glue} gives a separate sufficient condition using syndrome expansion,
short lifts and expansion on generator coefficients. It permits
$2^R$ stored bits for $R$ visible bits per output. Neither criterion
follows from rate and distance alone.

\smallskip
\endgroup

\section{Scope and open problems}
\paragraph{Coordinates, generators and outputs.}
Changing incident owners costs at most one check hop. Invertible
row operations keep every physical coordinate, both central radii
and the codespace fixed. Theorem~\ref{thm:bare-gap} changes just
these measured generators. In Theorem~\ref{thm:every-p} the
coupling circuit constructs the common code \emph{before} we
compare its two lists. A change of the physical qubit basis as
in Theorem~\ref{thm:systematic} can change the weight metric and
even the target. The distinctions persist with perfect measurements.

\paragraph{How long can the delay last?}
Theorems~\ref{thm:every-p} and~\ref{main} attain the full profiles
without a coordinate factor. Linear delay away from the distance
boundary has a structural price. It forces a hidden short stabilizer
and a connected fixed state detachable at bounded cost. The width
parameter of Theorem~\ref{wide} interpolates between long delay
and a lower bound on cut entropy. A linear small-set entropy bound
limits every bounded-degree list to logarithmic flooding time.

\paragraph{Two-way locality.}
Theorem~\ref{thm:patch} answers the first-gain question with expansion
of the parity constraints. Proposition~\ref{prop:all-radii} shows
that even a fixed additive enlargement and uniform graph expansion
are insufficient for a degree-independent bound. The slow list
in Theorem~\ref{thm:grid-delay} and the one-hop list of
Proposition~\ref{prop:one-hop} measure the same spaces. The
latter can use checks across the grid. If each list locally
simulates the other with uniform costs, bounded onset is
invariant by~\eqref{eq:simulate}. Theorem~\ref{thm:bare}
separately gives delay without adding qubits on any indecomposable
good starting family.

The cap construction (Theorem~\ref{thm:heavycap}) shows why a
physical patch test cannot characterize logical onset. Without
a uniform local inverse, Proposition~\ref{prop:normalized} makes
the logarithmic bound for normalized expansion sharp.

\paragraph{What is still unknown?}
Can a necessary and sufficient test for uniform logical onset avoid
the full policy system? Does normalized reduced syndrome expansion
only through the first-gain scale, with a local inverse but without
the shell multiplicity bounds, improve the logarithmic guarantee
to a constant? Can reduced expansion replace the short lifts and
coefficient estimates of Theorem~\ref{thm:glue} all the way to linear
weight? What quantitative interaction between cut entropy and
generation of short stabilizers guarantees exponential radius
growth? For which other face lists does the obstruction of
Proposition~\ref{prop:dhlv-exact} persist? For the
scalar vertex and lifted-product rows of Theorem~\ref{thm:families},
what are the exact first times? Which other square-qubit bases
and assignments admit the two-hop cubic order of
Theorem~\ref{thm:sharp-scalar}? These questions concern perfect
measurements. No noisy-syndrome guarantee is implied.

\clearpage
\section*{Finite certificates and replay}
The tests serve different purposes. The policy systems decide the
optimal radius of an instance over \emph{all} deterministic decoders.
The prefix tests give upper bounds for every owner, matched by the
universal construction. The contraction test evaluates a specific
algorithm and includes a separate impossibility witness.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llp{.56\linewidth}@{}}
\toprule
Code & Method & Exact conclusion\\
\midrule
$[[40,2,6]]$ & Policy systems & Standard onset $(2,3)$. A redundant list gives check onset one or two according to ownership.\\
$[[26,2,5]]$ & Policy systems & Standard onset $(2,3)$ in both channels.\\
$[[18,4,4]]$ & Policy systems & Both central radii equal one.\\
$[[73,1,9]]$ & Contraction & Of $23872$ inputs, $768$ leave weight one modulo stabilizers after one sweep and none after two.\\
$[[385,1,9]]$ & Prefixes & Connected lists, $19$ prefixes per channel, $P_\infty=1$ and $L_\infty=4$.\\
$[[640,2,10]]$ & Prefixes & Indecomposable torus, $7$ prefixes per channel, $P_\infty=1$ and $L_\infty=4$.\\
\bottomrule
\end{tabular*}
\end{center}

The two prefix examples have the same complete logical profile.
The table reports the first round at which each weight is guaranteed.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Target weight & 0 & 1 & 2 & 3 & 4\\
\midrule
Check rounds, every incident owner & 0 & 1 & 3 & 5 & 7\\
Tanner rounds & 0 & 3 & 7 & 11 & 15\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproduction.}
At the root of the extracted source archive, run
\texttt{python3 -IB anc/run\_checks.py} with Python 3.10 or later and assertions enabled.
The driver checks the SHA-256 inventory, runs all twenty-three programs in isolated
interpreters and compares their outputs byte for byte with the reference
transcripts in \texttt{anc/expected\_logs.json}. The checks use the Python standard
library and the bundled files. They verify the finite computations and arithmetic
bounds. The statements for growing families rely on the proofs above.

\paragraph{Separation and structural tests.}
The three strip tests reproduce Section~\ref{sec:finite-strip},
including both $50$-prefix runs and the circuit on a cut of the
$566$-site region. The separation test uses integer comparisons
at levels zero through four. It also checks $250$ prefixes on
three finite chains of lengths $417,3277,3481$ with ranks
$208,1638,1740$ per type. Here the seven-qubit outer code is
inner-encoded and the chain length is reduced to $7(d-1)+2$
using the lifted logical bound. The $631$-site cap example
tests $640$ patches and every error of weight at most two in each
channel, using a separate finite core with silent minimum seven.
The face test covers the four-row tail, clearing and propagation
margins, anisotropic rank counts and twelve toy owner cases.
These calculations do not simulate the large tower.

\paragraph{Locality tests.}
On the $8$ by $8$ torus, the $128$-bit test compares local and
global minima for all $8{,}257$ errors through weight two in one
channel. Although $476{,}910$ whole fits differ, every one of
$1{,}056{,}896$ requested bits agrees. The seven-site projections
have rooted minimum three. The chain test uses a seven-qubit
Steane outer code, the shortened inner blocks of
Theorem~\ref{thm:delay} and one chain of $h$ state blocks in both
types. In the fast list odd blocks retain the constant check and
even blocks add their neighboring constants to their own. This is
an involution. All inner syndromes are recoverable at Tanner time
three, giving $D_2\ge h-1$ and $(8,15)$ by Lemma~\ref{lem:pack}.
At $h=32$ differencing instead gives exact onset $(31,63)$.
These are block and prefix certificates. The separate grid test
checks $6{,}900$ grid balls with one extra layer, $6{,}664$
rectangles, $36$ finite tree products and $16$ two-square CNOT
couplings. These test the local identities and the geometry in
Sections~\ref{sec:grid-delay}--\ref{sec:all-radii}. The asymptotic proofs require no
enumeration of the measured lists.
The locality check also verifies the factor-splitting probability
and growing chart depth used in Proposition~\ref{prop:all-radii}.

\paragraph{What the arithmetic certifies.}
The two tower checks verify the seed order calculations and
irreducibility at both levels $16$ and $80$ for each of
$\mathbb F_{117973}$ and $\mathbb F_{3^{297}}$.
At both levels each verifies rank $15$ for $1$ and the first seven
powers of each $t/(1\mp t)$. Indeed a normalized trace with
cyclic core length $2s$ expands in the corresponding powers up
to $s$, with nonzero leading coefficient by its pole. Full rank
separates the directions through the spare layer. At level $80$
each check extends to rank $79$ and depth $38$. Separate counts over
$\mathbb F_3$ and $\mathbb F_5$ test cyclic reduction through length
$14$. The two-prime check remains a regression test.
Two further checks verify the changes of basis and the shared
opposite corner in small fields, then construct a root witnessing
the depth-eight collision of Proposition~\ref{pr:sharp-level}.
The starting-level check verifies the arithmetic hypotheses of
the two Morgenstern identifications for $q=117973$. The norm
bound follows from the cited theorem. The local-code existence
proof does not enumerate the selected matrices.

\appendix
\section{Exceptional sets and the direct covering-radius sweep}\label{sec:degree-audit}
Two estimates determine the degree in the standard argument.
The first converts sparse subspaces into a line bound. The
second counts exceptional endpoints of lines when progress stalls.
We quantify the two losses separately, writing $n=\Delta$ here.
Lemma~\ref{lem:overlap} instead controls overlap on a shared
edge by the covering radius of one code.

\paragraph{Separate sparse-space estimates.}
The deletion argument uses the following two regimes.
Here $c$ bounds the codimension fraction from below on both axes.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Pair & $c$ & $\theta$ & $\kappa$ & upper bound on $H_2(\theta)$\\
\midrule
Full & .489 & $1/90$ & $2^{-16}$ & .09\\
At least one restriction & $1/8$ & $1/512$ & $2^{-22}$ & .021\\
\bottomrule
\end{tabular}
\end{center}
Use $n\ge115000$. In the sparse-space count without puncturing
take $1\le v\le r$, $j=\lceil v/2\rceil$. With $e$ as in
Lemma~\ref{lem:choose},
\[
 (r-1)(j-e)-j(v-j)\ge vr/4-j-er\ge vr/5
\]
because $e=1$ requires $v\ge1/\theta$ and $1/r+\theta<1/20$.
Thus each factor fails with probability at most
$4\sum_{v\ge1}2^{-vn(c/5-H_2(\theta))}\le 2^{-n/256}$,
since the exponent coefficient exceeds $.007$ in the first row
and is at least $.004$ in the second. This includes distance
greater than $\theta n$.

For a fixed matrix of rank $v\ge u=\min(r_1,r_2)$ set
$j=\lfloor u/2\rfloor$. Rank at most $j$ after the first parity
map costs at most $4\cdot 2^{-(v-j)(r_1-j)+(v-j)+r_1}$
by the same subspace count. Otherwise membership costs at most
$2^{-(r_2-1)j}$ on the second axis. Both negative exponents in
absolute value are at least $u^2/5$ since $u\ge n/8$.
Use $H_2(2\kappa)\le H_2(1/32768)<1/1024$ and
$c^2/5-1/1024> .002$.
This excludes all such members of weight at most $2\kappa n^2$
except with probability $5\cdot 2^{-.002n^2}$.

Above that weight $2n$ lines suffice. Below it, delete every row
and column heavier than $\theta n/2$ in the original matrix.
There are fewer than $\theta n/2$ of each by $8\kappa<\theta^2$.
Lift the punctured coordinate spaces by linear sections mapping
the punctured codes to their parents, possible by distance and
extension of a basis. Applying both sections preserves rectangle
rank and line-sum membership. The row and column spaces are
spanned by lifts of retained rows and columns, of weight at most
$\theta n$. As in Lemma~\ref{lem:choose} the rectangle is zero
and interpolation now costs at most $4|M|/(\theta n)$ lines,
sufficient by $4\kappa\le\theta$. For either row this bounds
failure per pair by $2^{-n/512}$. Summing even over
$6(n+1)^2$ pairs costs less than $.001$ and decreases thereafter.
The counts, distances, basis intersections and augmented weights
can be imposed simultaneously by the preceding estimates.
Only full pairs occur in the four-color progress test.

\paragraph{The standard exceptional-set test.}
Put $d_r=1/10$, $\epsilon=1/8$ and
$\kappa=2^{-a}$. The two tests of~\cite[Lem.~8, Thm.~12]{lzdec}
use $\alpha=d_r^2/256$ and $\alpha=d_r^2\epsilon^2/1024$
respectively. Let $S$ be the maximum active tag size. The active-set
hypotheses are $S\le\alpha\kappa|V_{00}|/2$ for the codeword test
and $S\le\alpha\kappa\epsilon|V_{00}|/4$ for the stalled test,
using the corresponding $\alpha$. In Section~\ref{sec:lz-audit}
the prefix line bound suffices for both, since a line has at most
one endpoint of any given tag. Under these hypotheses the bounds
of Lemmas~10 and~15 there use at most $2S$ opposite vertices
and give at most $\gamma S$ exceptions per tag, where
$\gamma=512/(\alpha^2\kappa^2\epsilon^2 n^2)$ suffices.
In a minimum representation an active line has active endpoints,
since a zero endpoint sum permits removing a tensor.
Select one line per ordinary active vertex at a largest tag,
then keep the more frequent direction. The receiving set $T$
has $\alpha n|T|\le S/4$ by Lemmas~11 and~16 there.
Indeed in the stalled case, at least $\epsilon|y|/2$ sites
of a selected line $y$ are absent from the mismatch. At most
$\alpha n$ are lost at its own endpoint, leaving at least
$\epsilon d_r n/4$ shared sites. In the codeword test the arrays
agree. Ordinary receivers accept at most $\alpha n$ lines each.
The resulting sufficient contradiction test is
\[
 (1-\gamma)/2>1/4+n\gamma .
\]
For the larger $\gamma$, $n\gamma=10^4\,2^{47+2a}/n$.
The simpler test $n\gamma<1/16$ gives $n>10^4\,2^{51+2a}$.
For $a=32,16$ the choices $3^{81}+1,3^{61}+1$ respectively
pass directly. Their exponents are coprime to ten.
The direct sweep argument instead keeps the two pairs of
opposite tags separate, and uses no strong continuation test.

\paragraph{A check at the larger degree.}
Even with $\kappa_0=2^{-16}$ and a common restricted expansion
$\kappa_1=2^{-22}$, take $\Delta=3^{61}+1>2^{96}$ and use the common
coefficient $c=2^{-55}$ before flooring both powers. For
\eqref{eq:sharp-budget} one can use just $d_s=2^{-22}\Delta$.
Then $s/\Delta^2\le2^{-32}$ and $h/\Delta\le2^{-16}$, giving
$(3s/d_s+3h)/\Delta\le195/65536<.003$ and
$d(d-1-2h)>.009\Delta^2$. Also $12c<.10\kappa_0^2$.
The other estimates above only improve, since both $c$ and
$c/\kappa_0$ decrease in the quadratic bounds. Here
$c\Delta>2^{41}$, so both floors still strictly beat the respective
physical ceilings.

Alternatively setting $\lambda=2^{-22}\Delta$ and
$t=\lfloor\lambda^3/100\rfloor$ gives $6s/\lambda\le .12\lambda<d$,
$s\le .02\lambda^2$, and $t>\Delta^2$ at this degree.
This more conservative cubic radius also gives strict gain.

\begingroup\raggedright
\clearpage
\fontsize{9.5}{11.1}\selectfont

\endgroup
\end{document}